\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,booktabs,longtable,array}
\usepackage{microtype,graphicx,tikz,xurl}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\hypersetup{pdftitle={Degree-two extremizers at maximum degree six},pdfauthor={András Pongrácz},pdfsubject={A counterexample to Liu's eventual degree-sequence conjecture}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\one}{\mathbf{1}}
\title{Degree-two extremizers at maximum degree six\\[.3em]
\large A counterexample to Liu's eventual degree-sequence conjecture}
\author{Andr\'as Pongr\'acz\\[2pt]
\small University of Debrecen, Institute of Mathematics\\
\small ORCID: \href{https://orcid.org/0000-0002-2771-8974}{0000-0002-2771-8974}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $\rho_n$ be the largest adjacency spectral radius among connected
nonregular graphs of order $n$ and maximum degree six. We prove that
there are a residue class $a$ modulo seven and an integer $n_0$ such
that, for every $n\ge n_0$ in that class, some graph attaining $\rho_n$
has degree sequence $(6^{n-1},2)$. This disproves the degree-six case
of Liu's eventual degree-sequence conjecture, which prescribes
$(6^{n-1},4)$ for every sufficiently large extremizer.
The argument uses Zhu's ordered-vector interpolation theorem and
Abdi--Ghorbani's regular-graph stability and resistance estimates.
An exact Fiedler completion and adjacency replacements reduce all
large extremizers to canonical chains with bounded terminal heads.
A chain-invariant torsion score permits compressions that change the
head order. Every recurrent degree-four head either admits a strict
score improvement or belongs to a class with an exact degree-two
partner. Finiteness of the head family yields the arithmetic progression.
The proof is nonconstructive and includes exact rational computations
for the finite local inequalities.
\end{abstract}
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\section{Introduction}\label{sec:introduction}
For an integer $n\ge8$, let $\mathcal G_n$ be the set of connected,
simple, nonregular graphs of order $n$ and maximum degree exactly six.
For a graph $G$, write $\rho(G)$ for the largest eigenvalue of its
adjacency matrix, and set
\[
 \rho_n=\rho(n,6)=\max_{G\in\mathcal G_n}\rho(G),\qquad
 \mathcal M_n=\{G\in\mathcal G_n:\rho(G)=\rho_n\}.
\]
We call members of $\mathcal M_n$ \emph{extremizers}.
The maximum exists because the class is finite up to isomorphism and
nonempty. For example, deleting one edge from a connected six-regular
circulant gives a member for every $n\ge8$.
The notation $(6^{n-1},k)$ denotes a degree sequence with $n-1$ entries
six and one entry $k$.

Liu conjectured that, for each fixed maximum degree $\Delta$ and all
sufficiently large orders, every connected nonregular graph of maximum
adjacency spectral radius has precisely one deficient vertex, whose
degree is prescribed by the parities of $\Delta$ and the order
\cite[Conjecture~7.2]{liu}. For even $\Delta$, the prescribed degree is
$\Delta-2$. This is Conjecture~11 in the survey of Liu and Ning
\cite{survey}. At $\Delta=6$ it asserts that every sufficiently large
extremizer has degree sequence $(6^{n-1},4)$.
Our main result contradicts that assertion.

\begin{theorem}\label{thm:main}
There exist integers $a\in\{0,1,\ldots,6\}$ and $n_0$ such that,
for every $n\ge n_0$ with $n\equiv a\pmod7$, the set $\mathcal M_n$
contains a graph with degree sequence $(6^{n-1},2)$.
\end{theorem}

The assertion concerns global maximizers in $\mathcal G_n$, rather
than maximizers within a specified family of chains. It allows a
degree-four extremizer to tie a degree-two extremizer. Such a tie
already contradicts the universal quantifier in Liu's conjecture.
The proof does not identify $a$, $n_0$, or a particular infinite family
that is globally optimal. It proves existence on an eventual arithmetic
progression without enumerating all possible terminal graphs.

\subsection{Background and ingredients}
The quantitative study of the gap between maximum degree and adjacency
spectral radius includes the bounds of Stevanovi\'c~\cite{stevanovic},
Cioab\u{a}, Gregory, and Nikiforov~\cite{cgn}, and Liu, Shen, and
Wang~\cite{lsw}. These works provide historical context for the
nonregular extremal problem. The related regular-graph minimum-gap
problem was studied by Abdi, Ghorbani, and Imrich~\cite{agi}.
The particular structural inputs used here are stated separately below.

Liu determined the extremal structure in degrees three and four
\cite{liu}. Fan, Kang, and Chen treat fixed odd maximum degree
\cite{fkc}. The dense-degree results of Huang, Liu, and Yang
\cite{hly} and Huang and Yang \cite{hy} concern a different regime,
where the degree grows with the order. In particular, an equality
between two eight-vertex graphs of deficient degrees two and four is
already present in \cite{hly}. We use that equality and prove that
an appropriate rooted-response identity propagates it through
arbitrarily long chains.

The leading scale $6-\rho_n\sim2\pi^2/n^2$ is known
\cite{cha,zhu}, but does not determine the deficient degree.
We use Zhu's ordered-vector interpolation theorem
\cite[Proposition~3.15]{zhu} for the Perron mass profile, and
Abdi--Ghorbani's regular-graph interval, resistance and stability estimates
\cite{ag} for the bounded-head reduction. Sections~\ref{sec:foundations}
and~\ref{sec:global-structure} state the exact inputs and verify their
application hypotheses, using the arXiv versions specified in the
bibliography. The passage to adjacency extremizers is proved here;
the regular completion is not assumed to be an exact Laplacian minimizer.

\subsection{Proof strategy}
First we reduce the deficient degrees to a single two or four
(Theorem~\ref{thm:two-profiles}). The Perron mass profile gives a
common budget for replacing bounded deficient caps and restoring their
order near a Perron maximum. An exact eight-vertex completion then
turns the Perron vector into a Fiedler vector of a six-regular graph
(Lemma~\ref{lem:exact-fiedler-completion}). Its ordered separating
vertices, together with the external interval estimates and adjacency
replacements, yield a standard chain with a uniformly bounded head
(Theorem~\ref{thm:global-canonical-chain}).

A normalized rooted response gives an invariant head score; larger
scores win after long extensions to the same order
(Lemma~\ref{lem:head-score-invariance}). Local replacements show that
every recurrent degree-four head either belongs to an exact equality
class or admits a head of degree two or four with larger score
(Lemma~\ref{lem:exhaustive-head-conversion}). The replacement may change
the head order. Maximizing the score over the finite recurrent family
then either excludes degree-four extremizers in a whole residue class,
or supplies an exact degree-two partner for the maximal degree-four
chains. Section~\ref{sec:counterexample-endgame} makes the order
alignment and uniform thresholds explicit.

The finite inequalities are accompanied by exact rational certificates,
with domains and graph realizations specified in their proofs.
Section~\ref{sec:verification} describes the checks; they supplement,
and do not replace, the structural arguments.

\section{Notation and variational preliminaries}\label{sec:preliminaries}
For the linear algebra underlying the argument, Horn and Johnson
\cite{hj} provide background on the Rayleigh--Ritz principle,
Perron--Frobenius theory, interlacing, and positive definite matrices.
Brouwer and Haemers \cite{bh} develop these tools for graph spectra;
Haemers \cite{haemers} surveys graph applications of interlacing.
Bapat \cite{bapat} treats graph Laplacians and resistance, while Doyle
and Snell \cite{ds} explain the Dirichlet-energy interpretation of
networks. Zhang's edited volume \cite{schur} is a reference for block
elimination and Schur complements. These are background references;
the specific identities and comparison inequalities needed below are
derived in the text.

All graphs are finite, undirected, and simple. The graphs being optimized are connected; induced subgraphs, including
head cores, need not be connected unless this is stated or proved. For a graph
$G$, its vertex and edge sets are $V(G)$ and $E(G)$, its adjacency
matrix is $A(G)$, and its Laplacian is $L(G)$. We write $G[U]$ for
the induced subgraph on $U\subseteq V(G)$, $G-U$ for vertex deletion,
and $N_G(v)$ and $d_G(v)$ for a vertex's neighborhood and degree.
The subscript is omitted when the ambient graph is fixed.
Complements are taken on the indicated vertex set. The vector
$\mathbf1$ denotes the all-one column vector of the dimension in use;
$e_v$ is the coordinate vector indexed by $v$. All vectors and matrices
in the proof are real, and transposes are denoted by a superscript $T$.

For $G\in\mathcal M_n$, put
\[
 \lambda=\rho(G),\qquad \mu=6-\lambda>0,
 \qquad S=\{v\in V(G):d_G(v)<6\},\quad T=V(G)\setminus S.
\]
Write $\delta_v=6-d_G(v)$ and $D=\sum_v\delta_v$ for the vertex and
total deficiencies. Let $x\in\mathbb R^{V(G)}$ be a positive Perron
vector, so $A(G)x=\lambda x$, and put $M=\max_vx_v$.
We normalize $\|x\|_2=1$ when a statement uses absolute sizes; local
homogeneous calculations may rescale it. Limits in the order always
refer to sequences of extremizers with $n\to\infty$.
An $O(1)$ bound asserted for all extremizers is uniform over that
class. Passing to a fixed bounded graph along a subsequence will
always be stated when used.

For any graph $G$ of maximum degree at most six and
$z\in\mathbb R^{V(G)}$,
\begin{equation}\label{eq:gap-energy-prelim}
 z^T(6I-A(G))z
 =\sum_{uv\in E(G)}(z_u-z_v)^2+
   \sum_{v\in V(G)}(6-d_G(v))z_v^2.
\end{equation}
This follows by expanding each square and collecting the coefficient
of each $z_v^2$. For an extremizer the left side at $z=x$ equals
$\mu\|x\|_2^2$. Therefore a graph $G'\in\mathcal G_n$ and a nonzero
real vector $y$ satisfying
\begin{equation}\label{eq:improving-trial}
 y^T(6I-A(G'))y-\mu\|y\|_2^2<0
\end{equation}
contradict extremality, by the Rayleigh principle~\cite{hj,bh}.
A trial vector need not be positive. When a replacement changes the
number of vertices temporarily, the graph compared in
\eqref{eq:improving-trial} is the final graph after the original order
has been restored.

\subsection{Local structure and switches}
We use the following published facts with $\Delta=6$.
For an extremizer of order greater than seven, Liu's deficient-set
lemmas \cite[Lemmas~3.1--3.3 and Corollary~3.1]{liu} give
\[
 G[S]\text{ is complete},\quad 1\le |S|\le5,\quad
 \max_{s\in S}x_s<\min_{t\in T}x_t.
\]
If $u,v\in S$ and $x_u\le x_v$, then
$N_G(u)\cap T\subseteq N_G(v)\cap T$.
These conclusions apply to global extremizers in $\mathcal G_n$;
we do not assume them for an arbitrary comparison graph.
Summing the Perron equations gives the useful identity
\[
 \mu\sum_vx_v=\sum_v\delta_vx_v.
\]

A \emph{local switch} deletes disjoint edges $ab,cd$ and adds
$ac,bd$, where the latter pairs are distinct nonedges. It preserves
every degree and changes the adjacency quadratic form on $x$ by
\[
 2(x_a x_c+x_b x_d-x_a x_b-x_c x_d)
 =2(x_a-x_d)(x_c-x_b).
\]
Liu's connected-switch proposition
\cite[Proposition~3.1, with Lemma~2.2]{liu} applies to the
nondecreasing Perron switches of an extremizer used below: their
resulting graph is connected. Whenever connectedness is shown
directly, no such appeal is needed. If the displayed gain is zero
but a vertex equation changes, the old positive vector is not an
eigenvector of the new adjacency matrix. Equality in the Rayleigh
principle is then impossible, so the spectral improvement is strict.
We specify the changed equation whenever this equality case is used.

\subsection{Rooted heads and standard blocks}
A \emph{$k$-rooted head}, for $k\in\{2,4\}$, is a connected simple
graph $H$ with a distinguished vertex $r$ of degree $k$, all other
vertices having degree six. Its \emph{core} is $H-r$.
The root is not part of the core. A \emph{standard block} $C_k$
has four successive clique layers of sizes $1,k,6-k,1$, with all
edges between consecutive layers and no other edges. The first
and last singleton vertices are its terminals, of degrees $k$ and
$6-k$. Each of its six internal vertices has degree six.
The two orientations have the same underlying eight-vertex graph,
also denoted by $M_6$.

Given a $k$-rooted head $H$, identify the last terminal of a fresh
$C_k$ with the root of $H$ and take the first terminal as the new
root. Denote the resulting head by $E_k(H)$. Thus $E_k$ adds seven
vertices, preserves all old nonroot degrees, and changes the old
root's degree to six. Repeating this construction $q\ge0$ times
gives $E_k^q(H)$, of order $|V(H)|+7q$ and sole deficient degree $k$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.7cm,y=1cm]
\node[circle,draw,inner sep=2pt,label=below:$r_0$] (a) at (0,0) {};
\node[draw,rounded corners,minimum width=1cm,minimum height=.65cm] (b) at (1,0) {$K_k$};
\node[draw,rounded corners,minimum width=1cm,minimum height=.65cm] (c) at (2.2,0) {$K_{6-k}$};
\node[circle,draw,inner sep=2pt,label=below:$r_1$] (d) at (3.2,0) {};
\node[draw,rounded corners,minimum width=1cm,minimum height=.65cm] (h) at (4.4,0) {$H-r_1$};
\draw[thick] (a)--(b)--(c)--(d);
\draw[dashed] (d)--(h);
\node at (1.6,.8) {$C_k$};
\end{tikzpicture}
\caption{One extension $E_k(H)$. A solid line between layers denotes
all possible edges between them. The dashed attachment represents
the $k$ edges from the old root $r_1$ into $H-r_1$.
The terminal $r_1$ has degree $(6-k)+k=6$, while $r_0$ has degree $k$.}
\label{fig:standard-block}
\end{figure}

A \emph{block} of a connected graph means a maximal subgraph without
a cut vertex, with a bridge counted as a two-vertex block. The
\emph{block tree} is the bipartite incidence tree of blocks and
cut vertices. Statements that this tree is a path refer to this
incidence tree, not to the vertex set of the graph itself.

\subsection{An upper comparison at every order}
The next construction is included to make the asymptotic upper bound
used later independent of any structural conclusion about extremizers.
\begin{lemma}[An explicit comparison at every order]\label{lem:all-order-upper}
For every $n\geq15$,
\[
 6-\rho(n,6)\leq\frac{2\pi^2}{(n-14)^2}.
\]
In particular $6-\rho(n,6)\leq2\pi^2n^{-2}+O(n^{-3})$.
\end{lemma}
\begin{proof}
For $7\leq m\leq13$, take the circulant on $\mathbb Z/m\mathbb Z$
with differences $\pm1,\pm2,\pm3$. Delete its disjoint edges $02,35$
and add a fresh vertex joined to $0,2,3,5$. This connected cap has
$m+1$ vertices, its new root has degree four, and every other vertex
has degree six; the difference-one cycle guarantees connectedness.

Write $n=7q+m+1$ with $q\geq1$ and $7\leq m\leq13$. Attach $q$
oriented blocks with successive layers of sizes $1,4,2,1$: each layer
is a clique and consecutive layers are completely joined. Identify
the degree-two terminal of each block with the degree-four terminal
of the next, and identify the last terminal with the cap root.
Every shared terminal has degree six. Only the first terminal is
deficient, of degree four.

Put $z_i=\sin(\pi i/(2q))$, $0\leq i\leq q$, at successive terminals.
Inside block $i$, put $(5z_i+2z_{i+1})/7$ on its four-vertex layer and
$(4z_i+3z_{i+1})/7$ on its two-vertex layer. Put value one throughout
the terminal cap. The block energy is $8(z_{i+1}-z_i)^2/7$, and the
deficiency contribution vanishes because $z_0=0$. Thus
\[
 x^T(6I-A)x=\frac{16q}{7}\sin^2\frac{\pi}{4q}.
\]
All six internal coordinates of block $i$ are at least $z_i$, so
\[
 \|x\|^2\geq7\sum_{i=0}^{q-1}z_i^2+m+1
 =\frac{7(q-1)}2+m+1\geq\frac{7q}{2}.
\]
The Rayleigh principle and $\sin t\leq t$ give an upper bound
$2\pi^2/(7q)^2$. Since $7q=n-m-1\geq n-14$, this proves the lemma.
\end{proof}

\section{The deficient vertices of an extremizer}
\label{sec:foundations}
\subsection{Nested deficiency profiles}

Use the extremizer notation and Liu's nested-neighborhood facts from
Section~\ref{sec:preliminaries}, with $n>7$. In particular,
\begin{equation}\label{eq:linear-deficiency}
 \mu\sum_v x_v=\sum_v(6-d(v))x_v.
\end{equation}

If $s=|S|$, then $B=N_T(S)$ is the outside neighborhood of a largest-Perron
vertex of $S$, so $|B|\leq6-s$. Thus $|S\cup B|\leq6$.
Writing $r_1\leq\cdots\leq r_s$ for the nested outside-neighborhood sizes,
the conditions
\[
 0\leq r_1\leq\cdots\leq r_s\leq6-s,\qquad r_s\geq1,\qquad
 D=s(7-s)-\sum_i r_i\equiv0\pmod2
\]
leave $29$ profiles. In particular $D\leq10$, and the only profiles with
$D=2$ are one degree-$4$ vertex, or two adjacent degree-$5$ vertices with
the same four regular neighbors.

\subsection{The Perron mass profile}
The following interface records the part of Zhu's interpolation theorem
used here. For a graph $Q$ and a real vector $f$ on its vertices, write
$\mathcal E_Q(f)=\sum_{vw\in E(Q)}(f_v-f_w)^2$.

\begin{lemma}[Regular-graph interpolation, Zhu]
\label{lem:interpolation-interface}
Let $Q$ be a connected simple $6$-regular graph on $N$ vertices, and
order a real vector on its vertices as $f_1\le\cdots\le f_N$.
There are constants depending only on the degree, an interval $[A,B]$
with $B-A=N+O(1)$, and a continuous nondecreasing piecewise affine
function $g$ on this interval such that
\[
 g(A)=f_1,\qquad g(B)=f_N,\qquad
 8\int_A^B |g'|^2\le \mathcal E_Q(f).
\]
Let $F$ take value $f_i$ on the unit interval centred at $i+2$,
restricted to $[A,B]$ and extended by the extreme values where necessary.
The endpoints $A,B$ differ by bounded amounts from the ends of these
unit intervals, and
\[
 \int_A^B|g-F|^2
 \le C\sum_{i=1}^{N-1}(f_{i+1}-f_i)^2
 \le C\mathcal E_Q(f).
\]
The assertion applies to arbitrary real vectors; no eigenvector
hypothesis is imposed.
\end{lemma}
\begin{proof}
Apply \cite[Proposition~3.15]{zhu} with $d=6$ and $c=2(d-2)=8$.
Discard its additional nonnegative strict-piece energy term.
The stated endpoint values and the bounded endpoint displacement follow
from the endpoint construction in the proof of that proposition.
The unit intervals there are centred at $i+c/4=i+2$.
\end{proof}

\begin{proposition}[Perron mass profile]\label{prop:perron-mass}
For degree-$6$ extremizers of orders tending to infinity, normalize the
positive Perron vector by $\sum_v x_v^2=1$, and put $M=\max_v x_v$. Then
\[
 M=\sqrt{\frac2n}(1+o(1)),\qquad
 \sum_v x_v=\frac{2\sqrt2}{\pi}\sqrt n\,(1+o(1)).
\]
Consequently $\sum_v x_v/(nM)\to2/\pi$.
\end{proposition}
\begin{proof}
The total deficiency $D$ is bounded. Complete two disjoint copies of $G$
to a connected simple $6$-regular graph $\widehat G$ of order
$N=2n+O(1)$, using a bounded auxiliary graph as in
\cite[proof of Theorem~1.7]{zhu}. For completeness, one may take a circulant
graph on $4D+14$ vertices with differences $\pm1,\pm2,\pm3$, delete the
$D$ disjoint edges $(4j,4j+2)$, $0\leq j<D$, and attach the $2D$
resulting degree-$5$ vertices to the deficiency stubs of the two copies.
The difference-one cycle ensures that the auxiliary graph remains connected.

Assign values $x/\sqrt2$ and $-x/\sqrt2$ to the two copies and zero to
the auxiliary vertices. The resulting vector $f$ has mean zero, unit
norm, and Laplacian energy $\mathcal E_{\widehat G}(f)=\mu$.
Lemma~\ref{lem:all-order-upper} gives
\[
 \mu\leq(2\pi^2+o(1))n^{-2}
       =(8\pi^2+o(1))N^{-2}.
\]
Order $f$ increasingly. Connectedness and Cauchy--Schwarz along a path give
$\max_i|f_i|\leq\sqrt{N\mathcal E(f)}=O(N^{-1/2})$.

Lemma~\ref{lem:interpolation-interface} applies because the completion
is connected, simple, and $6$-regular, and $f$ is a real vector ordered
by its values. It supplies an increasing piecewise affine
function $g$ on $[A,B]$, of length $L=N+O(1)$, and its associated unit-step
function $F$, such that
\[
 8\int_A^B |g'|^2\leq\mu,
 \qquad \|g-F\|_2=O(N^{-1}).
\]
The construction preserves the extreme values:
$g(A)=f_1=-M/\sqrt2$ and $g(B)=f_N=M/\sqrt2$.
The bounded displacement of the endpoints, the bound on $\max|f_i|$,
and the step comparison give
\[
 \int_A^B F^2=1+O(N^{-1}),\quad
 \int_A^B F=O(N^{-1/2}),\quad
 \overline g=O(N^{-3/2}),\quad
 \|g-\overline g\|_2^2=1+O(N^{-1}).
\]
Set $h(t)=\sqrt L\,[g(A+Lt)-\overline g]$ on $[0,1]$. It is increasing,
mean zero, satisfies $\|h\|_2\to1$, and
\[
 \int_0^1|h'|^2=L^2\int_A^B|g'|^2\leq\pi^2+o(1).
\]
The Neumann Poincare inequality supplies the matching lower bound. Expansion
in the Neumann cosine basis, whose next nonconstant eigenvalue is
$4\pi^2$, now gives
\[
 h\longrightarrow-\sqrt2\cos(\pi t)
 \quad\hbox{strongly in }H^1(0,1),
\]
with this sign selected by monotonicity. The convergence is uniform by the
one-dimensional Sobolev inequality. Evaluating at the endpoints yields
$\sqrt L\,M/\sqrt2\to\sqrt2$, hence $M\sim\sqrt{2/n}$.
Also,
\[
 \sqrt2\sum_v x_v
   =\int_A^B|F|+O(N^{-1/2})
   =\int_A^B|g|+o(\sqrt N)
   =\frac{2\sqrt{2L}}\pi+o(\sqrt N),
\]
which proves the asserted sum. The same Poincare comparison also recovers
$n^2\mu\to2\pi^2$; only the upper bound from Lemma~\ref{lem:all-order-upper} was needed
as an asymptotic eigenvalue input.
\end{proof}

\subsection{Removing deficient vertices by bounded replacements}
\begin{lemma}[Insertion budget]\label{lem:many-head}
For any fixed integer $k>0$, one can insert $k$ degree-six vertices near
 a Perron maximum, preserving all old degrees and connectivity, with gain
$(k+o(1))\mu M^2$ in $y^{\mathsf T}(A-\lambda I)y$.
The insertions avoid any fixed cap whose coordinates are $o(M)$.
They have the same leading gain if all retained old coordinates have
first been shifted by a common $h=o(M)$.
\end{lemma}
\begin{proof}
For fixed $R$, propagation of the Perron equations gives
$x_v=M(1-O_R(\mu))$ within distance $R$ of a maximum. No deficient
vertex occurs there for large $n$, since $x_s\leq5M/\lambda$.
Take $R=36k$. This ball has at least $36k$ vertices once $n\geq36k$.
A maximal matching in a graph of maximum degree six covers or neighbors
all vertices, so a matching of size $m$ accounts for at most $12m$
vertices. Choose $3k$ disjoint edges and divide them into triples.
For each triple, remove its edges and join a fresh vertex to their six
endpoints. Every removed edge has a replacement path through this vertex;
connectivity and all old degrees are preserved.
If the endpoint values are $z_1,\ldots,z_6$, paired consecutively,
optimizing the fresh coordinate gives gain
\[
 \frac{(z_1+\cdots+z_6)^2}{\lambda}
       -2(z_1z_2+z_3z_4+z_5z_6)
 =\mu M^2+O_R(\mu^2M^2).
\]
This follows by substituting $z_i=M+O_R(\mu M)$; its linear error
has the additional factor $\mu$. After a common shift the same expansion
has baseline $M+h$ and unchanged endpoint errors, giving the same
leading term. A fixed $o(M)$ cap is disjoint from these balls.
\end{proof}

We shall repeatedly use the following consequences of the mass profile:
\begin{equation}\label{eq:budget-normalization}
 W:=\sum_{s\in S}(6-d(s))x_s=\mu\sum_vx_v,
 \qquad \frac{W^2}{\mu M^2}\longrightarrow8.
\end{equation}
Every deficient coordinate and every coordinate a bounded distance from
$S$ is $O(W)=o(M)$: first use $x_s\leq W$, then
$x_w\leq\lambda x_v$ across an edge $vw$. Thus every bounded cap surgery
below is disjoint from the insertion region. If a surgery deletes $k$
more vertices than it adds, has loss at most
$(c+o(1))\mu M^2$ with $c<k$, and leaves a connected simple nonregular
graph of maximum degree at most six, the insertion budget contradicts
extremality. The inserted vertices ensure that the final maximum degree
is exactly six. Trial coordinates need not be positive.

All subsequent limiting inequalities are interpreted as follows.
Suppose the forbidden profile occurs along an unbounded sequence;
normalize its deficient coordinates as stated and take a convergent
subsequence in the indicated compact domain. A positive uniform margin
on that closed domain persists for the original sequence because
$\lambda\to6$. There are only finitely many local incidence patterns,
so the resulting threshold is uniform.

\begin{lemma}[Local quadratic calculus]\label{lem:foundation-calculus}
All gains in this lemma refer to $Q_\lambda(z)=z^T(A-\lambda I)z$.
Deleting a vertex set $C$ from a Perron trial vector has loss
$L=x_C^T(\lambda I-A(G[C]))x_C$. Adding an edge $vw$ adds
$2x_vx_w$. For a set $U$ of retained vertices and a retained trial vector
$z$, put
$\xi=((A_{\rm new}-\lambda I)z)_U$. Allowing changes on $U$ adds
$\xi^T(\lambda I-A_{\rm new}[U])^{-1}\xi$, whenever that matrix
is positive definite.

Suppose $C$ contains all deficient vertices and has $q>0$ edges to
its complement. Put $S=\sum_{vw\in E(C,\bar C)}x_v$, with $v\in C$.
Replace $C$ by a graph with $r$ vertices, $e$ internal edges and $q'$
edges to retained vertices, leaving all retained--retained edges unchanged.
Let $E$ be the sum of retained coordinates
at the latter incidences, with multiplicities. Giving every new vertex
coordinate $y$ and shifting every retained coordinate by $h$ gives gain
at least
\begin{equation}\label{eq:foundation-cap-form}
 -L+2Ey-(\lambda r-2e)y^2-2Sh+2q'yh-qh^2.
\end{equation}
In particular $y=0,h=-S/q$ adds $S^2/q$ to the deletion gain. At
$\lambda=6$, if $A=6r-2e$ and $Aq>(q')^2$, optimizing gives
\begin{equation}\label{eq:foundation-cap-opt}
 -L+\frac{qE^2-2q'ES+AS^2}{Aq-(q')^2}.
\end{equation}
For a fixed bounded cap and incidence pattern whose relevant coordinates
are $O(W)$, evaluation at limiting normalized coordinates has $o(W^2)$
error, uniformly on compact domains. Its optimizing $y,h$ are then $O(W)$.
\end{lemma}
\begin{proof}
Sum the Perron equations on $C$ for the deletion identity; an added edge
changes the adjacency quadratic form by its two symmetric entries.
Finite-coordinate optimization is completion of the square.
On the retained old graph the residual sum is $-S$, and the all-ones
quadratic form is $\mu|\bar C|-q$, because all retained vertices were
regular. Expand after the common shift and drop the nonnegative term
$\mu|\bar C|h^2$ to obtain \eqref{eq:foundation-cap-form}.
Inverting its two-by-two positive definite negative Hessian gives
\eqref{eq:foundation-cap-opt}.
\end{proof}

\begin{lemma}[Exterior order from deficient twins]\label{lem:foundation-twin-order}
Suppose $u,v\in S$ are true twins (their closed neighborhoods coincide)
of degree at most five and every vertex
of $B=N_T(S)$ is adjacent to both. Then each coordinate outside $S\cup B$
is greater than every coordinate on $B$.
\end{lemma}
\begin{proof}
Write $x_u=x_v=a$. If $w\in B$, $z\notin S\cup B$, and $x_z\leq x_w$,
then $z$ has six regular neighbors whereas $w$ has at most four.
Choose $t\in N(z)\setminus(N(w)\cup\{w\})$ and replace $uw,zt$ by
$vz,wt$. The five vertices $u,v,w,z,t$ are distinct, and the added pairs are nonedges.
The degree of $u$ falls by one, that of $v$ rises by one, and all others
are unchanged. The path $u-v-w$ survives the first deletion; if the
second deletion disconnects the graph, one of the added edges reconnects
its two sides. The Rayleigh gain is
$2(x_w-x_z)(x_t-a)\geq0$, using regular--deficient separation.
In the equality case the old vector fails the changed equation at $u$,
so equality in the Rayleigh principle is impossible. The resulting
strict spectral improvement contradicts extremality.
\end{proof}

\begin{proposition}[Two degree-five twins]\label{prop:twin-matching}
For all sufficiently large orders, if $S=\{u,v\}$ consists of degree-five
vertices, the missing edges of
their four common regular neighbors $B$ have matching number at most one.
Thus they form an empty graph, one edge, a two- or three-edge star,
or a triangle, with isolated vertices allowed.
\end{proposition}
\begin{proof}
Write $x_u=x_v=a$ and $\sum_{b\in B}x_b=(\lambda-1)a$.
A minimum regular coordinate $m$ occurs in $B$; otherwise its six
neighbors are regular and $\lambda m\geq6m$. Its equation gives
$m\geq m_0:=2a/(\lambda-4)$. If two disjoint boundary edges are missing,
delete $v$ and add them. Paths through $v$ reroute through its true twin;
only $u$ is deficient, of degree four. For the paired boundary values,
$(z_1-m_0)(z_2-m_0)\geq0$ and its analogue give gain at least
\[
 2m_0(\lambda-1)a-4m_0^2-\lambda a^2
 =-\frac{\lambda(\lambda-6)^2a^2}{(\lambda-4)^2}
 =o(\mu M^2).
\]
One head insertion contradicts extremality. The list is exactly the
simple graphs on four vertices containing no two disjoint edges.
\end{proof}

\begin{proposition}[Initial deletions]
\label{prop:each-deficient-boundary}\label{prop:deficit-six}
\label{prop:three-two-two-two}
For all sufficiently large extremizers, every deficient vertex has a
regular neighbor, $|S|\le4$, $D\le6$, and the profile
$(s,r)=(3,(2,2,2))$ is impossible.
\end{proposition}
\begin{proof}
If $u\in S$ has no regular neighbor, write $a=x_u$, $s=|S|$.
Its equation and the other deficiencies, all at least one, give
$W\ge(\lambda+7-s)a$. Deleting $u$ preserves connectivity through
the remaining deficient clique and costs
\[
 \frac{\lambda a^2}{\mu M^2}
 \le\frac{48}{(13-s)^2}+o(1)\le\frac34+o(1)<1.
\]
One insertion is a contradiction. If $s=5$, positive $r_i\le1$ would
make all five deficient degrees five, contradicting degree-sum parity.

If $s\ge2$ and $D\ge8$, delete a minimum-Perron deficient vertex of
value $a$. Nestedness reroutes every path through another deficient
vertex, which remains deficient. Since $W\ge Da$, the loss coefficient
is at most $48/D^2+o(1)\le3/4+o(1)<1$, again a contradiction.
For $s=1$, its positive even degree gives $D\le4$.

For $(3,(2,2,2))$, the deficient triangle has common value $a$,
$W=6a$, and deletion loss $3(\lambda-2)a^2$.
Join its two regular neighbors if their edge is absent; they then
connect all remaining components and have degrees three or four.
The added edge improves the form. The loss coefficient is at most
$8/3+o(1)<3$, less than the three insertions restoring order.
\end{proof}

\begin{proposition}[Four deficient vertices are impossible]
\label{prop:no-four-deficient}
A sufficiently large degree-$6$ extremizer has $|S|\leq3$.
\end{proposition}
\begin{proof}
Only $(1,1,2,2)$ and $(2,2,2,2)$ survive the initial deletions.
Write their regular boundary as $B=\{b_1,b_2\}$.
For the first profile the deficient twin pairs have values $a,a,b,b$,
and the boundary values satisfy
\[
 z_1=(\lambda-1)a-2b,\quad z_2=(\lambda+1)(b-a),\quad
 7/6\le\lim b/a\le5/3,
 \quad 7/16\le\lim z_2/z_1\le14/5.
\]
The bounds follow from $z_1,z_2>b$. Eliminating the deficient clique
at $\lambda=6$ gives deletion response and deficiency-flux vector
\[
 R=\begin{pmatrix}4/3&2/3\\2/3&10/21\end{pmatrix},\qquad
 f=\binom{2}{6/7}=(4,2)^T-R\one.
\]
Thus deletion loss is $z^TRz+o(W^2)$ and $W=f^Tz+o(W)$.
After normalizing $f^Tz=1$, the ratio interval is a line segment and
$z^TRz$ is convex. Its endpoint bounds give loss coefficient at most
$\max(1028/361,40/11)=40/11<4$. Delete the four vertices and add
$b_1b_2$ if absent. The resulting boundary joins all remaining
components, remains deficient, and the added edge only helps.

For $(2,2,2,2)$, all deficient values are $a$; put $b=x_{b_1}$,
$c=x_{b_2}$. Then $b+c=(\lambda-3)a$, $W=4a$, and all exterior
values exceed $\max(b,c)$ by Lemma~\ref{lem:foundation-twin-order}.
If $b_1b_2$ is absent and $b\le c$, the equation
$\lambda b>4a+2c$ gives
$b>2(\lambda-1)a/(\lambda+2)$, hence
$bc\ge(35/16+o(1))a^2$. Delete the deficient clique and add $b_1b_2$.
The connected remainder has boundary degrees three; its loss is
$4(\lambda-3)a^2-2bc$, with coefficient at most $61/16<4$.

If $b_1b_2$ is present, the six-vertex cap is $K_6$. Its two exterior
endpoints $p,q$ satisfy $x_p+x_q=(\lambda+1)(\lambda-5)a$, and
its deletion gain is
$Q=(\lambda+1)((\lambda-3)a^2-b^2-c^2)$.
When $p\ne q$, replace the cap by a degree-two connector at coordinate
$(x_p+x_q)/\lambda$. This connects all remaining components and
preserves their degrees. Since $bc\ge(2+o(1))a^2$, its net loss is
at most $(14-49/6+o(1))a^2$, with coefficient $35/12<5$.
When $p=q$, no connector is needed: the remainder is connected,
only $p$ is deficient, of degree four, and $b=c$. The loss coefficient
is $21/4<6$. Each coefficient is below the number of insertions
restoring the original order, a contradiction in all cases.
\end{proof}

The conditions $r_i\geq1$ and $D\leq6$ leave only the two
single-vertex profiles, the five two-vertex profiles, the three-vertex
profiles $(1,2,3),(2,2,2),(2,3,3)$, and the four-vertex profiles
$(1,1,2,2),(2,2,2,2)$. This list follows by substituting
$s=1,2,3,4$ in the integer inequalities at the start of the section.
The preceding two propositions remove $(3,(2,2,2))$ and both
four-vertex profiles. It remains to exclude
\[
 (s,r)=(2,(1,3)),(2,(2,2)),(2,(2,4)),(2,(3,3)),(2,(4,4)),
       (3,(1,2,3)),(3,(2,3,3)).
\]

\subsection{Three elementary profile exclusions}
\begin{proposition}\label{prop:no-two-one-three}
\label{prop:no-two-two-two}\label{prop:no-three-one-two-three}
The profiles $(2,(1,3))$, $(2,(2,2))$, and $(3,(1,2,3))$ are impossible
for all sufficiently large extremizers.
\end{proposition}
\begin{proof}
We give the deletions, their losses, and the coordinate bounds proving
that the losses are below their insertion budgets.

\emph{Profile $(1,3)$.} Write deficient values $a\le b$ and regular
boundary vertices $z_1,z_2,z_3$, also denoting their coordinates,
the first common to both deficient
vertices. Then
\[
 z_1=\lambda a-b,\quad z_2+z_3=(\lambda+1)(b-a),\quad W=4a+2b,
 \quad 2/\lambda<t:=a/b<(\lambda-1)/(\lambda+1).
\]
If exactly $k\in\{1,2\}$ common-to-extra boundary edges are present,
and $e\in\{0,1\}$ records the extra-to-extra edge, their regular
 equations and the lower bound $b$ on all regular coordinates give
\[
 \lambda(z_2+z_3)\ge12b+k(z_1-b)+e(z_2+z_3-2b),\qquad
 t\le\frac{(\lambda-e)(\lambda+1)-12+2k+2e}
              {(\lambda-e)(\lambda+1)+k\lambda}
 \le\frac23+o(1).
\]
Delete the lower deficient vertex; its neighbors are adjacent and
another deficiency remains. The loss coefficient is at most
$48t^2/(4t+2)^2+o(1)\le48/49+o(1)<1$.
If both common-to-extra edges are absent, delete instead the higher
vertex and add the better of the matchings
$\{uz_2,z_1z_3\}$ and $\{uz_3,z_1z_2\}$, where $u$ is the lower
vertex. The retained edge $uz_1$ and the matching connect the entire
boundary. All regular degrees remain six and $d(u)=2$.
Averaging the two matching gains bounds the limiting loss, in units
$b^2$, by $13-56t+49t^2$. This convex polynomial is at most $-2/9$
on $[1/3,5/7]$, by its endpoint values $-2/9,-2$.
Thus either operation improves after one insertion.

\emph{Profile $(2,2)$.} The two deficient vertices are twins of value
$a$, and their boundary coordinates $z_1,z_2$ sum to $(\lambda-1)a$, and $W=6a$.
Delete both twins. If the boundary edge is absent, add it; since
$z_1z_2\ge a(z_1+z_2-a)=(\lambda-2)a^2$, the loss is at most $2a^2$.
If the edge is present, the deletion loss is $2(\lambda-1)a^2$;
lowering both boundary coordinates by $2a/(\lambda-1)$ adds
$8a^2/(\lambda-1)$. In either case the boundary edge connects all
remaining components, and the boundary degrees are five or four.
The two limiting loss coefficients are $4/9$ and $28/15$, both below
the two-insertion budget.

\emph{Profile $(1,2,3)$.} Write deficient values $a\le b\le c$.
The extra boundary coordinates from successive nested neighborhoods
are $(\lambda+1)(b-a)$ and $(\lambda+1)(c-b)$, both greater than $c$.
Hence
\[
 a<\frac{\lambda-1}{\lambda+1}c,\qquad
 b>a+\frac c{\lambda+1},\qquad
 W/a=(3a+2b+c)/a>\frac{6\lambda-2}{\lambda-1}.
\]
Delete the vertex of value $a$; its three neighbors form a triangle,
so connectivity and a deficiency remain. The residual is $-a$ on
that triangle. Lowering all three coordinates by $a/(\lambda-2)$
reduces the loss from $\lambda a^2$ to
$(\lambda-3/(\lambda-2))a^2$. Its limiting coefficient is at most
$525/578<1$, below one insertion. These calculations use
Lemma~\ref{lem:foundation-calculus} and \eqref{eq:budget-normalization}.
\end{proof}

\subsection{Two deficient vertices of degree four}
\begin{proposition}\label{prop:round2-no-r33}
The profile $(2,(3,3))$ is impossible for all sufficiently large orders.
\end{proposition}
\begin{proof}
The deficient twins have value $a$, their three regular boundary
coordinates have sum $Z=(\lambda-1)a$, and $W=4a$. Thus
$a^2/(\mu M^2)\to1/2$. Put $C=\max_Bx$ and $m=\min_Bx$.
Lemma~\ref{lem:foundation-twin-order} puts every exterior coordinate
above $C$. Each boundary vertex has two deficient and four regular
neighbors, at least two outside $B$, so
$(\lambda-2)m\ge2(a+C)$. Consequently the limiting quantities
$c=C/a$ and $m/a$ satisfy
\[
 5/3\le c\le2,\qquad m/a\ge(1+c)/2.
\]
The two smallest normalized boundary values have sum $5-c$ and each
is at least $(1+c)/2$, so their product is at least
$3(1+c)(3-c)/4\ge9/4$. If a boundary edge is missing, delete one
twin and add that edge; the other twin preserves connectivity and
remains deficient. The loss is at most $(3/2+o(1))a^2$, or
$(3/4+o(1))\mu M^2$, below one insertion. Thus $B$ is a triangle.

The five-vertex cap is now $K_5$. Write its boundary coordinates $z_i$
and their two exterior-neighbor sums $Y_i$. Its equations give
\[
 Y_i=(\lambda+1)(z_i-a)>2C,\qquad
 Y:=\sum_iY_i=(\lambda+1)(\lambda-4)a.
\]
In the limit $5/3\le c\le21/11$, and $z_i/a\in[\ell,c]$ for
$\ell=1+2c/7$. Summing $(z_i/a-\ell)(z_i/a-c)\le0$ yields
\[
 \limsup\frac{\sum_i z_i^2}{a^2}
 \le\max_{5/3\le c\le21/11}
       (5+24c/7-6c^2/7)=1019/121.
\]
The quadratic increases on that interval. Deleting the cap therefore
has loss
\begin{equation}\label{eq:r33-cap-loss}
 L=\sum_i z_iY_i=(\lambda+1)(\sum_i z_i^2-aZ)
       \le(2898/121+o(1))a^2.
\end{equation}
If its six exterior endpoints are distinct, replace it by two adjacent
vertices, each attached to three endpoints. All old exterior degrees
remain six and the two new degrees are four. Giving both new vertices
coordinate $Y/[2(\lambda-1)]$ adds
$Y^2/[2(\lambda-1)]=(98/5+o(1))a^2$ to the deletion gain.
The net loss coefficient is at most $1316/605<3$, below the three
insertions needed to restore order.

If an endpoint repeats, there are $k\le5$ distinct endpoints.
Replace the cap by one vertex adjacent once to each. Its degree is
$k\le5$, and an old endpoint of multiplicity $j$ has degree $7-j$.
Both replacements connect every component left after cap deletion.
For the latter, use $y=0$ in Lemma~\ref{lem:foundation-calculus}:
$q=6$, $S=2Z$, so the gain beyond deletion is $S^2/6$.
The loss coefficient is at most $1322/363<4$, below the four-insertion
budget. The common shift is $O(a)=o(M)$, as required by the insertion
lemma. Thus both endpoint patterns contradict extremality.
\end{proof}

\subsection{The three-vertex profile \texorpdfstring{$(2,3,3)$}{(2,3,3)}}
\begin{proposition}[Exclusion of the $(2,3,3)$ three-vertex profile]
\label{prop:no-three-two-three-three}
The profile $s=3$, $(r_1,r_2,r_3)=(2,3,3)$ cannot occur in a sufficiently
large degree-$6$ extremizer.
\end{proposition}
\begin{proof}
Let $u,v,w$ be the deficient vertices, with values $a,b,b$;
the latter pair are true twins. Label the regular boundary vertices
$z_1,z_2,z_3$, using the same symbols for their coordinates, with the
first two adjacent to all three deficient vertices. Then
\[
 z_1+z_2=\lambda a-2b,\quad z_3=(\lambda+1)(b-a),\quad W=2(a+b).
\]
We use the limiting normalization $b=1$, put $t=a/b$, and, when needed,
write $x=z_2/b$. Every limit point satisfies
\begin{equation}\label{eq:r233-basic}
 \frac23\leq t\leq\frac67,\qquad
 z_1=6t-2-x,\quad z_2=x,\quad z_3=7(1-t),\quad z_i\geq1.
 \end{equation}
All inequalities below have uniform strict margins on compact limiting
domains. Consequently they persist for $\lambda\to6$ along the sequence.
Moreover $W^2/(\mu M^2)\to8$, so one head insertion has limiting gain
$(t+1)^2/2$ in units of $b^2$.

Lemma~\ref{lem:foundation-twin-order}, applied to the twins $v,w$,
places every exterior coordinate strictly above the whole boundary.

If $z_1z_2$ is absent, delete $v$ and add $uz_3,z_1z_2$.
All added edges were absent, the remaining high deficient vertex $w$
keeps the graph connected, and the two remaining deficient degrees are four.
Since $z_1z_2\geq z_1+z_2-1=6t-3$ in the coordinate normalization,
the limiting quadratic loss is at most
\[
 12-26t+14t^2\leq\frac89.
\]
Here the last inequality follows by convexity and evaluation at
$2/3,6/7$. Dividing by $\mu M^2/b^2=(t+1)^2/2$ bounds the loss
coefficient by $16/25<1$. One head insertion gives a contradiction.
We may therefore assume that the edge $z_1z_2$ is present.

If this is the only edge in $B$, delete all three deficient vertices and
add $z_1z_3,z_2z_3$. The boundary is now a triangle, so the retained graph
is connected; its boundary degrees are four, four, and six.
The limiting loss is
\[
 F(t)=90t^2-116t+38.
\]
The function $2F(t)/(1+t)^2$ is increasing on $[2/3,6/7]$, because
its derivative is $16(37t-24)/(1+t)^3$. Its maximum is
$460/169<3$, so three head insertions contradict extremality.

\medskip\noindent
\emph{The boundary path.}
Suppose $z_1z_2,z_1z_3$ are present and $z_2z_3$ is absent.
Set $C=\max\{z_1,z_2,z_3\}$. The stronger ordering fact and the three
regular boundary equations imply
\begin{equation}\label{eq:r233-path-domain}
 C\leq42t-21-7x,\qquad
 C\leq\frac72(x-t),\qquad
 C\leq14-16t+\frac x3.
 \end{equation}
Together with $C\geq z_i$ and \eqref{eq:r233-basic}, these inequalities
define a rational hexagon in $(t,x)$.
Delete $S$ and add $z_2z_3$, making $B$ a triangle. The graph is connected,
nonregular, and has boundary degrees three, four, and five.
The residual on $B$ of the retained trial vector is
\[
 r=(-t-2,\;7(1-t)-t-2,\;x-2)^{\mathsf T}.
\]
Optimizing the three boundary coordinates gives additional gain
\[
 r^{\mathsf T}(6I-A_{K_3})^{-1}r
 =\frac{\|r\|^2}{7}+\frac{(\mathbf1^{\mathsf T}r)^2}{28}.
\]
Hence the loss is
\[
 F(t,x)=\frac{21}{4}+\frac{15}{2}t-\frac{27}{2}x
       -\frac{173}{28}t^2+\frac{205}{14}tx-\frac5{28}x^2.
\]
For an exact finite comparison, normalize $W=1$ instead, and write
$A=a/W$, $Y=z_2/W$. Then $b/W=1/2-A$, and the loss is
\[
 \widetilde F(A,Y)=\frac{21}{16}-\frac32 A-\frac{27}{4}Y
 -\frac{59}{7}A^2+\frac{197}{7}AY-\frac5{28}Y^2.
\]
Its Hessian has determinant $-786$, so there is no interior local maximum.
The projective change $(t,x)\mapsto(t/[2(t+1)],x/[2(t+1)])$ preserves
line segments and sends the hexagon to a convex hexagon.
Its six vertices and their exact normalized loss coefficients are
\[
\begin{array}{c|c|c}
 t&x&8\widetilde F\\ \hline
 3/4&5/4&890/343\\
 11/14&17/14&364/125\\
 11/14&3/2&10796/4375\\
 208/259&324/259&1296421/436178\\
 21/26&21/13&11109/4418\\
 22/27&13/9&47156/16807
\end{array}
\]
On each edge the quadratic either attains its maximum at an endpoint
or has its critical point outside the edge; direct rational substitution
checks this. Thus the largest coefficient is
$1296421/436178<3$. Three head insertions contradict extremality.
The complete exact vertex and edge calculation is reproduced by
\texttt{computation/round2-r233.py} using rational arithmetic only.

\medskip\noindent
\emph{The boundary triangle, including coincident exterior endpoints.}
It remains to treat $G[B]=K_3$. The cap $C_0=S\cup B$ is $K_6$ minus $uz_3$ and has four
exterior incidences: one from each of $z_1,z_2$, two from $z_3$.
Delete it and add one vertex adjacent once to each distinct endpoint.
There are $k\in\{2,3,4\}$ endpoints; the new degree is $k$, and old
endpoint multiplicity $j$ becomes degree $7-j$. This connected
nonregular replacement loses five vertices. In the limiting
normalization the port-side sum is $s=z_1+z_2+2z_3=12-8t$.
Lemma~\ref{lem:foundation-calculus}, with $q=4,y=0$, gives gain
$-L+s^2/4$ before insertions, independent of endpoint repetitions.
The five insertions add $\tfrac52(t+1)^2$ in units of $b^2$.

Set $P=6t-2$ and $q=7(1-t)$, so that $z_1=P-x,z_2=x,z_3=q$.
The original cap loss is
\[
 L(t,x)=6(P^2+q^2)-14x(P-x)-2Pq-(t+2)P-2q.
\]
The stronger ordering fact, applied to the exterior endpoints, gives
\begin{equation}\label{eq:r233-triangle-domain}
 \max\{P-x,x,q\}\leq
 \min\{42t-21-7x,\;7x-7,\;21-24t\}.
 \end{equation}
Together with $P-x,x,q\geq1$, this defines a rational hexagon.
The total limiting gain has the lower bound
\begin{align*}
 H(t,x)&=\frac{(12-8t)^2}{4}-L(t,x)+\frac52(t+1)^2\\
 &=-\frac{595}{2}+797t-28x-\frac{1139}{2}t^2+84tx-14x^2.
\end{align*}
Its Hessian has negative diagonal entries and determinant $24836>0$,
so $H$ is strictly concave. Its minimum over the hexagon is attained at
one of the following six vertices:
\[
\begin{array}{c|c|c}
 t&x&H(t,x)\\ \hline
 3/4&5/4&57/32\\
 11/14&17/14&1033/392\\
 11/14&3/2&1033/392\\
 21/26&16/13&3437/1352\\
 21/26&21/13&3437/1352\\
 22/27&13/9&4393/1458
\end{array}
\]
Thus $H\geq57/32>0$, with no restriction on repeated exterior endpoints.
The hexagon enumeration and all displayed rational values are reproduced
by \texttt{computation/round2-r233-compression.py}; its exact certificate
is \texttt{computation/round2-r233-compression.json}.

The positive margin contradicts extremality, completing all cases.
\end{proof}

\subsection{Deficient degrees three and five}
\begin{lemma}\label{lem:r24-boundary}
In a sufficiently large extremizer with deficient degrees three and five,
write their vertices as $u,v$ and coordinates as $a,b$, respectively.
Let $C=\{c_1,c_2\}$ be their common regular neighbors and
$E=\{e_1,e_2\}$ the other two neighbors of $v$.
Then $c_1c_2$ is an edge, the complement of $G[C\cup E]$ has no
matching of size two, and every vertex outside $\{u,v\}\cup C\cup E$
has coordinate greater than both common-neighbor coordinates.
\end{lemma}
\begin{proof}
In this proof a vertex name inside an algebraic expression denotes its
Perron coordinate. Put $t=a/b$. The deficient equations and separation give
\[
 c_1+c_2=\lambda a-b,\quad e_1+e_2=(\lambda+1)(b-a),\quad
 W=3a+b,\quad \frac3\lambda<t<\frac{\lambda-1}{\lambda+1}.
\]
First suppose an exterior vertex $z$ has coordinate at most that of a
common neighbor $w$. Vertex $z$ has six regular neighbors, while $w$
has only four regular neighbors. Choose $r\in N(z)$ with $r\ne w$
and $rw$ a nonedge. Delete $uw,zr$ and add $vz,wr$.
The changed deficient degrees are two at $u$ and six at $v$;
all other degrees are unchanged. The Rayleigh change divided by two is
\[
 (w-z)(r-a)+(b-a)z>0.
\]
Here $b>a$, as follows from the displayed bound on $t$.
The path $u-v-w$ survives deletion of $uw$. If deletion of $zr$ then
disconnects the graph, $v,w$ lie in the same component and one of
$vz,wr$ reconnects the two sides. Thus the replacement is admissible,
proving the exterior-coordinate assertion.

If the boundary complement has a perfect matching, delete $v$ and add
its two edges. For a matching $(p,q),(r,s)$, all four coordinates exceed
$b$, so
\[
 pq+rs\geq b(p+q+r+s)-2b^2=(\lambda-t-2)b^2.
\]
The quadratic gain is at least $(\lambda-2t-4)b^2$, whose limiting
coefficient is at least $4/7$. The matching can be chosen to give a
connected graph. A cross matching joins both extra neighbors to common
neighbors; for the other matching, an existing cross edge suffices.
If no cross edge exists, all cross pairs are missing and a cross
matching is available instead. Every component after deleting $v$
meets a former neighbor of $v$, and $u$ joins the common neighbors.
One head insertion restores the order, contradicting extremality.

Finally, if $c_1c_2$ is missing, delete $v$ and add
$ue_1,ue_2,c_1c_2$. The result is connected, has $u$ of degree four,
and every other vertex of degree six. Since
$c_1c_2\geq b(c_1+c_2)-b^2$, its limiting quadratic gain divided by
$b^2$ is at least
\[
 -10+26t-14t^2\geq-\frac12\qquad
 \left(\frac12\leq t\leq\frac57\right).
\]
The mass profile gives $b^2/(\mu M^2)=8/(3t+1)^2+o(1)\leq32/25+o(1)$.
The loss is therefore at most $(16/25+o(1))\mu M^2$, which one head
insertion more than restores. All margins are uniform on the compact
limiting interval, so the assertions hold for sufficiently large order.
\end{proof}
\begin{proposition}[The extra-boundary edge in the $(2,4)$ profile]
\label{prop:r24-extra-edge}
For every sufficiently large extremizer with profile
$s=2$, $(r_1,r_2)=(2,4)$, the two regular neighbors of the higher deficient
vertex that are not neighbors of the lower deficient vertex are adjacent.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:r24-boundary}, with deficient coordinates $a,b$,
common boundary $c_1,c_2$ and extra boundary $e_1,e_2$.
If $e_1e_2$ is absent, normalize by $b$ and pass to the limit:
\[
 c_1+c_2=6t-1,\quad e_1+e_2=7(1-t),\quad W/b=3t+1,
 \quad t=a/b\ge1/2.
\]
Let $C=\max(c_1,c_2)$. Each extra boundary vertex has one deficient
neighbor, of value $1$, and five regular neighbors. Among the latter,
zero, one, or two can be common boundary vertices, and all the others
are exterior vertices with values at least $C$. In each case their sum
is at least $\tfrac52(c_1+c_2)$: with two common neighbors use
$c_1+c_2+3C$; with one use $c_1+c_2-C+4C$; with none use $5C$.
Thus
\[
 e_i\geq\frac{10t-1}{4}=:\ell(t),\qquad
 7(1-t)\geq2\ell(t),\qquad \frac12\leq t\leq\frac58.
\]
In particular
$e_1e_2\geq\ell(t)\bigl(7(1-t)-\ell(t)\bigr)$.

Delete both deficient vertices and add the missing edge between the
extra boundary vertices. The common boundary edge is present, and at
least one common-to-extra edge is present, since otherwise the complement
of the boundary would contain a matching of size two. The boundary is
therefore connected after the addition. Every component after deletion
meets the boundary, so the whole graph is connected. Its common boundary
degrees are four and four; all other degrees are six.

Deletion and the added edge give gain $-(6t^2+6-2t)+2e_1e_2$.
The retained residual sum is $-(9t-3)b$ and total deficiency four.
A constant shift by $-(9t-3)b/4$ adds at least $(9t-3)^2b^2/4$;
two insertions add $(3t+1)^2b^2/4+o(b^2)$.
The total limiting gain divided by $b^2$ is at least
\begin{align*}
 H(t,e_1,e_2)&=\frac{33}{2}t^2-10t-\frac72+2e_1e_2\\
 &\geq\frac{-248t^2+248t-57}{8}
 \geq\frac9{64}>0.
\end{align*}
The last quadratic is concave on $[1/2,5/8]$ and has endpoint values
$5/8$ and $9/64$. This uniform strict margin persists for $\lambda\to6$,
contradicting extremality and proving the proposition.
\end{proof}
\subsubsection{The remaining boundary configurations}
\begin{proposition}\label{prop:no-r24}
Every sufficiently large extremizer has degree sequence different from
$(6^{n-2},3,5)$.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:r24-boundary} and
Proposition~\ref{prop:r24-extra-edge}. Both $c_1c_2$ and $e_1e_2$ are
present. The missing boundary edges therefore form, up to interchanging
the two common or the two extra vertices, one of
\[
 H=\varnothing,\quad \{c_1e_1\},\quad
 \{c_1e_1,c_1e_2\},\quad \{c_1e_1,c_2e_1\}.
\]
Normalize by $b=1$ and pass to a convergent subsequence with $\lambda\to6$.
All the normalized boundary coordinates belong to a compact set. Put
\[
 a=t,\quad (c_1,c_2,e_1,e_2)=(c,6t-1-c,e,7-7t-e)=:z.
\]
Let $F$ be the boundary edge set and let
$p_i=4-d_F(i)$ for common vertices and $p_i=5-d_F(i)$ for extra vertices.
The exterior-coordinate assertion supplies the following closed
polytope of necessary limiting constraints:
\begin{equation}\label{eq:r24-polytope}
 z_i\geq1,\qquad
 6z_i-\sigma_i-\sum_{ij\in F}z_j\geq p_i z_k
 \quad(i=1,\ldots,4;\ k=1,2),
 \qquad \sigma=(t+1,t+1,1,1).
\end{equation}

Remove $e_1e_2$ and add $ue_1,ue_2$. Both deficient vertices now have
degree five, all other degrees are unchanged, and the graph is connected.
Set the trial coordinates at $u,v$ equal to
$y=(6-t)/5$. This is the optimal common coordinate with the boundary
fixed. The initial limiting quadratic gain is
\[
 g_0=\frac{14}{5}(1-t)(2t+3)-2e_1e_2.
\]
The residual at the four boundary vertices is
\[
 r=(2y-t-1,2y-t-1,2y-1-e_2,2y-1-e_1)^T.
\]
Let $A_{F'}$ be the adjacency matrix of $F'=F\setminus\{e_1e_2\}$.
Changing the four boundary trial coordinates by
$(6I-A_{F'})^{-1}r$ gives the additional gain
$r^T(6I-A_{F'})^{-1}r$. This inverse exists since the boundary has
only four vertices. Define the resulting quadratic polynomial by
\[
 g_H(t,c,e)=g_0+r^T(6I-A_{F'})^{-1}r.
\]
For the first three boundary types, exact minimization over
\eqref{eq:r24-polytope} gives strictly positive values:
\[
\begin{array}{c|c}
 H&\min g_H\\\hline
 \varnothing&461/1053\\
 \{c_1e_1\}&122073707/392165832\\
 \{c_1e_1,c_1e_2\}&9121/49500.
\end{array}
\]
The certificate and a complete finite verification method are described
below. These replacements already contradict extremality.

For the last type, the direct minimum is negative, so an additional edge
transfer is needed. The four exterior edge incidences from the common
vertices have average exterior coordinate
\[
 \bar q=\frac{42t+2e-21}{4}.
\]
Choose an endpoint $q$ with coordinate at most this average. If
$y>\bar q$, choose a neighbor $r_0$ of $q$ outside the six-vertex cap.
Such a neighbor exists because $q$ has degree six and has no original
deficient neighbor. Transfer $qr_0$ to $ur_0$. The new degrees are six
at $u$ and five at $q,v$; the graph stays connected because the path
from $q$ through its common neighbor to $u$ survives. Both endpoints
$q,r_0$ retain their original trial coordinates, and $x_{r_0}\geq1$.
The extra gain is at least $2(y-\bar q)$. When $y\leq\bar q$, skip
this transfer. Thus the available limiting gain is at least
\[
 g_H+2\max\{0,D\},\qquad D=y-\bar q=\frac{129-214t-10e}{20}.
\]
For this type, symmetry allows averaging the two common coordinates.
The projected polytope is exactly
\[
 t\geq\tfrac12,\quad e\geq1,\quad 7-7t-e\geq1,\quad
 30t+2e\geq19,\quad 7e-5t\geq6,\quad54t+7e\leq43.
\]
Exact two-dimensional minimization on the two regions $D\geq0$ and
$D\leq0$ gives in both cases
\[
 \min\bigl(g_H+2\max\{0,D\}\bigr)
 =\frac{95017}{12139960}>0.
\]
It is attained at $t=44657/86714$, $e=407377/216785$, on $D=0$.
All replacements are at the original order. The fixed positive margins,
compact normalized coordinate sets, and continuous dependence on
$\lambda$ make them valid for all sufficiently large orders, completing
the exclusion.
\end{proof}

\paragraph{Exact finite verification.}
The standard-library script \path{root-round2/r24-present-certificate.py}
constructs every inequality in \eqref{eq:r24-polytope}, inverts the
four-by-four rational matrices, and verifies the stated rational minima.
For the first three types it enumerates every subset of at most three
active linear constraints and solves the associated rational stationary
equations, retaining all feasible solutions. This includes the global
minimum: take a face of smallest dimension containing a minimizer in
its relative interior. If its restricted quadratic Hessian is singular,
a stationary null direction preserves the value until a smaller face
is reached. Otherwise the stationary system on that face is nonsingular
and is explicitly checked. Vertices are included as zero-dimensional
faces. The feasible sets are bounded by $z_i\geq1$ and the displayed
sum identities. No floating-point comparisons enter this verification.
For the final type, the checker
\path{computation/round2-r24-transfer-audit.py} enumerates polygon
vertices and all edge stationary points on each side of $D=0$.
The Hessian is indefinite, excluding interior minima; both checks give
the same strictly positive rational margin.

\subsection{Two deficient vertices of degree five}
\begin{proposition}[The clique boundary in the $(4,4)$ profile is excluded]
\label{prop:r44-not-clique}
Suppose a sufficiently large degree-$6$ extremizer has two deficient
degree-$5$ vertices $u,v$ with their four common regular neighbors $B$.
Then $G[B]$ is not complete.
\end{proposition}
\begin{proof}
Suppose otherwise. The cap $C=\{u,v\}\cup B$ is $K_6$. Write
$x_u=x_v=a$. Every $b\in B$ has one neighbor outside $C$.
Let the distinct outside endpoints be $p_1,\ldots,p_k$, with multiplicities
$m_1,\ldots,m_k$, so $\sum_i m_i=4$ and $1\leq k\leq4$.
Put $P_i=x_{p_i}/a$.
Lemma~\ref{lem:foundation-twin-order} places every exterior coordinate
strictly above the whole boundary.

The equations on the clique give, for a boundary vertex attached to $p_i$,
\[
 x_b=a+\frac{x_{p_i}}{\lambda+1},\qquad
 \sum_i m_iP_i=(\lambda+1)(\lambda-5),\qquad
 P_i>1+\frac{P_j}{\lambda+1}\quad\hbox{for all }i,j.
\]
Hence every limiting port vector belongs to the compact polytope
\begin{equation}\label{eq:r44-port-polytope}
 \mathcal P_m=\left\{P:\ \sum_i m_iP_i=7,
               \ P_i\geq1+P_j/7\text{ for all }i,j\right\}.
\end{equation}

Delete the cap, introduce one fresh vertex adjacent once to each distinct
$p_i$, and later restore the remaining five vertices by head insertions.
The graph is connected, since the fresh vertex joins all components left
after cap deletion. Its degree is $k\leq4$, and the old endpoint $p_i$
has degree $7-m_i\leq6$, so the graph is admissible and nonregular.

Set $E=\sum_i x_{p_i}$, $s=(\lambda-1)a$. The cap-deletion loss is
\[
 L=(\lambda+1)(\lambda-5)a^2+
       \frac{\sum_i m_i x_{p_i}^2}{\lambda+1}.
\]
Lemma~\ref{lem:foundation-calculus}, with $r=1,e=0,q=4,q'=k$,
adds at the limit $(4E^2-2kEs+6s^2)/(24-k^2)$ to the deletion gain.
The five insertions add $(5/2+o(1))a^2$, since $W=2a$ implies
$a^2/(\mu M^2)\to2$.
Thus it suffices to show positivity on \eqref{eq:r44-port-polytope} of
\[
 F_m(P)=
 \frac{4(\sum_iP_i)^2-10k\sum_iP_i+150}{24-k^2}
 +\frac52-7-\frac{\sum_i m_iP_i^2}{7}.
\]

This function is concave on $\sum m_iP_i=7$. In fact, for a tangent
vector $z$ with $\sum m_iz_i=0$, weighted Cauchy--Schwarz gives
\[
 (\sum_i z_i)^2\leq
 \left(\sum_i\frac1{m_i}-\frac{k^2}{4}\right)\sum_i m_iz_i^2,
\]
and the quadratic coefficient of $F_m$ is bounded above by
\[
 \left[\frac4{24-k^2}
       \left(\sum_i\frac1{m_i}-\frac{k^2}{4}\right)-\frac17\right]
       \sum_i m_iz_i^2<0.
\]
The bracket is $-1/7$ or $-8/105$ for the possible multiplicities.

For $k\geq2$, every vertex of the polytope has two distinct coordinate
levels $H,L$ with $L=1+H/7$. Indeed, an active inequality can join only
a minimum coordinate to a maximum coordinate; an intermediate coordinate
would leave a nontrivial feasible direction. If the high coordinates have
total multiplicity $w$, then
\[
 H=\frac{7(w+3)}{6w+4},\qquad L=\frac{7(w+1)}{6w+4}.
\]
Evaluation at these finitely many vertices gives
\[
\begin{array}{c|ccccc}
 (m_i)&(4)&(3,1)&(2,2)&(2,1,1)&(1,1,1,1)\\ \hline
 \min_{\mathcal P_m}F_m
 &1/23&6/121&29/320&23/120&179/100.
\end{array}
\]
For $k=1$ the polytope is the singleton $P_1=7/4$.
All margins are strictly positive, contradicting extremality.
\end{proof}

The finite rational calculations are reproduced by
\texttt{background/round2-r44-clique.py}; the accompanying JSON records
every vertex and the positive minimum for each collision pattern.
\begin{proposition}[Exclusion of two deficient degree-five twins]
\label{prop:round2-no-r44}
For all sufficiently large orders, a degree-$6$ extremizer cannot have
two deficient vertices with outside-neighborhood profile $(4,4)$.
\end{proposition}
\begin{proof}
Suppose otherwise along a sequence of unbounded orders. Let $u,v$ be
the deficient twins, with common Perron coordinate $a$, and let $B$ be
their four common regular neighbors. The deficiency identity and Perron
mass profile give
\[
 \mu\sum_wx_w=2a,\qquad \frac{a^2}{\mu M^2}\longrightarrow2.
\]
Every coordinate outside $C=\{u,v\}\cup B$ exceeds every coordinate
in $B$, by Lemma~\ref{lem:foundation-twin-order}.
Proposition~\ref{prop:twin-matching} says that the missing-edge graph
$H=\overline{G[B]}$ has matching number at most one. The complete-boundary
case is excluded by Proposition~\ref{prop:r44-not-clique}. Thus $H$ is
one edge, a two-edge star, a three-edge star, or a triangle.

Put $h_i=d_H(i)$, $q_i=1+h_i$, and $q=\sum_iq_i$; these are the exterior
port counts at the four boundary vertices and their sum.
The possibilities are $q=6,8,10,10$, respectively. Pass to a subsequence
with fixed exterior incidence pattern. All cap and exterior-endpoint
coordinates are $O(a)$, by their Perron equations. Normalize by $a$ and
pass to limits, denoting the four boundary coordinates by $b_i$ and the
distinct exterior coordinates by $p_j$. All comparisons below are on
these compact limiting sets; a fixed strict margin therefore persists
for the original sequence as an $o(a^2)$ error.

The limiting equations and exterior-coordinate separation give
\begin{equation}\label{eq:r44-boundary-domain}
 b_i\geq1,\qquad \sum_i b_i=5,\qquad
 Q_i:=7(b_i-1)+\sum_{j:\,ij\in H}b_j\geq q_i b_\ell
 \quad\hbox{for all }i,\ell.
\end{equation}
Write
\[
 L=7\sum_i b_i^2-35+2\sum_{ij\in H}b_ib_j,
 \qquad s=\sum_iq_i b_i.
\]
Deleting the cap has quadratic loss $(L+o(1))a^2$. The sum of its
port-side coordinates is $(s+o(1))a$, and the sum of the exterior
coordinates counted once per port is $(s+2+o(1))a$, since
$\sum_iQ_i=s+2$.

We first record the finite boundary bounds used below:
\begin{equation}\label{eq:r44-base-table}
\begin{array}{c|cccc}
H&K_2&K_{1,2}&K_{1,3}&K_3\\ \hline
\max\bigl(L-s^2/q\bigr)
 &202/75&107/40&332/125&2773/1058.
\end{array}
\end{equation}
Isolated boundary vertices are implicit. These are exact rational
optimizations on \eqref{eq:r44-boundary-domain}. To reproduce them,
eliminate $b_4$ using $\sum b_i=5$. The quadratic-form matrices for
$L-s^2/q$ have positive leading principal minors
\[
 (83/6,130,1232),\quad(27/2,509/4,1120),\quad
 (58/5,567/5,5096/5),\quad(68/5,636/5,5184/5),
\]
respectively. Thus each objective is convex and attains its maximum at
a vertex. Enumerating three independent tight inequalities from
\eqref{eq:r44-boundary-domain} gives fourteen vertices in each case;
exact evaluation gives \eqref{eq:r44-base-table}. The complete vertices
and arithmetic are in \texttt{background/round2-r44-boundary.py} and
its JSON output.

\emph{Replacements preserving every exterior port.}
Delete $C$ and introduce a clique $K_r$, assigning each old exterior
port to a new vertex while retaining every old exterior degree.
Whenever an exterior endpoint occurs at most $r$ times, assign its
incidences to distinct currently least-loaded new vertices. Inductively
the loads differ by at most one, so the final maximum load is
$\lceil q/r\rceil$. We use the following cases:
\[
\begin{array}{c|c|c|c|c}
q&\text{maximum endpoint multiplicity}&r&
D_{\rm new}=r(7-r)-q&(6-r)/2+4/D_{\rm new}\\ \hline
6&2&2&4&3\\
8&2&2&2&4\\
10&4&4&2&3.
\end{array}
\]
The new degrees are at most $6$ and $D_{\rm new}>0$, so each replacement
is nonregular. The new clique joins every component left after cap
deletion, and the graph is simple. In particular the $q=10$ row covers
\emph{all} endpoint coincidences, since no outside vertex can meet more
than the four vertices of $B$.

For this port-preserving clique, Lemma~\ref{lem:foundation-calculus}
has $q'=q$, $E=(s+2)a$, and $A=r(7-r)=q+D_{\rm new}$.
Its optimized gain beyond deletion is
$(s^2/q+4/D_{\rm new})a^2$, attained at
$y=2a/D_{\rm new}$, $h=y-sa/q$.
The $6-r$ insertions add $((6-r)/2+o(1))a^2$.
Each budget in the final column strictly exceeds
the corresponding bound in \eqref{eq:r44-base-table}. This excludes
all three rows, including every case with three missing boundary edges.

\emph{High endpoint multiplicity when $q=6$ or $q=8$.}
The only cases left have an exterior endpoint occurring at least three
times. Let $k$ be the number of distinct exterior endpoints. Then
$2\leq k\leq4$ for $q=6$, and $3\leq k\leq6$ for $q=8$.
Delete $C$ and add one new vertex adjacent once to each distinct exterior
endpoint. Its degree is at most $6$. An old endpoint of multiplicity $m$
now has degree $7-m\leq6$, and the total deficiency is
$6+q-2k>0$. The new star connects every remaining component.

Put $E=\sum_{j=1}^kp_j$, counting distinct endpoints once.
Lemma~\ref{lem:foundation-calculus}, with $r=1,e=0,q'=k$,
and five insertions give normalized gain
\begin{equation}\label{eq:r44-dedup-gain}
 F=\frac{qE^2-2kEs+6s^2}{6q-k^2}+\frac52-L.
\end{equation}
The denominator is positive in all the remaining cases.

Here is an exact finite certificate of $F>0$ for all possible endpoint
incidences; its construction also explains completeness of the enumeration.
Let $N$ be the $4\times k$ binary incidence matrix between $B$ and the
distinct exterior endpoints. Its row sums are $q_i$, its columns are
nonzero, and at least one column has sum at least three. Put
$c=\max_i b_i$, $\delta_i=c-b_i\geq0$, and
$w_j=p_j-c\geq0$. With $A_H$ the adjacency matrix of $H$, the equations
become
\begin{equation}\label{eq:r44-standard-polytope}
 \left[7I+A_H-\frac32J\ \bigm|\ N\right]
       \binom{\delta}{w}=\frac12\mathbf1,
 \qquad \delta,w\geq0.
\end{equation}
The reconstruction is
$c=(5+\sum_i\delta_i)/4$, $b_i=c-\delta_i$, $p_j=c+w_j$.
Summing the four equations gives
$\sum_iq_i\delta_i+\sum_j m_jw_j=2$, where $m_j$ is the positive
column sum. Thus this polytope is compact. The first four columns are
strictly diagonally dominant and nonsingular, so its constraint rank
is four. Every vertex is therefore found by choosing four basic variables,
solving the corresponding rational linear system, and retaining the
nonnegative solutions.

Column permutations and automorphisms of $H$ leave exactly thirty-eight
incidence orbits. For every one, evaluate \eqref{eq:r44-dedup-gain} at all
vertices $v_i$ of \eqref{eq:r44-standard-polytope}, and also evaluate
\[
 B_{ij}=2F\left(\frac{v_i+v_j}{2}\right)
               -\frac{F(v_i)+F(v_j)}2.
\]
The exact least coefficients, including the diagonal coefficients
$F(v_i)$, are
\[
\begin{array}{c|c|c|c}
H&k&\text{incidence orbits}&\text{least coefficient}\\ \hline
K_2&2&2&19/484\\
K_2&3&4&1/18\\
K_2&4&2&123/1210\\
K_{1,2}&3&4&41/858\\
K_{1,2}&4&13&1/16\\
K_{1,2}&5&10&2/23\\
K_{1,2}&6&3&104/363.
\end{array}
\]
These are rational computations, reproduced by
\texttt{background/round2-r44-dedup-certificate.py}; its JSON records
the incidence representatives and every basic feasible vertex.
For $z=\sum_i\theta_i v_i$, $\theta_i\geq0$, $\sum_i\theta_i=1$,
the quadratic identity
\[
 F(z)=\sum_i\theta_i^2F(v_i)
          +2\sum_{i<j}\theta_i\theta_jB_{ij}
\]
shows that the positive coefficient table proves $F(z)\geq19/484$ on
every relevant polytope, not merely at its vertices.

Every coefficient is positive, so every remaining pattern contradicts
extremality by the common quadratic and insertion lemmas.
\end{proof}

\subsection{The two remaining degree sequences}
\begin{theorem}[Two remaining degree sequences]\label{thm:two-profiles}
There is $n_0$ such that, for every $n\geq n_0$, a connected nonregular
graph of order $n$ and maximum degree six maximizing its adjacency
spectral radius has one of the degree sequences
\[
 (6^{n-1},2),\qquad (6^{n-1},4).
\]
Here $6^m$ denotes $m$ repetitions of the degree six. In particular,
there is exactly one deficient vertex, and its degree is two or four.
The total degree deficiency is therefore either four or two.
\end{theorem}
\begin{proof}
The conditions $r_i\ge1$ and $D\le6$ leave the twelve profiles
listed above.
Proposition~\ref{prop:no-four-deficient} removes the two four-vertex
profiles. Propositions~\ref{prop:no-two-one-three},
\ref{prop:round2-no-r33}, \ref{prop:no-three-two-three-three},
\ref{prop:no-r24}, and~\ref{prop:round2-no-r44} remove all remaining
profiles except $(s,r)=(1,(2)),(1,(4))$. (The initial deletion also
removed $(3,(2,2,2))$.) Since $d_i=s-1+r_i$, these are precisely the
two asserted sequences. Each of the finitely many exclusions has a
fixed strict margin, so their thresholds have a common upper bound.
\end{proof}

\section{Canonical structure of large extremizers}
\label{sec:global-structure}

By Theorem~\ref{thm:two-profiles}, a sufficiently large extremizer has
one deficient vertex $u$, of degree two or four. It is the unique Perron
minimum: a regular vertex at a global minimum would give
$\rho(G)x_v=\sum_{w\sim v}x_w\ge6x_v$. We show that an uninterrupted
standard chain starts at $u$ and leaves only a bounded terminal head.
We use ordered separating vertices, not a classification of the whole
block tree; the intervening induced graphs may have internal branches.

\subsection{Ordered intervals and the regular-graph inputs}

Write $\mathcal E_H(z)=\sum_{vw\in E(H)}(z_v-z_w)^2$, also denoted
by $E_H(z)$. The trial criterion is \eqref{eq:improving-trial}.
For a connected graph $J$, a \emph{Fiedler vector} is a nonzero
vector for the second Laplacian eigenvalue $\lambda_2(L(J))$;
it is orthogonal to the constant vector. This terminology comes from
Fiedler's algebraic connectivity~\cite{fiedler}.

Fix an ordering $v_1,\ldots,v_N$ in which a vector $z$ is nondecreasing,
and put $a_i=z_{v_{i+1}}-z_{v_i}$ for $1\le i<N$. Its cut current is
\[
 c_i=\sum_{\substack{v_jv_h\in E(J)\\j\le i<h}}(z_{v_h}-z_{v_j}).
\]
Each edge contributes its total difference times the sum of the
$a_i$ across the cuts it crosses. Hence
$\mathcal E_J(z)=\sum_{i=1}^{N-1}a_ic_i$.
If $L(J)z=\mu z$ and $\sum_vz_v=0$, summing the eigen-equations on a
prefix gives
\[
 c_i=-\mu\sum_{j\le i}z_{v_j}=\mu\sum_{j>i}z_{v_j}.
\]
In particular every proper cut has positive current when $\mu>0$ and
$z$ is a nonconstant increasing mean-zero vector. For a Perron ordering
of a graph with its only deficient vertex below the cut, the same
suffix identity holds because all vertices in that suffix are regular.

An \emph{ordered separating singleton} is a vertex $v_i$ with nonempty
sets on both sides such that no edge joins an earlier vertex to a later
vertex after $v_i$ is removed. In a six-regular graph its type is
$k\in\{2,4\}$ when it has $k$ neighbors on its right and $6-k$ on its
left. These are the two types called $P,Q$ in \cite{ag}.
A \emph{standard gap} is an interval of seven differences whose two
endpoint vertices are ordered separating singletons of the same type.
The graph $M_6$ denotes the underlying unoriented graph of $C_2$ or
$C_4$; both have clique layers $1,2,4,1$, up to reversal.

Select all standard gaps. Their difference intervals have disjoint
interiors: their induced canonical blocks, identified below, cannot
have overlapping interiors. The nonempty intervals of differences
remaining between them, and at the two ends, are called
\emph{exceptional intervals}. An interior exceptional subgraph includes
both endpoint vertices; an end subgraph includes its attachment vertex.
Thus consecutive pieces may share a singleton. An exceptional interval
contains no standard gap. We use these definitions in the exact regular
completion and then restrict them to its positive copy.
Every induced interval between consecutive separating vertices is connected:
a simple path between two of its vertices cannot leave and return through
the same boundary, and cannot pass from one boundary to the other outside
the interval, since either boundary separates earlier from later vertices.
The same argument applies to an initial or terminal interval. Thus these
pieces are connected even when their interiors have branches. Their only
possible exterior edges are incident with the boundary singletons.

A connected simple two-terminal graph $(H,s,t)$ is \emph{admissible of
type $(k,l)$}, for $k,l\in\{2,4\}$, if its terminal degrees are
$d_H(s)=k$ and $d_H(t)=6-l$, and all its other degrees are six.
Using the Dirichlet principle for unit-conductance networks
\cite{ds,bapat}, its effective resistance $R_H$ between $s$ and $t$
is defined by
\[
 R_H^{-1}=\min\{\mathcal E_H(z):z_s=0,\ z_t=1\}.
\]
The minimizing vector is harmonic at all nonterminal vertices and
lies in $[0,1]$. An \emph{admissible end} is a connected simple rooted
graph $(H,r)$ whose root has degree $p\in\{2,4\}$ and whose $b$ other
vertices have degree six. Define
\[
 A_H=L(H)[V(H)\setminus\{r\}]=6I-A(H-r),\qquad
 T_H(t)=\mathbf1^T(A_H-tI)^{-1}\mathbf1
\]
whenever the inverse exists. Finally, put
\[
 \phi(k)=\frac12\left(\frac1k-\frac1{6-k}\right)
        =\frac1k-\frac38\quad(k\in\{2,4\}).
\]

The following statements specify the external estimates used in this
section. They are the degree-six instances of the indicated results;
none assumes that a regular completion of an adjacency extremizer is
itself an exact regular minimizer.

\begin{lemma}[Regular stability and ordered intervals]
\label{lem:ag-ordered-input}
The results of Abdi--Ghorbani give the following estimates.
\begin{enumerate}
\item The minimum of $\lambda_2(L(J))$ over connected six-regular graphs
of order $N$ is $8\pi^2N^{-2}+O(N^{-3})$.
There are constants $C,N_0$ such that, if $N\ge N_0$,
$0\le\epsilon\le1$, and
$N^2\lambda_2(L(J))\le8\pi^2+\epsilon$, standard gaps in a Fiedler
ordering cover all but $C(\epsilon+N^{-1})^{1/3}N$ vertices. Their
induced subgraphs are actual $M_6$ blocks on one path of the block tree.

\item For an increasing vector on a six-regular graph, an interval
whose boundaries are ordering ends or separating singletons of type
$2$ or $4$ has a partition into intervals $I$ of bounded positive
length. There are bounded positive numbers $R_I$ and bounded endpoint
corrections $\psi_I^-,\psi_I^+$ such that
\[
 \Delta_I:=\sum_{i\in I}a_i\le R_I\max_{i\in I}c_i,
 \qquad R_I\le |I|/8+\psi_I^--\psi_I^+.
\]
Corrections agree at shared endpoints and hence telescope. On an
interval between terminals of type $(k,l)$ their total is
$\phi(k)-\phi(l)$. Each partition interval is either strict, with a
fixed positive saving in the latter inequality, or has length seven
and ends at a separating singleton of type $2$ or $4$. A nonstrict
interval starting at such a singleton is a standard gap. In an
initial segment of $L$ differences containing no standard gap, or in
an entire interval between separating singletons containing none,
at least $cL-C$ partition intervals are strict, for constants $c>0,C$.
The same statements hold for an admissible end after completing its
root on the other side.
\end{enumerate}
\end{lemma}
The first part is \cite[Theorem~4.1, its proof, and Corollary~6.2]{ag}.
The second part is \cite[Lemmas~3.17--3.18]{ag}. In particular it applies
to arbitrary increasing vectors, before eigen-equations are imposed.

\begin{lemma}[Resistance and end comparisons]
\label{lem:ag-boundary-input}
For the admissible graphs defined above the following hold.
\begin{enumerate}
\item If $|V(H)|=m$, then
\[
 R_H\le(m-1)/8+\phi(k)-\phi(l).
\]
Equality holds precisely for $k=l$ and a consistently oriented chain
of copies of $C_k$ with the specified outer terminals.
For each type $(k,l)$ and every sufficiently large $m$ there is an
admissible comparison graph $J_m$ of that order satisfying
$R_{J_m}\ge(m-1)/8-C$.
\item For an admissible end with $b$ nonroot vertices,
$\lambda_{\min}(A_H)\ge b^{-2}$. For $0\le tb^2\le1/2$, the vector
$(A_H-tI)^{-1}\mathbf1$ is positive and
$T_H(0)\le T_H(t)\le T_H(0)/(1-tb^2)$.
For fixed $0<\xi\le1/2$, if its increasing ordering, with root value
zero, has no standard gap in its first $\lfloor\xi b\rfloor$
differences, then
\[
 T_H(t)\le b^3/24-c_\xi b^3+C_\xi b^2+Ctb^5,
 \qquad c_\xi>0.
\]
For each root degree $p\in\{2,4\}$ and all sufficiently large $b$,
there is an admissible end $E_b$ with that root degree and exactly
$b$ nonroot vertices satisfying $T_{E_b}(0)\ge b^3/24-Cb^2$.
\end{enumerate}
\end{lemma}
These are \cite[Theorem~5.1 and Lemmas~5.4, 5.6--5.7]{ag}. The comparison
orders have no residue restriction. The constants are uniform over
the four terminal types and the two root degrees; $c_\xi,C_\xi$ may
depend on $\xi$.

We also record explicitly the fixed-size interchange formula. For an
admissible $H$ of type $(k,l)$ and order $m$, set
\[
 r_H=R_H,\quad r_C=7/8,\quad \nu_H=m-1,\quad
 \delta_H=\nu_Hr_C-7\{r_H+\phi(l)-\phi(k)\}.
\]
For a fixed two-terminal piece $P$ and fixed outside values $a,b$,
restrict $t\ge0$ to values for which its free-vertex Dirichlet matrix
minus $tI$ is positive definite. In particular this holds for all
sufficiently small $t$, because $P$ is connected. Let $q_P(t;a,b)$
be the minimum of $\mathcal E_P-t\|z\|_*^2$ subject to those endpoint
values, where
\[
 \|z\|_*^2=\sum_{v\text{ nonterminal}}z_v^2+(a^2+b^2)/2.
\]
The half weights count a shared terminal exactly once when pieces
are joined.

\begin{lemma}[Bounded interchange formula]
\label{lem:ag-interchange-input}
There is a real constant $W_H$, depending only on $H$ and its ordered
terminals, such that for $r=r_H+r_C$, $c=(a+b)/2$, and $J=(b-a)/r$,
\[
 q_{HC_l}(t;a,b)-q_{C_kH}(t;a,b)
 =2t\delta_HcJ+2tr_CW_HJ^2+O(t^2(a^2+b^2)).
\]
For any fixed bound on $m$, the coefficient $W_H$, the remainder, and the interval of
sufficiently small $t\ge0$ are uniform over the admissible graphs
and over $a,b\in\mathbb R$.
\end{lemma}
This is \cite[Lemma~5.11]{ag}. The two products mean identification
of their adjacent singleton terminals. Their common terminal has
degree six, and both products have type $(k,l)$ and the same order.
The accompanying perturbation estimate
\cite[Lemma~5.3]{ag} follows by completing the square: if $B$ is the
positive definite matrix for the free vertices at $t=0$, $f_0$ the
harmonic minimizing vector on them, and $\omega$ the fixed boundary
norm, then
\[
 q(t)=q(0)-t(\|f_0\|^2+\omega)
       -t^2f_0^T(B-tI)^{-1}f_0,
 \qquad f_t-f_0=t(B-tI)^{-1}f_0.
\]
We use it only when $B-tI$ is positive definite.

\subsection{An exact Fiedler completion for a sole deficient vertex}

\begin{lemma}[Eight-vertex symmetric completion]
\label{lem:exact-fiedler-completion}
Let $G$ be a connected simple graph whose degrees are six except at a
single vertex $u$, whose degree is $6-D$, where $D\in\{2,4\}$.
Put $\lambda=\rho(G)$ and $\mu=6-\lambda$. There is a connected simple
six-regular graph $\widehat G$ of order $2|V(G)|+8$ with the following
property. If
\[
 \mu<\begin{cases}3-\sqrt7,&D=2,\\5-\sqrt{17},&D=4,\end{cases}
\]
then $\lambda_2(L(\widehat G))=\mu$ is simple. Its Fiedler vector is
exactly $(x,-x,0)$, up to a scalar, where $x$ is the Perron vector of
$G$ and the zero entries are on the eight new vertices.
\end{lemma}
\begin{proof}
Take copies $G_+,G_-$ and an eight-vertex gadget $H$. For $D=2$, let
$H$ be the complement of two disjoint $K_{1,3}$'s and designate their
centers; for $D=4$, use the complement of $K_4\cup2K_2$ and designate
the $K_4$ vertices. Join every designated vertex to both copies of $u$.
Designated gadget vertices originally have degree four and the others
have degree six, so the result is simple, connected, and six-regular.
Put $K_G=6I-A(G)$, $K_H=6I-A(H)$, and let $b$ indicate the designated
vertices. Their equitable partitions have quotients
\[
 \begin{pmatrix}1&3\\1&5\end{pmatrix}\ (D=2),\qquad
 \begin{pmatrix}0&4\\4&2\end{pmatrix}\ (D=4).
\]
Their positive Perron vectors lift to $H$, giving
$\rho(H)=3+\sqrt7$ and $1+\sqrt{17}$, respectively. Thus the stated
bound is exactly $\mu<\lambda_{\min}(K_H)$.

Copy interchange fixes $H$ and splits the Laplacian into invariant
antisymmetric and symmetric subspaces. On the first, it is $K_G$,
whose simple smallest eigenvalue is $\mu$ with vector $(x,-x,0)$.
On the second, in orthonormal coordinates, it is
\[
 \mathcal L_+=\begin{pmatrix}
 K_G&-\sqrt2e_ub^T\\-\sqrt2be_u^T&K_H
 \end{pmatrix}.
\]
For $0<t<\mu$, the first block of $\mathcal L_+-tI$ is positive
definite; its Schur complement is
\[
 K_H-tI-2[(K_G-tI)^{-1}]_{uu}bb^T.
\]
It is positive definite minus a rank-one nonnegative matrix, so has
at most one negative eigenvalue. The constant vector supplies one,
since its Laplacian eigenvalue is zero. Thus no positive symmetric
eigenvalue lies below $\mu$.

Nor can it equal $\mu$: for a corresponding vector $(y,z)$,
multiplication of the first block equation by $x^T$ gives $b^Tz=0$.
Hence $y=\alpha x$, and the second equation gives
$z=\sqrt2\alpha x_u(K_H-\mu I)^{-1}b$.
Positive definiteness and $b\ne0$ imply $\alpha=0$ and then $y=z=0$,
a contradiction. The smallest positive eigenvalue is therefore
$\mu$, simple and antisymmetric.
\end{proof}

For large extremizers $\mu\to0$, so the lemma applies. The Fiedler
ordering consists of the negative copy in reverse Perron order, the
zero gadget, and the positive copy in Perron order. The completion is
nearly minimal in the regular class; exact regular minimality is not
asserted or used.

\subsection{Ordered canonical blocks and exceptional intervals}

\begin{proposition}[Canonical-block coverage]\label{prop:global-chain-coverage}
For every sufficiently large extremizer $G$ of order $n$, standard gaps
in its Perron ordering are actual $M_6$ blocks and cover all but
$O(n^{2/3})$ vertices. Moreover
$6-\rho(G)=2\pi^2n^{-2}+O(n^{-3})$.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:two-profiles} and Lemma~\ref{lem:all-order-upper}
permit the exact completion of Lemma~\ref{lem:exact-fiedler-completion}:
its order is $N=2n+8$ and its Laplacian gap is
$\mu=6-\rho(G)$. The lower bound in
Lemma~\ref{lem:ag-ordered-input}(1) gives
$\mu\ge8\pi^2/N^2-O(N^{-3})=2\pi^2/n^2-O(n^{-3})$;
the reverse inequality follows from Lemma~\ref{lem:all-order-upper}.
Hence $N^2\mu\le8\pi^2+O(N^{-1})$, and the stability assertion
leaves $O(N^{2/3})$ vertices outside its standard gaps.
The positive copy is a consecutive interval of the exact Fiedler
ordering, in precisely the Perron order. Except for boundedly many
blocks meeting the connector, every selected block in that copy is
an actual block of $G$: any larger two-connected subgraph in $G$
would remain one in the completion. Its boundaries are ordered
separating singletons. Restricting the coverage to this copy proves
the assertion, without any condition on $G-u$ or its block tree.
\end{proof}

We will use the following consequence of the ordered-interval input.
Let an interval $H$ contain no standard gap, have $m$ vertices and
endpoint values $a<b$, and have only regular interior vertices.
Suppose its values have absolute value at most $M$ and its current
satisfies $c_i-c_{i-1}=-\mu x_{v_i}$ at interior cuts, as in the
exact completion. Set $\Delta=b-a$. For all sufficiently large $m$,
\begin{equation}\label{eq:global-R2}
 E_H(x)\ge\frac{8+\eta}{m}\Delta^2-C\mu M\Delta,
 \qquad \eta>0. 
\end{equation}
Indeed currents vary by at most $C\mu M$ on each bounded partition
interval $I$ of Lemma~\ref{lem:ag-ordered-input}(2), so
\[
 E_I\ge\Delta_I\max_{i\in I}c_i-C\mu M\Delta_I
       \ge\Delta_I^2/R_I-C\mu M\Delta_I.
\]
At least $cm-C$ intervals have a fixed resistance saving. Telescoping
the endpoint corrections gives $\sum_I R_I\le m/(8+\eta)$ for
large $m$, and Cauchy--Schwarz proves \eqref{eq:global-R2}.
All constants are uniform over the endpoint types.

\subsection{Bounded regular exceptions and their location}

Work in the increasing Perron ordering supplied above. Include shared
boundary singletons in each exceptional region. The initial region contains
$u$; all other regions have regular interior vertices and are admissible
ends or two-terminal graphs. Their orders are $O(n^{2/3})=o(n)$.

\begin{proposition}\label{prop:regular-exceptions-bounded}
For every sufficiently large adjacency extremizer of maximum degree
six, every regular exceptional interval has bounded order, uniformly
over the extremizer and its order. This includes the terminal exception at the maximum
end of the Perron ordering.
\end{proposition}
\begin{proof}
We argue by contradiction along a sequence of exceptional intervals
whose orders tend to infinity. An interval far from the upper end is
replaced using its resistance; an interval close to that end is
absorbed into an end subgraph and compared through $T_H$.
Write $\mu=6-\rho(G)=O(n^{-2})$, and use the increasing Perron order.
Every interval in question avoids the deficient vertex. The
separating-singleton property of standard gaps implies that an
interior regular exception $H$ is an admissible two-terminal graph
with boundary degrees in $\{2,4\}$; an upper end is an admissible
one-terminal graph. All its nonterminal vertices have degree six.
The exceptional orders are $O(n^{2/3})=o(n)$.

For an interior exception write $m=|V(H)|$, $a<b$ for its endpoint
coordinates, $\Delta=b-a$, and $M=b>0$. All its values lie in $[a,b]$.
Summing the regular equations over an upper suffix gives its cut
current as $c_i=\mu\sum_{v>i}x_v>0$. In particular, if there are $t$
vertices beyond $H$, then
\begin{equation}
 E_H(x)\ge\mu tM\Delta.                              \label{eq:global-R1}
\end{equation}
The second lower bound is \eqref{eq:global-R2}.

Suppose that a sequence of such intervals has $m\to\infty$. First
assume $t\ge Km$, where $K$ is a large fixed constant. By \eqref{eq:global-R1}, the
error in \eqref{eq:global-R2} is at most $CE_H/t$, whence, for large $m$,
$E_H\ge(8+\eta/2)\Delta^2/m$. The same-order, same-boundary-degree
comparison graph of Lemma~\ref{lem:ag-boundary-input} has effective resistance
at least $(m-1)/8-C$, and therefore a harmonic vector with the same
endpoints saving at least a fixed fraction $\chi E_H$ of the energy.
Every changed coordinate remains in $[a,b]$. The loss of squared
norm is at most $2mM\Delta$, while the defect contribution to
$x^T(6I-A)x$ is unchanged. Taking $K>2/\chi$ makes the energy saving
larger than $\mu$ times this possible norm loss. The resulting
connected graph has the same order and degrees, contradicting
adjacency extremality.

If $t<Km$, include the whole upper end up to the lower endpoint of
$H$, and use that endpoint as root $r$. The resulting admissible
end has $b$ nonroot vertices with $m-1\le b\le(K+1)m$ and $b=o(n)$.
For a terminal exception take that end itself. Denote the resulting
end again by $H$, retaining $m$ for the order of the original exceptional
interval. With $A_H=6I-A(G[H-r])$, the regular equations give
\begin{equation}
 x_{H-r}=x_r\bigl({\bf1}+\mu(A_H-\mu I)^{-1}{\bf1}\bigr).
                                                               \label{eq:global-R3}
\end{equation}
The root coordinate is positive. The first $m-1$ differences in this
resolvent ordering have no standard gap. Choose fixed
$\xi=1/[4(K+1)]$. Since $\mu b^2=o(1)$, Lemma~\ref{lem:ag-boundary-input} gives
$T_H(\mu)\le b^3/24-c_\xi b^3+O_\xi(b^2)+O(\mu b^5)$,
whereas $T_{E_b}(0)\ge b^3/24-O(b^2)$. The negative cubic term
dominates both errors as $m$, and hence $b$, tend to infinity. Thus
\[
 T_H(\mu)<T_{E_b}(0)\le T_{E_b}(\mu),\qquad
 T_J(t)={\bf1}^T(A_J-tI)^{-1}{\bf1},
\]
for sufficiently large $m$. Both end Dirichlet matrices minus
$\mu I$ are positive definite, by their lower bound $b^{-2}$.
For prescribed root value $x_r$, the minimum of the end energy
minus $\mu$ times its nonroot squared norm is exactly
$-x_r^2(b\mu+\mu^2T_J(\mu))$, by completing the square.
Replacing $H$ by $E_b$ therefore strictly lowers
$x^T(6I-A)x-\mu\|x\|^2$. It preserves all degrees, order and
connectedness, and avoids the deficient vertex. This is again a
contradiction. Hence no regular exceptional order is unbounded.
\end{proof}

\begin{proposition}\label{prop:regular-exceptions-at-head}
For every sufficiently large adjacency extremizer of maximum degree
six, every regular exceptional interval
lies within a bounded number of vertices of the maximum end of
the Perron ordering.
\end{proposition}
\begin{proof}
The terminal exception is bounded by
Proposition~\ref{prop:regular-exceptions-bounded}. Every interior
regular exception $H$ has standard blocks immediately on both
sides. Its bounded order lets us use the finite family of
two-terminal interchanges of \cite[Lemmas~5.11--5.12]{ag}. We explain
the positive-ground-state modifications, including which end matters.

Put $r_C=7/8$, $r_H=R_H$, $\nu_H=|H|-1$, and
\[
 \delta_H=\nu_Hr_C-7\{r_H+\phi(l)-\phi(k)\}.
\]
Here $k,l\in\{2,4\}$ are the boundary types. The resistance equality
case gives $\delta_H>0$: if $H$ were a standard chain, the regular
equations would make its natural interface currents positive and
monotone along this positive interval, so its natural order would
be the inherited order and it would contain standard gaps. The
finite family therefore has a uniform positive lower bound for
$\delta_H$.

Let $c_H$ be the midpoint of the two endpoint coordinates, and
$I>0$ their difference divided by $r_H$. Let $M$ be the maximum of the
coordinates on the three consecutive pieces $C_k,H,C_l$. The
Dirichlet perturbation estimate gives $M\le C(c_H+I)$ and an
$O(\mu M)$ error between actual and harmonic currents. For the unions on the left and right, respectively, these estimates
give
\[
 c_L=c_H-r_CI/2+O(\mu M),\quad
 c_R=c_H+r_CI/2+O(\mu M),\quad
 J_L=I+O(\mu M),\quad J_R=I+O(\mu M).
\]
For sufficiently small $\mu$, each fixed-boundary Dirichlet matrix
minus $\mu I$ is positive definite, uniformly over the finite family.
The old Perron restriction therefore minimizes the local quadratic
form with its endpoints fixed. Lemma~\ref{lem:ag-interchange-input}
applies to both unions. The sum of
the changes in energy minus $\mu$ times squared norm for the two
interchanges
\[
 C_kH\longmapsto HC_l,\qquad HC_l\longmapsto C_kH
\]
is
\begin{equation}
 -2\mu\delta_Hr_C I^2+O(\mu^2M^2).                   \label{eq:global-R4}
\end{equation}
Indeed the terms containing $c_H$ and $W_H$ cancel between the two
directions, while $c_L-c_R=-r_CI+O(\mu M)$ gives the displayed
leading term. These are same-order degree-preserving replacements;
the defect term stays fixed. Unlike the regular Laplacian problem,
the adjacency variational principle has no mean-zero constraint, so
no centering correction is needed.

Choose a large fixed $K$. If $c_H\le KI$, then $M=O_K(I)$ and \eqref{eq:global-R4}
is negative for large $n$, a contradiction. Otherwise $c_H>KI$.
Let $t$ be the number of vertices above these three pieces. Their
last singleton has coordinate at least $c_H/2$ for large $K$, so
its outgoing current is at least $\mu tc_H/2$. It also equals
$I+O(\mu M)$. Consequently
\[
 \mu M/I\le C/t
\]
if $t$ exceeds a fixed constant. The right interchange
$HC_l\mapsto C_kH$ has leading change
$-2\mu\delta_Hc_RJ_R$, where
$c_R=c_H+r_CI/2+O(\mu M)$ and $J_R=I+O(\mu M)$.
Its other first-order term is $O(\mu I^2)$ and its remainder is
$O(\mu^2M^2)$. Choose $K$ large to absorb the former, then $t$ large
to absorb the latter. The change is strictly negative, again a
contradiction. Thus $t$ is uniformly bounded. Adding the bounded
sizes of $H$ and its two neighboring blocks proves the assertion.
\end{proof}

\subsection{The initial deficient region}

\begin{proposition}\label{prop:bounded-central-defect}
The initial region from the deficient vertex to the first standard block
has bounded order, uniformly over all sufficiently large extremizers.
\end{proposition}
\begin{proof}
In the exact completion the deficient vertex $u$ is an ordered separating
singleton: its $\delta=6-d_G(u)$ gadget neighbors precede it, all its
$d_G(u)$ positive-copy neighbors follow it, and no edge bypasses $u$
between these sets. Thus the initial region $H$ from $u$ to the first
standard block's lower singleton $r$ is an admissible ordered interval.
If $u=r$ there is nothing to prove. Otherwise put
$k=d_G(u)\in\{2,4\}$, $p=d_H(r)\in\{2,4\}$,
$m=|H|-1$, $h=x_u$ and $a=x_r$. Every value on $H$ lies in $[h,a]$,
and $H$ contains no standard gap.

Suppose $m\to\infty$ along a sequence. Coverage gives $m=o(n)$, while
$\mu=O(n^{-2})$. Applying \eqref{eq:global-R2}, and decreasing its
fixed positive constant slightly to replace $m+1$ by $m$, yields
\[
 E_H(x)+\delta h^2
 \ge \frac{8+\eta}{m}(a-h)^2+\delta h^2-C\mu a^2
 \ge \frac{a^2}{m/(8+\eta)+1/\delta}-C\mu a^2.
\]
The second inequality minimizes the quadratic in $h$. Since
$\mu m=o(1)$, its right side is at least
$(8+\eta/2)a^2/m$ for all sufficiently large $m$.

Lemma~\ref{lem:ag-boundary-input}(1) provides, at this same order
$m+1$, a connected simple comparison of type $(p,\delta)$, with
terminal degrees $p,k$, all other degrees six, and resistance
$R\ge m/8-C_0$. Attach its degree-$p$ terminal at the unchanged
$r$ and make its degree-$k$ terminal the new deficient vertex.
Keeping the root value $a$, choose harmonic interior values and
optimize the deficient value $z$. The new end energy is
\[
 \min_z\{(a-z)^2/R+\delta z^2\}
 =\frac{a^2}{R+1/\delta}\le\frac{8a^2}{m}+O(a^2/m^2).
\]
All new coordinates lie in $[0,a]$. The replacement saves at least
$ca^2/m$ in the gap energy, whereas loss of squared norm is at most
$ma^2$. Since $\mu m^2=o(1)$, the saving exceeds $\mu$ times this loss.
The new graph has the original order and unique deficient degree,
is simple and connected, and contradicts \eqref{eq:improving-trial}.
Thus the initial orders are uniformly bounded.
\end{proof}

\subsection{Eliminating the deficient end before the canonical chain}

\begin{proposition}[The canonical chain starts at the deficient vertex]
\label{prop:no-low-cap}
For all sufficiently large degree-six adjacency
extremizers, the sole deficient vertex is the outer singleton of the
first standard $M_6$ block in its increasing Perron ordering. There is
no nonempty exceptional end preceding that block.
\end{proposition}
\begin{proof}
If nonempty initial regions persist at unbounded orders,
Proposition~\ref{prop:bounded-central-defect} lets us pass to a fixed
rooted region $H$. Write $u$ for its deficient vertex, $r$ for its
attachment, $k=d(u)$, $\delta=6-k$, $p=d_H(r)\in\{2,4\}$,
$m=|H|-1>0$, and $a=x_r$. The only exterior edges meet $r$;
all other vertices except $u$ have degree six. Put
$W=\delta x_u=\mu\sum_vx_v$. The mass profile gives
\begin{equation}\label{eq:low-cap-flux-scale}
 W^2/(\mu M^2)\longrightarrow8,\qquad W=o(M).
\end{equation}
Let $R_H$ be the resistance between $r,u$ and $R=R_H+1/\delta$,
the resistance after attaching a zero ground to $u$ with conductance
$\delta$. The grounded Dirichlet matrix on $H-r$ is positive definite.
Its analytic resolvent, applied to
$(6I-A(H-r)-\mu I)x_{H-r}=a\,b$ with $b$ the indicator of $N_H(r)$,
gives the zero-frequency voltage--current relation and its error:
\begin{equation}\label{eq:low-cap-resistance-limit}
 a=RW+O(\mu W),\qquad x_v=O(W)\quad(v\in H).
\end{equation}
Summing the grounded equations gives current
$J=\sum_{v\in N_H(r)}(a-x_v)=W-\mu\sum_{H-r}x_v=W+O(\mu W)$.

Delete $H-r$, leaving a connected graph $G_0$ whose sole deficient
vertex is $r$, of degree $6-p$. For the restricted vector $z$ and
$F_0=\lambda I-A(G_0)$, only row $r$ of $F_0z$ is nonzero, with
value $pa-J$. Hence, shifting all retained coordinates by
$t=-a+W/p=O(W)=o(M)$ gives
\begin{align*}
 (z+t\one)^TF_0(z+t\one)
 &=pa^2-aJ+2t(pa-J)+(p-\mu(n-m))t^2\\
 &=aW-W^2/p+o(W^2)
  =\bigl(R-1/p+o(1)\bigr)W^2.
\end{align*}
Here \eqref{eq:low-cap-resistance-limit} and $\mu n\to0$ control all
errors. Lemma~\ref{lem:many-head} restores the $m$ deleted vertices,
avoiding the fixed $O(W)$ cap, and lowers this form by
$(m+o(1))\mu M^2=(m/8+o(1))W^2$. It applies after the shift because
$t=o(M)$. The final graph is connected, simple, of the original order,
and has only $r$ deficient. Extremality consequently requires
\begin{equation}\label{eq:low-cap-necessary}
 R\ge m/8+1/p.
\end{equation}

But $H$, ordered from $r$ to $u$, is admissible of type $(p,\delta)$.
Lemma~\ref{lem:ag-boundary-input}(1) gives
$R_H\le m/8+\phi(p)-\phi(\delta)$, so $R\le m/8+1/p$.
Equality requires $p=\delta$ and a consistently oriented standard
chain. In that chain, clique twins have equal Perron values and
summing the regular equations above each interface gives a strictly
positive current. Successive layer values therefore increase away
from $u$. Since $u$ is a separating singleton in the completion,
the first block would be a standard gap, contrary to the definition
of $H$. Thus the resistance bound is strict. Its fixed gap makes the
final trial form negative at large orders, contradicting
\eqref{eq:low-cap-necessary}. Finiteness of bounded rooted regions
makes the exclusion uniform.
\end{proof}

\subsection{The canonical-chain conclusion}

\begin{theorem}[Global canonical-chain reduction]
\label{thm:global-canonical-chain}
There are constants $n_0,B$ such that every extremizer $G$ of order
$n\ge n_0$ is $E_k^q(F)$ for some $k\in\{2,4\}$, $q\ge1$, and a
connected simple $k$-rooted head $F$ with $|F|\le B$. Thus
$n=7q+|F|$, the outer singleton is the unique deficient vertex of
degree $k$, and the possible heads form a finite family independent of $n$.
\end{theorem}
\begin{proof}
The two-profile theorem and Proposition~\ref{prop:global-chain-coverage}
give ordered standard blocks with $O(n^{2/3})$ exceptional vertices.
Propositions~\ref{prop:regular-exceptions-bounded} and
\ref{prop:regular-exceptions-at-head} put every regular exception
within bounded distance in the ordering from its maximum end.
Absorb that entire bounded end, including its preceding singleton,
into $F$. Proposition~\ref{prop:no-low-cap} removes the initial
exception. An uninterrupted standard chain therefore starts at the
unique deficient vertex and ends at $F$.

At every shared singleton, degree six requires contributions $2+4$;
reversing orientation would instead give $2+2$ or $4+4$. All blocks
are therefore $C_k$, where $k$ is the first terminal's degree.
The final block contributes $6-k$ to the root of $F$, so its degree
inside $F$ is $k$. Ordered separation guarantees no other exterior
edges from $F$; its nonroot degrees are six, and it is connected by
the interval argument above. Each block adds seven vertices.
The uniform order bound gives finitely many rooted isomorphism classes.
\end{proof}

\section{Rooted responses and the head score}\label{sec:responses}
The eliminations in this section use Schur complements
\cite{schur}; the equitable quotient calculations use the standard
constant-on-cells subspace of a graph partition \cite{bh,haemers}.
We give the resulting matrices and identities explicitly.

We compare fixed heads after extending them to a common large order.
The two block orientations have conjugate response recurrences. Normalizing
by that conjugacy gives one comparison argument for both orientations.

\subsection{Grounded torsion and a common response}
Let $H$ be a $k$-rooted head of order $m$, with root $r$,
$K=6I-A(H-r)$, and $b$ the indicator of its root neighbors.
Since every core vertex has degree six in $H$,
$K\mathbf1=b$ and $\mathbf1^Tb=k$.
The matrix $K$ is positive definite: the connected nonregular graph $H$
has spectral radius less than six, as does its proper induced core.
Define the grounded torsion, Poisson vector, and rooted response by
\[
 \tau(H)=\mathbf1^TK^{-1}\mathbf1,\qquad y=K^{-1}\mathbf1,
 \qquad r_H(z)=e_r^T(zI-A(H))^{-1}e_r.
\]
Here $r_H$ is initially defined for $z>\rho(H)$ and extended as a
rational function. The nonnegative resolvent series shows $y>0$. Completing the square gives
\begin{equation}\label{eq:torsion-variational-paper}
 \tau(H)=\max_{w\in\mathbb R^{m-1}}(2\mathbf1^Tw-w^TKw),
 \quad
 \tau(H)-(2\mathbf1^Tw-w^TKw)=(w-y)^TK(w-y).
\end{equation}
For small real $t$, put $\tau_H(t)=\mathbf1^T(K-tI)^{-1}\mathbf1$.
The identities $(K-tI)^{-1}b=\mathbf1+t(K-tI)^{-1}\mathbf1$ and
$b^T(K-tI)^{-1}b=k+(m-1)t+t^2\tau_H(t)$ give, by elimination at the root,
\begin{equation}\label{eq:head-response-exact-paper}
 r_H(6-t)=\frac1{6-k-mt-t^2\tau_H(t)}.
\end{equation}
Thus
\begin{equation}\label{eq:head-response-expansion-paper}
 r_H(6-t)=\frac1{6-k}+\frac{mt}{(6-k)^2}
 +\frac{\tau(H)+m^2/(6-k)}{(6-k)^2}t^2+O_H(t^3).
\end{equation}
Solving the full Poisson equation similarly gives
\begin{equation}\label{eq:full-grounded-torsion-paper}
 \mathbf1^T(6I-A(H))^{-1}\mathbf1=\tau(H)+\frac{m^2}{6-k}.
\end{equation}
When $H$ occurs at the end of an extremizer and its root coordinate is
normalized to one, its core Perron coordinates satisfy
\begin{equation}\label{eq:head-poisson-limit-paper}
 x_{H-r}=\mathbf1+\mu(K-\mu I)^{-1}\mathbf1
       =\mathbf1+\mu y+O_H(\mu^2).
\end{equation}
Consequently finite-Perron ordering inequalities for a fixed recurrent
head imply weak Poisson ordering inequalities. A strict limit inequality
requires a separate proof.

\begin{lemma}[Transfer and normalization]\label{lem:d6-transfer}
For a scalar $z>5$, define
\[
 D=(z+1)(z-5),\quad B=\frac8D,\quad
 A_k=\frac{k(z-5+k)}D,\quad C_k=(z-A_k)A_{6-k}+B^2.
\]
Then $C_2=4(z-2)/(z-5)$, $C_4=2(z-4)/(z-5)$, and
\begin{equation}\label{eq:d6-transfer}
 r_{E_kH}(z)=\Phi_k(r_H(z)),\qquad
 \Phi_k(s)=\frac{1-A_{6-k}s}{z-A_k-C_ks}.
\end{equation}
Put $h_z(s)=[2(z-2)s-1]/(z-4)$ and $\mathcal D_k(s)=z-A_k-C_ks$.
As rational identities,
\begin{align}
 \Phi_4(h_z(s))&=h_z(\Phi_2(s)),\label{eq:d6-conjugacy}\\
 \mathcal D_4(h_z(s))&=\mathcal D_2(s).\label{eq:d6-denominator}
\end{align}
For $z>\max\{5,\rho(H)\}$, the inequality
$\mathcal D_k(r_H(z))>0$ implies $z>\rho(E_kH)$.
At $z=\rho(E_kH)>\max\{5,\rho(H)\}$ that denominator is zero.
\end{lemma}
\begin{proof}
The clique inverse
\[
 (zI-A(K_6))^{-1}=\frac I{z+1}+\frac J{(z+1)(z-5)}
\]
($J$ is the all-one matrix) contributes $A_k,A_{6-k}$ to the new and
old root diagonals and $B$ between them. Eliminating the old head gives
\[
 r_{E_kH}(z)=
 \frac1{z-A_k-B^2r_H(z)/(1-A_{6-k}r_H(z))},
\]
which is \eqref{eq:d6-transfer}. Substitution of the displayed rational
coefficients verifies both conjugacy identities.
For the last assertions, write $s=r_H(z)>0$.
Since $C_k=(z-A_k)A_{6-k}+B^2$, positivity of $\mathcal D_k(s)$ implies
\[
 0<s<\frac{z-A_k}{C_k}<\frac1{A_{6-k}}.
\]
The old-head rank-one update is therefore positive definite, and the
last scalar Schur complement is $\mathcal D_k(s)/(1-A_{6-k}s)>0$.
At the extension's Perron root, the preceding blocks are positive definite
(they are proper induced subgraphs), while the last Schur complement
vanishes. Here $1-A_{6-k}s=B^2/C_k>0$.
\end{proof}

Define the \emph{normalized response} by
$R_H(z)=h_z(r_H(z))$ for $k=2$ and $R_H(z)=r_H(z)$ for $k=4$.
Both orientations now satisfy
\[
 R_{E_kH}=\Phi_4(R_H),\qquad
 \mathcal D_4(R_H)=\mathcal D_k(r_H),\qquad
 \Phi_4'(s)=\frac{B^2}{\mathcal D_4(s)^2}>0.
\]
All uses of monotonicity below take place on intervals where the
denominator is positive; thus no pole is crossed.

\subsection{An exact tie and the comparison invariant}
\begin{theorem}[An exact Perron tie]\label{thm:d6-tie}
Let $S_k$ be obtained from $K_7$ by deleting a matching of size $k/2$
and adjoining a root to its $k$ endpoints, for $k\in\{2,4\}$.
For every $q\ge0$, the heads $G_{k,q}=E_k^qS_k$ have order $8+7q$,
degree sequences $(6^{7+7q},k)$, and equal spectral radii. In fact,
\begin{equation}\label{eq:d6-rooted-tie}
 (z-4)r_{G_{4,q}}(z)=2(z-2)r_{G_{2,q}}(z)-1.
\end{equation}
\end{theorem}
\begin{proof}
The partitions into the root, matching endpoints, and remaining vertices
are equitable, with adjacency quotients
\[
 Q_2=\begin{pmatrix}0&2&0\\1&0&5\\0&2&4\end{pmatrix},\qquad
 Q_4=\begin{pmatrix}0&4&0\\1&2&3\\0&4&2\end{pmatrix}.
\]
Their positive Perron vectors lift to the seeds. The root coordinate
vector is in the invariant cell-constant subspace, so the root response
is the first diagonal entry of $(zI-Q_k)^{-1}$. Cofactors give
\[
 r_{S_k}(z)=\frac{z^2-4z+k-12}{z^3-4z^2-12z+8}.
\]
Thus $R_{S_2}=R_{S_4}$, and their common recurrence proves
\eqref{eq:d6-rooted-tie} for every $q$.
The seed Perron roots exceed five (the degree-two seed has average degree
$11/2$), and extension increases them. A connected graph's root resolvent
has a pole with positive residue at its Perron root.
Since $h_z$ has positive finite slope for $z>5$, the identity equates the
largest poles. The degrees and orders follow from the construction.
\end{proof}
The seed equality is due to Huang--Liu--Yang \cite{hly}; the recurrence
proves its persistence. The rooted responses are conjugate, not equal,
so this does not assert invariance under arbitrary common root grafts.

For a $k$-rooted head $H$ of order $m$, define
\[
 P_2(m)=\frac{m^3}{24}+\frac{m^2}{16}+\frac{127m}{336},\qquad
 P_4(m)=\frac{m^3}{24}-\frac{3m^2}{16}+\frac{211m}{336},\qquad
 J_k(H)=\tau(H)-P_k(m).
\]
\begin{lemma}[Score invariance and eventual comparison]
\label{lem:head-score-invariance}
The operation $E_k$ preserves $J_k$. For any two heads $U,V$ whose
orders are congruent modulo seven, of root degrees $k,l\in\{2,4\}$,
if $J_k(U)>J_l(V)$, their extensions to the same sufficiently large
order satisfy $\rho(E_k^aU)>\rho(E_l^bV)$.
\end{lemma}
\begin{proof}
Substitute \eqref{eq:head-response-expansion-paper} into
\eqref{eq:d6-transfer} and compare coefficients through degree two:
\[
 \tau(E_2H)-\tau(H)=\frac78m^2+7m+20,
 \qquad
 \tau(E_4H)-\tau(H)=\frac78m^2+\frac72m+\frac{19}{2}.
\]
These are $P_k(m+7)-P_k(m)$, proving invariance.
The same expansion and the definition of $h$ give the common formula
\[
 R_H(6-t)=\frac12+\frac m4t+
 \left\{\frac{J_k(H)}4+\frac{P_4(m)}4+\frac{m^2}{8}\right\}t^2
 +O_H(t^3).
\]
Extend the smaller head to align orders; invariance preserves the score
inequality. The displayed expansion gives $R_U(6-t)>R_V(6-t)$ for
all sufficiently small positive $t$.

Here is the pole control needed to propagate that inequality.
Write $U_j=E_k^jU$, $V_j=E_l^jV$ for the aligned heads and choose
$z=\rho(U_q)$ with $q$ large. The average-degree bound
$\rho(U_q)\ge6-(6-k)/|U_q|$ ensures $z\to6$; hence $z>5$,
$z>\rho(U),\rho(V)$, and $R_U(z)>R_V(z)$.
For $0\le j<q$, $U_j$ is a proper induced subgraph of $U_q$.
The transfer lemma gives
$\mathcal D_4(R_{U_j}(z))>0$ for $j<q-1$ and zero for $j=q-1$.
Inductively suppose $z>\rho(V_j)$ and $R_{U_j}(z)>R_{V_j}(z)$.
Because $C_4>0$,
\[
 \mathcal D_4(R_{V_j}(z))>
 \mathcal D_4(R_{U_j}(z))\ge0.
\]
The transfer lemma implies $z>\rho(V_{j+1})$.
For $j<q-1$ the denominator is positive on the entire interval between
the two responses; the positive derivative of $\Phi_4$ therefore gives
$R_{U_{j+1}}(z)>R_{V_{j+1}}(z)$, completing the induction.
At $j=q-1$ the same denominator comparison directly yields
$z>\rho(V_q)$, as required. The argument works for either orientation.
\end{proof}
For $S_2$, the core Poisson values on the matching endpoints and the
other vertices are $7/2$ and $4$; for $S_4$ they are $7/4$ and $2$.
Thus $\tau(S_2)=27$, $\tau(S_4)=13$, and
\begin{equation}\label{eq:seed-score-paper}
 J_2(S_2)=J_4(S_4)=-\frac{19}{14}.
\end{equation}
Score equality alone would not prove the exact tie above.
A head is \emph{recurrent} if it represents an unbounded sequence of
extremizers as $E_k^qH$. Comparison heads need not be recurrent.
The finite family from Theorem~\ref{thm:global-canonical-chain} enters
only in the final maximal-score argument.

\section{Local structure and compression of terminal heads}
\label{sec:terminal-heads}

A \emph{recurrent terminal head} is a fixed connected rooted simple graph
$H$ occurring as the terminal head of adjacency extremizers of unbounded
orders in Theorem~\ref{thm:global-canonical-chain}. Its root is denoted by
$r$; every vertex other than $r$ has degree six in $H$. The root degree
is $k\in\{2,4\}$, the full head order is $m$, and the core order is
$N=m-1$. All exterior vertices mentioned below belong to the core $H-r$;
the root is never included in an exterior layer. Write $B=N_H(r)$.
The Perron vector $x$ always belongs to a full extremizer containing the
head, whereas $y=(6I-A(H-r))^{-1}\mathbf1$ is the grounded Poisson vector
of the fixed head. We use vertex names for Poisson coordinates only after
explicitly passing to this limiting vector.

All code and rational certificate paths below are relative to the accompanying
supplementary archive directory \path{research/c11-d6}.

The bounded-head theorem leaves finitely many rooted heads. Thus an exclusion
proved for every recurrent head excludes that configuration from all sufficiently
large extremizers. Our order-preserving replacements yield such exclusions.
An order-changing replacement instead yields a head of larger score $J_k$;
its use across residue classes is deferred to the final theorem.

We use the following part of Liu's switching result
\cite[Proposition~3.1]{liu}: a legal degree-preserving two-edge switch with
nondecreasing adjacency quadratic form at the positive Perron vector of an
adjacency extremizer yields a connected graph. In each application the switch
is performed in the full extremizer, the four endpoints are distinct, and
the added pairs are nonedges. If its quadratic gain is zero but a switched
row no longer satisfies the old eigen-equation, the Rayleigh principle still
gives strict spectral improvement. Indeed equality with the old spectral
radius would require the old unit vector to be a maximizing eigenvector.
The arguments below either check connectedness directly or invoke this result
with these hypotheses. No optimality of the isolated head is assumed.

For completeness, put $\mu=6-\rho(G)>0$ for an occurrence in a full
extremizer and normalize its root coordinate to $a>0$. The core equations give
\begin{equation}\label{eq:local-poisson-limit}
 x_{H-r}=a\bigl(\mathbf1+\mu(6I-A(H-r)-\mu I)^{-1}\mathbf1\bigr)
         =a\bigl(\mathbf1+\mu y+O(\mu^2)\bigr).
\end{equation}
The inverse exists at the actual Perron parameter because the core is a
proper principal subgraph of the connected full graph. Its entries are
nonnegative, and all core coordinates exceed $a$. Along recurrent occurrences
$\mu\to0$; consequently every strict finite-coordinate comparison proved
below implies the corresponding weak comparison of Poisson coordinates.
A finite number of choices of vertices can always be fixed by a subsequence.

\begin{lemma}[Finite quadratic certificates]\label{lem:head-finite-certificates}
Let $P$ be a bounded rational polytope, expressed in coordinates on
its affine hull after eliminating its linear equalities. Its vertices can be enumerated by solving each full-rank
set of $\dim P$ active inequalities and retaining the feasible solutions.
For a quadratic $F$ and vertices $v_i$, set
\[
 B_{ii}=F(v_i),\qquad
 B_{ij}=2F((v_i+v_j)/2)-\tfrac12(F(v_i)+F(v_j)).
\]
Then $F\ge\min_{i,j}B_{ij}$ on $P$. If $F$ is concave, its least
vertex value alone is a lower bound. Alternatively, an identity
$F=\eta+\sum_{i\le j}c_{ij}\ell_i\ell_j$, with $c_{ij}\ge0$ and
each $\ell_i\ge0$ on $P$, proves $F\ge\eta$ there.
\end{lemma}
\begin{proof}
Every vertex has full-rank active constraints, proving completeness
of the stated enumeration. Every point is $v=\sum_i\alpha_i v_i$
with $\alpha_i\ge0$ and $\sum_i\alpha_i=1$, and expansion gives
$F(v)=\sum_i\alpha_i^2B_{ii}+2\sum_{i<j}\alpha_i\alpha_jB_{ij}$.
The weights sum to one. Concavity gives the second assertion, and
nonnegativity of the products gives the last.
\end{proof}
The finite certificates below specify their domains, score quadratics,
and exact positive margins. Vertex enumeration and coefficient identities
use rational arithmetic; supplementary programs reproduce these finite
calculations. The graph reductions and domain inequalities are proved here.

\begin{lemma}[Uniform-coordinate cap replacement]\label{lem:common-cap-compression}
Let $H$ be a connected head of root degree four and core order $N$, with
all other degrees six. Let $W\subseteq V(H)\setminus\{r\}$ contain all
four root neighbors, let $a=|W|$, and suppose $Q>0$ edges join $W$ to the
retained core $T$. Let $\ell_v$ count those edges at $v\in W$, put
$S=\sum_{v\in W}\ell_v y_v$, and put
$L=y_W^T(6I-A(H[W]))y_W$. Suppose a connected simple replacement head
is obtained by deleting $W$, inserting a connected $s$-vertex core cap,
joining its root to $k\in\{2,4\}$ cap vertices, and restoring every
old exterior incidence, with all nonroot degrees six. Then
\[
 \tau(H')-\tau(H)\ge -L+\frac{S^2}{Q}
                              +\frac{(N-a+s)^2}{k}.
\]
Its score gain is at least this expression plus
$P_4(N+1)-P_k(N+1-a+s)$.
If the new cap has six vertices, the root meets two adjacent vertices
that are complete to the other four, and all exterior incidences use
those other four, the bound improves by $(N-a+4)^2/8$.

\end{lemma}
\begin{proof}
The matrices $6I-A$ of the old and new cores are positive definite:
each core component meets a root neighbor, so its grounded degree form
has trivial kernel. Their torsions therefore maximize
$2\mathbf1^Tv-v^T(6I-A)v$ over all real core vectors.
Let $Z$ be the sum of old retained endpoint coordinates over the $Q$
exterior incidences, with multiplicity. Summing the old Poisson equations
on $W$ gives $Z-S=N-a$, because the root-boundary flux is
$\sum_{b\in B}y_b=N$. Removing the old cap lowers the variational
objective by $L$: the old cap equations identify its linear and cross
terms with twice its quadratic energy. Shift every retained coordinate
by $h\in\mathbb R$ and give every new cap vertex the value
$w\in\mathbb R$. The objective difference is
\[
 -L-2Sh-Qh^2+2(s+Z)w+2Qwh-(Q+k)w^2.
\]
Here the retained constant-direction coefficient is $Q$, and the new
cap coefficient is $Q+k$, obtained by summing its degree deficits.
Optimizing first at $h=w-S/Q$ and then at $w=(N-a+s)/k$ gives the
claimed bound. These are unrestricted real trial vectors, so no positivity
of the shifted coordinates is required. The score correction follows from
the new full order $N+1-a+s$. For the final assertion let
$R=N-a+6$ and give the two root neighbors value $z$ and the other
four cap vertices value $w$. Eliminating the retained shift leaves
$S^2/Q$ plus the quadratic optimization with matrix
$\left(\begin{smallmatrix}10&-8\\-8&8\end{smallmatrix}\right)$
and linear coefficient $(2,R-2)^T$. Its value is
$5R^2/8-R/2+1/2=R^2/2+(R-2)^2/8$, proving the improvement.
\end{proof}

\begin{lemma}[Balanced exterior incidences]\label{lem:balanced-incidences}
Suppose a connected replacement cap has $s$ vertices, of which a
designated set of $t$ has positive exterior capacities differing by at
most one, with total $Q$. If each old exterior
endpoint occurs at most $t$ times, its incidences can be reassigned
simply to those capacities. If all retained degrees were six and every
retained component met an old incidence, the replacement head is connected
and restores all retained degrees.
\end{lemma}
\begin{proof}
Process one endpoint at a time, assigning its $m\le t$ copies to distinct
currently least-loaded vertices of the designated set. If loads initially differ by at most one,
raising the $m$ smallest loads preserves that property. Induction gives
the unique balanced final load multiset of sum $Q$; label the cap vertices
to match it. Distinct copies of one endpoint never use the same vertex.
The connected cap touches every retained component, proving connectedness.
\end{proof}

\begin{lemma}[Ordered frontiers]\label{lem:ordered-frontiers}
In an actual extremizer, let $S$ be a set of head vertices containing
its root, such that every core vertex outside $S$ has coordinate larger
than every vertex of $S$. Put $A=N_H(S)\setminus S$. Then every core
vertex outside $S\cup A$ has coordinate larger than every vertex of $A$.
All corresponding weak inequalities hold for the Poisson limit.
\end{lemma}
\begin{proof}
For $u\in A$ choose an owner $b\in S\cap N(u)$. If a vertex
$z\notin S\cup A$ satisfies $x_z\le x_u$, equal degrees six and
$b\in N(u)\setminus N(z)$ give
$t\in N(z)\setminus(N(u)\cup\{u\})$. The count remains valid when
$uz$ is an edge, by deleting the opposite endpoint from each
neighborhood. Since $z$ has no neighbor in $S$, $x_t>x_b$.
The legal switch $bu,zt\mapsto bz,ut$ has gain
$2(x_u-x_z)(x_t-x_b)\ge0$ and is connected by Liu's switching result.
At zero gain its row at $u$ changes by $x_t-x_b>0$, so equality in
the Rayleigh principle is impossible. Taking the limit proves the
Poisson assertion.
\end{proof}

\subsection{Additional exact restrictions on the regular head}

We first consider a head $H$ attached to the rest of an actual
adjacency extremizer at its root $r$. The root has degree
$k\in\{2,4\}$ inside $H$, and every other vertex of $H$ has degree
six. The sole deficient vertex of the whole graph is outside $H$.
These statements concern the head; they do not assert that $H$ is
itself an adjacency extremizer.

\begin{lemma}[Head-neighbor order]\label{lem:head-neighbor-order}
Let $H$ be a terminal head in an actual adjacency extremizer, with
root degree $k\in\{2,4\}$ and all other head degrees six.
Every vertex of $H-N_H[r]$ has Perron coordinate strictly greater
than every vertex of $N_H(r)$.
\end{lemma}
\begin{proof}
The exact resolvent identity \eqref{eq:local-poisson-limit} puts all core
coordinates above $x_r$. Apply Lemma~\ref{lem:ordered-frontiers} with
$S=\{r\}$.
\end{proof}

\begin{lemma}[Cross-neighborhood closure]\label{lem:head-cross-closure}
Let $H$ be a terminal head in an actual adjacency extremizer, with
root degree $k\in\{2,4\}$ and all other head degrees six.
Let $i,j\in N_H(r)$ be nonadjacent. Put
$A_i=N_H(i)\setminus(N_H[r])$ and
$A_j=N_H(j)\setminus(N_H[r])$. Every pair of distinct vertices
$p\in A_i$, $q\in A_j$ is adjacent.
\end{lemma}
\begin{proof}
If $pq$ is absent, the switch $ip,jq\mapsto ij,pq$ has gain
\[
 2(x_i-x_q)(x_j-x_p)>0
\]
by Lemma~\ref{lem:head-neighbor-order}. All added edges are new,
every degree is preserved, and Liu's Proposition~3.1 guarantees
connectedness. The strict gain is impossible.
\end{proof}

\begin{proposition}[Two forbidden degree-four boundary complements]
\label{prop:head-claw-triangle-excluded}
For a degree-four terminal head $H$ in an actual adjacency extremizer
$G$, the complement of the graph induced by
$N_H(r)$ cannot be a three-edge star. If $\rho(G)\ge119/20$, it
cannot be a triangle and an isolated vertex either.
\end{proposition}
\begin{proof}
Write $N_H(r)=\{b_0,b_1,b_2,b_3\}$, and let $A_i$ be the neighbors
of $b_i$ outside $N_H[r]$.

First suppose that precisely the pairs $b_0b_i$, $1\le i\le3$,
are missing. Then $|A_0|=5$ and $|A_i|=3$ for $i\ge1$.
If $A_0\cap A_i\ne\varnothing$, a shared vertex has at least
$2+|A_0\cup A_i|-1=9-|A_0\cap A_i|$ neighbors. Its degree six
forces $A_i\subseteq A_0$. Each vertex of $A_i$ is then saturated
by $b_0,b_i$ and the other four vertices of $A_0$.
For $j\ne i$, if $A_j\subseteq A_0$, then $A_i\cap A_j$ is
nonempty and a shared vertex would acquire the extra neighbor $b_j$.
If $A_j$ is disjoint from $A_0$, cross closure forces its three
vertices to be adjacent to every saturated vertex of $A_i$.
Both alternatives are impossible. Thus all three $A_i$, $i\ge1$,
are disjoint from $A_0$. Their vertices are saturated by $b_i$ and
the five vertices of $A_0$, so these three sets are pairwise disjoint.
Each vertex of $A_0$ would then be adjacent to $b_0$ and their nine
vertices, again impossible.

Now suppose the missing pairs form a triangle on $b_1,b_2,b_3$.
The sets $A_1,A_2,A_3$ all have size four. For two of them with
nonempty intersection, the same degree count gives intersection
size at least three. Intersection size three is impossible: every
shared vertex is already saturated by the two corresponding $b_i$
and the four other vertices of their union. It cannot belong to the
third set, and cross closure forces the third set into their union
minus all three shared vertices, a set of size two. Hence any two
intersecting sets are equal. They cannot all be pairwise disjoint,
since a vertex in one would have its $b_i$ neighbor and all eight
vertices of the other two as neighbors. If two sets are equal, their
four vertices form a clique and already have five neighbors; the
third set cannot be disjoint, by cross closure. Therefore
\[
 A_1=A_2=A_3=:C,\qquad |C|=4.
\]
Every vertex of $C$ is saturated by its three neighbors in $C$ and
$b_1,b_2,b_3$. The vertices $b_1,b_2,b_3$ are likewise saturated by
$r,b_0,C$. Thus $b_0$ is the only connection from this nine-vertex
core to the rest of the head, and has two edges onward. The onward
rooted graph has root degree two and all other degrees six, so has
at least eight vertices. Consequently $H-r$ has at least fifteen
vertices.

Let $a=x_r$, let $b$ be the common coordinate of $b_1,b_2,b_3$,
let $c$ be the common coordinate on $C$, and let $d=x_{b_0}$.
Equality within the displayed classes follows by subtracting their
eigen-equations. With $\lambda=6-\mu$,
\[
 c=\frac{3b}{\lambda-3},\qquad
 d=\left(\lambda-\frac{12}{\lambda-3}\right)b-a.
\]
The head-neighbor order gives $c>d$, hence
$Db<a$, where $D=\lambda-15/(\lambda-3)>0$ for
$119/20\le\lambda<6$. Summing the regular equations over $H-r$
and putting $F=\sum_{H-r}x$ gives
\[
 \mu F=3b+d-4a=Ab-5a,
 \qquad A=\lambda+3-\frac{12}{\lambda-3}.
\]
Since $A-5D=\mu(4+21/(3-\mu))$,
\[
 \frac Fa<\frac{4+21/(3-\mu)}{6-\mu-15/(3-\mu)}
 \le\frac{13120}{1021}<15\qquad(0<\mu\le1/20).
\]
For the middle inequality the numerator increases and the positive
denominator decreases with $\mu$, and the displayed rational value
is its value at $1/20$. But every coordinate of $H-r$ exceeds $a$,
and there are at least fifteen such vertices, so $F>15a$.
This contradiction excludes the triangle complement.
\end{proof}

\subsection{Converting a degree-four head through a missing matching}

For two heads of the same order $N+1$, the score criterion of
Lemma~\ref{lem:head-score-invariance} is simply
\begin{equation}\label{eq:matching-gap-criterion}
 J_2(H_2)-J_4(H_4)=\tau(H_2)-\tau(H_4)-\frac{N(N+1)}4.
\end{equation}
We use the rooted-response conjugacy
$\mathscr H_\lambda(r)=[2(\lambda-2)r-1]/(\lambda-4)$
from the preceding section only for the equality seed.

\subsubsection{A variational torsion bound}
Let $R$ be a connected simple six-regular graph on $N$ vertices, and
let $e_A,e_B$ be two disjoint edges. Remove both edges and attach a new
root to their four endpoints, obtaining $H_4$. Let $H_{2,A}$ instead
remove only $e_A$ and attach its root to the two endpoints of $e_A$;
define $H_{2,B}$ similarly. These heads are connected: an even-regular
connected graph has no bridge, so removing either one edge leaves $R$
connected.

Write $K=6I-A(R-e_A-e_B)$, $y=K^{-1}\one$, and $\tau=\one^Ty$.
The matrix is positive definite, because each component after the edge
deletions has a grounded endpoint. For $J\in\{A,B\}$, put
$S_J=\sum_{z\in e_J}y_z$ and let $D_J$ be the difference of the two
endpoint values. Summing $Ky=\one$ gives
\begin{equation}\label{eq:matching-flux-sum}
 S_A+S_B=N.
\end{equation}

Restoring $e_B$ gives the core matrix $K_A=K-E_B$, where $E_B$ has
two off-diagonal ones at that edge. The Dirichlet variational identity is
\[
 \tau_A=\max_z\{2\one^Tz-z^TK_Az\}.
\]
At $z_0=y+(S_B/2)\one$, its value is
\[
 \tau+S_B^2-D_B^2/2.
\]
The residual $w=\one-K_Az_0$ is $-S_B/2$ at each endpoint of $e_A$,
the two reversed endpoint values of $y$ at $e_B$, and zero elsewhere.
In particular $\one^Tw=0$.

Choose $h$ equal to one on $e_A$, zero on $e_B$, and $1/2$ on every
other vertex, and set $\widetilde h=h-\one$. Its values on the only
grounded vertices, the endpoints of $e_A$, are zero. Therefore
\[
 w^T\widetilde h=-S_B,\qquad
 \widetilde h^TK_A\widetilde h=\mathcal E_R(h).
\]
Let $t$ count the edges of $R$ between the two endpoint pairs. The
four endpoints have degree six, contain their two original matching
edges, and have $20-2t$ edges to the remaining vertices. Consequently
\[
 \mathcal E_R(h)=t+\frac{20-2t}{4}=5+\frac t2\leq7.
\]
Optimizing the further change $\alpha\widetilde h$ now proves
\begin{equation}\label{eq:matching-variational-bound}
 \tau_A-\tau\geq
 \left(1+\frac1{5+t/2}\right)S_B^2-\frac{D_B^2}{2}
 \geq\frac87S_B^2-\frac{D_B^2}{2}.
\end{equation}
The analogous bound holds with $A,B$ reversed. No numerical optimization
is used in this inequality.

\subsubsection{The extremal-head separation closes the imbalance gap}
\begin{proposition}\label{prop:matching-head-conversion}
Let $H_4$ be a connected degree-four head with root $u$, boundary
$B=N(u)$, and core order $N$. Suppose:
\begin{enumerate}
\item the complement of $H_4[B]$ contains a perfect matching;
\item for $y=(6I-A(H_4-u))^{-1}\one$, every coordinate outside $B$
is at least every coordinate on $B$.
\end{enumerate}
If $N\geq8$, some smoothing of a missing boundary pair gives a connected
degree-two head $H_2$ of the same order with
\[
 \tau(H_2)-\tau(H_4)-\frac{N(N+1)}4
 \geq\frac{155N^2-1071N-224}{4732}>0.
\]
Hence its conjugated response strictly dominates the original head
response sufficiently close to six from below.
If $N=7$, the heads are the known eight-vertex pair with exact
conjugate-response equality.
\end{proposition}
\begin{proof}
First choose a missing perfect matching whose restoration makes a
connected regular core $R$. If $H_4-u$ is connected, any such matching
works. Otherwise every component meets $B$ in a positive even number of
vertices: summing core degrees modulo two gives that parity condition.
Thus there are exactly two components, each meeting $B$ twice. All
cross pairs are missing, so choose a perfect matching across those
components. Its restoration is connected. The preceding variational
bound therefore applies, and both degree-two smoothing candidates are
connected and simple. Write $\tau_i=\tau(H_i)$ for their torsions.

Put $L=\min_{b\in B}y_b$ and $U=\max_{b\in B}y_b$. Each boundary
vertex has core degree five and has at most two neighbors inside $B$,
because the missing graph contains a perfect matching. At a vertex
with value $L$, the equation $6y_i=1+\sum_{j\sim i}y_j$ and the
separation assumption give
\[
 6L\geq1+2L+3U,\qquad 4L\geq1+3U.
\]
Also $\sum_{b\in B}y_b=N$ by \eqref{eq:matching-flux-sum}. Hence
\[
 U\leq\frac{4N-3}{13},\qquad
 U-L\leq\frac{U-1}{4}\leq\frac{N-4}{13}.
\]
Choose the matching pair with sum at least $N/2$. Its endpoint
difference has absolute value at most $(N-4)/13$. Applying
\eqref{eq:matching-variational-bound} to the smoothing of this pair yields
\[
 \tau_2-\tau_4\geq\frac{2N^2}{7}-\frac{(N-4)^2}{338}.
\]
Subtracting $N(N+1)/4$ gives the claimed polynomial divided by $4732$.
The numerator is increasing for $N\geq8$, and at $N=8$ its value is
$1128>0$. The smallest stated margin is therefore $282/1183$.

If $N=7$, the connected six-regular core is $K_7$.
With $P=\lambda^3-4\lambda^2-12\lambda+8$,
\[
 r_2(\lambda)=\frac{\lambda^2-4\lambda-10}{P},\qquad
 r_4(\lambda)=\frac{\lambda^2-4\lambda-8}{P}.
\]
Direct substitution gives $\mathscr H_\lambda(r_2)=r_4$ identically
where defined. This is the equal-radius seed of~\cite{hly}.
\end{proof}

\begin{corollary}[Application to globally extremal chains]
\label{cor:extremal-matching-head}
For sufficiently large extremizers in
Theorem~\ref{thm:global-canonical-chain}, a degree-four head whose
root-neighborhood complement has a perfect matching must be the
eight-vertex seed obtained from $K_7$ by deleting two disjoint edges
and adjoining a root to their endpoints. Whenever that seed occurs,
a degree-two extremizer of the same order also exists.
\end{corollary}
\begin{proof}
The Poisson limit \eqref{eq:local-poisson-limit} and
Lemma~\ref{lem:head-neighbor-order} give the separation hypothesis of
Proposition~\ref{prop:matching-head-conversion}. Its positive score gain
excludes every recurrent head of order at least nine. A head has order
at least eight by its degree requirements. The remaining seed has exact
response conjugacy, hence an equal-radius degree-two chain at every
corresponding order. Finiteness of the head family makes the exclusion
uniform for sufficiently large orders.
\end{proof}

\subsection{Converting a head with two adjacent missing boundary edges}

\begin{proposition}\label{prop:head-star2-conversion}
Let $H_4$ be a recurrent terminal head, with
root degree four. Suppose the complement on its four root neighbors
consists of two adjacent edges. Then a degree-two head of the same
order has strictly larger conjugated response sufficiently close
to six from below. Consequently this pattern cannot occur in
sufficiently large extremizers.
\end{proposition}
\begin{proof}
Index the boundary vertices by $0,1,2,3$, with missing pairs $01,02$.
Let $N=|H_4|-1$ be the core order, $K=6I-A(H_4-r)$, and
$y=K^{-1}{\bf1}$. Write $y_i$ for its four boundary coordinates.
The head-neighbor ordering, after expansion at zero parameter,
implies every exterior coordinate is at least every $y_i$.
Summing $Ky={\bf1}$ gives $\sum_{i=0}^3y_i=N$.

Smoothing a missing pair means removing its two root edges and
adding the edge between its endpoints. The root degree becomes two
and every other degree stays six. The core is connected: the graph
on the four root neighbors is connected, and every component after
deleting the root meets that graph. Thus either smoothing produces
a simple connected head.

We first derive a response bound for smoothing $01$. Put
$K'=K-E_{01}$, where $E_{01}$ has two unit off-diagonal entries, and
let $\tau={\bf1}^TK^{-1}{\bf1}$, $\tau'={\bf1}^T(K')^{-1}{\bf1}$.
For a perturbation $h$, the torsion variational principle gives
\[
 \tau'-\tau\ge2y_0y_1+2h^TE_{01}y-h^TK'h.
\]
Optimize over the five-dimensional space spanned by the four
boundary coordinate vectors and the constant vector on the core.
In this basis the matrix of the quadratic term and the linear
coefficient are
\[
 M=\begin{pmatrix}6I-A(K_4-02)&d\\d^T&2\end{pmatrix},
 \quad d=(0,0,1,1)^T,
 \quad w=(y_1,y_0,0,0,y_0+y_1)^T.
\]
This matrix is positive definite, as the restriction of the positive
definite matrix $K'$ to an independent family of vectors. Direct
rational inversion gives
\begin{equation}
 2y_0y_1+w^TM^{-1}w
 =P(y_0,y_1),\qquad
 P(s,t)=\frac{1237}{1700}s^2+\frac{1358}{425}st
                         +\frac{322}{425}t^2.           \label{eq:heads-S1}
\end{equation}
The other smoothing similarly gains at least $P(y_0,y_2)$.

Suppose $N\ge10$. Normalize $b_i=y_i/N$ and $\theta=1/N$. At a
boundary vertex with $d_i$ neighbors inside the boundary, its other
$5-d_i$ core neighbors are exterior. Their coordinates are at least
each $y_j$. The following linear inequalities are therefore necessary:
\begin{equation}
 b_i\ge0,\quad\sum_i b_i=1,\quad0\le\theta\le\frac1{10},
 \qquad
 6b_i-\sum_{\substack{j\sim i\\j\text{ in boundary}}}b_j
              -(5-d_i)b_l\ge\theta\quad(0\le i,l\le3).
                                                               \label{eq:heads-S2}
\end{equation}
This is a compact rational polytope in four affine coordinates.
The exact certificate
\path{computation/2026-11-27/head-star2-bernstein.py}
enumerates all its twenty-eight vertices, checks all quadratic
Bernstein coefficients at vertex pairs, and proves
\begin{equation}
 \frac{P(b_0,b_1)+P(b_0,b_2)}2-\frac{1+\theta}{4}
 \ge\frac{1239087}{1803530000}>0.                       \label{eq:heads-S3}
\end{equation}
Lemma~\ref{lem:head-finite-certificates} turns these coefficient
bounds into the asserted inequality.
At least one smoothing consequently satisfies
\[
 \tau'-\tau>\frac{N(N+1)}4.
\]
This is the strict conjugated-response criterion.

It remains to check $N<10$. Let $A_i$ denote the exterior neighbor
sets of the four boundary vertices. Their sizes are $4,3,3,2$.
Thus $N\ge8$. If $N=8$, there are four exterior vertices and $A_0$
is their whole set. Cross-neighborhood closure makes the exterior
graph a clique: at least three vertices in $A_1\cup A_2$ are joined
to every other exterior vertex, which suffices. Each exterior vertex
must then have exactly three boundary neighbors. Its incidence
columns, up to permutation, are
\[
 \{0,1,2\},\ \{0,1,2\},\ \{0,1,3\},\ \{0,2,3\}.
\]
This is a unique nine-vertex head, with grounded torsion
$7155/412$. The complement of the rose with cycle lengths $3,4,4$
is a degree-two head of the same order with grounded torsion $183/5$.
The exact linear-system certificates in the same script give
\[
 \frac{183}{5}-\frac{7155}{412}-18
       =\frac{2541}{2060}>0.
\]

Finally $N=9$ is impossible. There are five exterior vertices;
write $z$ for the unique one outside $A_0$. Since it has degree six
and only four other exterior vertices, it must have at least two
boundary neighbors, drawn from $1,2,3$. If $z\in A_i$ for $i=1$
or $2$, the two vertices of $A_i\cap A_0$ are saturated by boundary
neighbors $0,i$ and all four other exterior vertices, using cross
closure. If $z$ belongs to both $A_1,A_2$, these two saturated pairs
must be disjoint and partition $A_0$. Then neither they nor $z$
can belong to $A_3$, contradicting $|A_3|=2$. If $z$ belongs to
exactly one of $A_1,A_2$, it must also belong to $A_3$. The saturated
pair in $A_0$ cannot belong to the other three-element set $A_j$,
but only two vertices of $A_0$ remain. This is again impossible.

We have covered every order. Strict torsion domination gives strict
conjugated-response domination in a neighborhood below six. The
family of bounded heads is finite, so a uniform neighborhood can
be chosen, and Lemma~\ref{lem:head-score-invariance} yields
the assertion for sufficiently large extremizers.
\end{proof}

\subsection{One missing boundary edge: a triangle compression}

\begin{proposition}\label{prop:head-oneedge-conversion}
Let $H$ be a recurrent degree-four terminal head with precisely one
missing edge in its root neighborhood. There is an admissible head
of root degree two and strictly larger score. If no exterior vertex
meets all four root neighbors, its order is one smaller; otherwise
it has the same order.
\end{proposition}
\begin{proof}
Write $B=\{0,1,2,3\}$ with $01$ missing, $N=|H|-1$, and
$y=(6I-A(H-r))^{-1}\mathbf1$. Put $b_i=y_i/N$ and $\theta=1/N$.
The boundary flux is $\sum_i b_i=1$. There are ten exterior
incidences. With $h=N-4$ exterior vertices, their degree requirements
imply $10\ge h(7-h)$; $h\le2$ is impossible because a vertex would
need more than four boundary neighbors. Thus $h\ge5$ and $N\ge9$.

Suppose first that every exterior endpoint has multiplicity at most
three. Delete $B$ and insert a triangle, joining its root to two
vertices. The exterior capacities are $(3,3,4)$. Assign each old
endpoint's incidences to distinct least-loaded triangle vertices;
Lemma~\ref{lem:balanced-incidences} proves that the final loads are
$(3,3,4)$. Join the root to the two vertices of load three.
This is a simple connected head of root degree two, all other
degrees six, and order one smaller.

Let $A_B=A(H[B])$, $L=b^T(6I-A_B)b$ and
$S=3b_0+3b_1+2b_2+2b_3$. The common cap bound gives the normalized
score gain
\[
 F=-L+S^2/10+3/8-\theta+55\theta^2/56.
\]
The necessary compact domain is
\begin{equation}\label{eq:heads-O3-triangle}
 b_i\ge0,\quad\sum_i b_i=1,\quad0\le\theta\le1/9,
 \quad 6b_i-\sum_{j\in N_B(i)}b_j-(5-d_B(i))b_l\ge\theta
 \quad(i,l\in B).
\end{equation}
The last inequalities are the boundary equations and exterior floor.
Eliminate $b_3=1-b_0-b_1-b_2$ and apply the exact enumeration in
Lemma~\ref{lem:head-finite-certificates}: there are 28 vertices,
and the 406 quadratic coefficients have minimum $548/31941>0$.
This proves the first case.

Now let $c$ meet all of $B$. Write $A_i=N(i)\setminus N[r]$.
Cross closure for the missing pair $01$ makes $c$ adjacent to
$(A_0\cup A_1)\setminus\{c\}$. Since $|A_0|=|A_1|=3$ and
$c$ has just two neighbors outside $B$, necessarily
$A_0=A_1=\{c,p,q\}$, which induces a triangle. Each of $2,3$
has one further exterior neighbor. Up to swapping $0,1$ and $2,3$,
this gives precisely the five incidence multisets in the table below.
A mask $s$ denotes the subset of $B$ with binary indicator $s$.
The five possibilities follow by assigning the two remaining incidences
either to $p,q$, to one common new vertex, or to distinct new vertices.

Two same-order replacements suffice. Smoothing $01$ deletes its
two root edges and adds $01$. Optimizing the four boundary coordinates
and the constant core shift gives
\begin{equation}\label{eq:heads-O1}
 \Delta\tau\ge\frac{37}{32}(y_0+y_1)^2-\frac37(y_0-y_1)^2.
\end{equation}
The quadratic matrix is
$M_0=\left(\begin{smallmatrix}6I-A(K_4)&d\\d^T&2\end{smallmatrix}\right)$,
where $d=(0,0,1,1)^T$, and the residual is
$(y_1,y_0,0,0,y_0+y_1)^T$. The bound is
$2y_0y_1+w^TM_0^{-1}w$ by the torsion variational identity.

Alternatively take an exterior edge $uv$ with $2u,3v$ absent and
replace $r2,r3,uv$ by $2u,3v$. The boundary stays connected, and
if deleting $uv$ disconnects the core the new edges reconnect its
separated side. Let $A'$ be the new adjacency matrix on
$B\cup\{u,v\}$, let $d=(1,1,0,0,0,0)^T$, and put
\[
 M=\begin{pmatrix}6I-A'&d\\d^T&2\end{pmatrix},\qquad
 w=(0,0,y_u,y_v,y_2-y_v,y_3-y_u,y_2+y_3)^T.
\]
The same variational calculation yields
\begin{equation}\label{eq:heads-O2}
 \Delta\tau\ge2y_2y_u+2y_3y_v-2y_uy_v+w^TM^{-1}w.
\end{equation}
Both matrices are positive definite restrictions of the new core
matrix; the coordinate vectors together with the constant vector
are independent since $N\ge9$.

Here is the complete small certificate for these five configurations.
For multiplicities $m_s$, let $z_s$ be the mean normalized Poisson
coordinate of type $s$, and set
\[
 f(s,t)=\mathbf1_{(0\in s,1\in t)\ \mathrm{or}\ (1\in s,0\in t)},
 \quad d_s=6-|s|-\sum_t(m_t-\mathbf1_{s=t})f(s,t).
\]
Use the compact domain
\begin{equation}\label{eq:heads-O3}
\begin{aligned}
 &b_i,z_s,\theta\ge0,\quad\sum_i b_i=1,\quad
 0\le\theta\le1/\max(9,4+\sum_s m_s),\quad z_s\ge b_i,\\
 &6b_i-\sum_{j\in N_B(i)}b_j-\sum_{s\ni i}m_sz_s=\theta,\\
 &6z_s-\sum_{i\in s}b_i-
       \sum_t(m_t-\mathbf1_{s=t})f(s,t)z_t-d_sb_i\ge\theta.
\end{aligned}
\end{equation}
The last row is an equality when $d_s=0$. It is the mean Poisson
row after bounding each remaining neighbor below by $b_i$.
Nonnegativity and the boundary equations bound all coordinates.
For the second surgery use the ordered pair of types in the table;
closure forces its exterior edge. Replacing endpoint coordinates
by their type means is valid for the average gain: $w^TM^{-1}w$
is convex, and the product term averages exactly for distinct types.
For equal types, sampling distinct endpoints gives
$\mathbb E[y_uy_v]=\bar y^2-\operatorname{Var}(y)/(m_s-1)$,
which only improves the negative product term.

Subtract $(1+\theta)/4$ from each normalized gain and average the
two candidates with the displayed smoothing weight $w_0$.
Exact vertex enumeration and Lemma~\ref{lem:head-finite-certificates}
give the following least quadratic coefficients:
\[
\begin{array}{c|c|c|r|c}
\text{incidence masks}&(u,v)\text{ types}&w_0&\#V&\min B_{ij}\\\hline
3,3,4,8,15&(3,3)&1/2&20&39329/3428352\\
3,3,12,15&(3,3)&1/2&6&39329/3428352\\
3,4,11,15&(11,3)&1/2&14&76350660587/7360158243312\\
3,15,15&--&1&2&310237/10951200\\
7,11,15&--&1&4&368797/17006112
\end{array}
\]
Every entry is positive, so at least one actual replacement has
$\Delta\tau>N(N+1)/4$, proving its strict score gain.
The verifier \path{computation/2026-11-27/head-oneedge-short-verify.py}
reconstructs the triangle domain, the five-pattern census, the
quadratic forms, and every listed coefficient using rational arithmetic.
\end{proof}

\subsection{An admissible degree-lowering surgery for clique heads}

A core vertex outside $B$ adjacent to $B$ is called a \emph{port};
its multiplicity is the number of its neighbors in $B$. A port of
multiplicity four is called a \emph{quadruple port}.

Let $H$ be a rooted head whose root $r$ has degree four and whose
other vertices have degree six. Assume $B=N_H(r)$ induces $K_4$.
Put $N=|H|-1$, $K=6I-A(H-r)$ and $z=K^{-1}{\bf1}$.
In applications to an extremal head, its limiting Poisson outside
coordinates are at least the boundary coordinates; the formulas below themselves need no such
ordering assumption.

\begin{lemma}[An available outside edge]\label{lem:clique-available-edge}
Let $H$ be a connected head of root degree four and all other degrees
six, with clique boundary $B=N_H(r)$. Let $p$ be an outside neighbor of $B$ with
$1\le |N(p)\cap B|\le3$, and choose any
$x\in B\setminus N(p)$. There is a neighbor $q\notin B$ of $p$
and a vertex $y\in B\setminus\{x\}$ such that $yq$ is missing. The
graph
\[
 H'=H-rx-ry-pq+xp+yq
\]
is simple and connected, has root degree two, and has every other
degree six.
\end{lemma}
\begin{proof}
There are eight incidences between $B$ and its outside neighbors.
Put $m=|N(p)\cap B|$. For the prescribed $x$, a neighbor $q$ fails
only if it meets all four boundary vertices, or meets precisely the
other three. Such a vertex uses at least three boundary incidences.
For $m\le2$, the remaining $8-m$ incidences permit at most two bad
vertices, whereas $p$ has $6-m\ge4$ neighbors outside $B$.
For $m=3$, the remaining five incidences permit at most one bad
vertex, whereas $p$ has three outside neighbors.
Thus the required choices exist in either case.

All four vertices are distinct and the two added edges are absent.
The degree claims follow directly. Since $B$ is a clique, $H-r$ is
connected: each of its components must meet $B$, and the clique joins
all these vertices. Deleting its edge $pq$ leaves at most two
components, and the vertices of $B$ remain in one component. The new
edges $xp,yq$ reconnect both components if necessary. Finally $r$
retains two neighbors in $B$, proving connectedness.
\end{proof}

\begin{lemma}[Ordering at a minimum port]\label{lem:head-minimum-port-order}
Let $H$ be a recurrent degree-four terminal head with root $r$ and
clique boundary $B=N_H(r)$. Along a sequence of its occurrences in
adjacency extremizers with $\mu\to0$, choose an outside port $p$ of minimum
Perron coordinate along a subsequence. Every vertex of $B$ missing
$p$ has Perron coordinate at least every vertex of $B$ adjacent to
$p$. The same weak inequalities hold for their limiting Poisson
coordinates. In particular, if $p$ has multiplicity at most three,
one may choose a largest Poisson boundary coordinate as $x$ in the
preceding surgery.
\end{lemma}
\begin{proof}
Suppose $c\in B\cap N(p)$ and $b\in B\setminus N(p)$, but
$x_b<x_c$. Both $b,c$ have exactly two outside neighbors, so there is
$q\in N(b)\setminus(B\cup\{r\})$ not adjacent to $c$.
Minimality gives $x_p\le x_q$. The simple degree-preserving switch
$bq,cp\mapsto bp,cq$ has adjacency gain
\[
 2(x_b-x_c)(x_p-x_q)\ge0.
\]
The switch remains connected directly: $B$ is intact and connected,
and every component separated by deleting $bq,cp$ contains $p$ or
$q$, both of which are reattached to $B$.
If equality holds, $x_p=x_q$ but $x_b\ne x_c$, so the eigen-equation
at $p$ changes; equality in the Rayleigh principle is impossible.
Thus $x_b<x_c$ cannot occur.

There are finitely many choices of a minimum port in the fixed head,
so a subsequence fixes its identity. With the attachment coordinate
normalized to one, the regular head equations give
\[
 x_{H-r}={\bf1}+\mu(6I-A(H-r)-\mu I)^{-1}{\bf1}
         ={\bf1}+\mu z+O(\mu^2).
\]
Dividing the proved coordinate comparisons by $\mu$ and taking limits
gives the asserted Poisson inequalities. A boundary maximum is
therefore attained among the nonneighbors of $p$, as claimed.
\end{proof}

\begin{lemma}[A computable torsion gain]\label{lem:head-clique-torsion-gain}
Let $H,H',r,x,y,p,q$ be the heads and vertices in
Lemma~\ref{lem:clique-available-edge}, and let $z=(6I-A(H-r))^{-1}\mathbf1$. Put
\[
 X=z_x,\quad Y=z_y,\quad P=z_p,\quad Q=z_q,\quad S=X+Y.
\]
If $\tau={\bf1}^TK^{-1}{\bf1}$ and
$\tau'={\bf1}^T(6I-A(H'-r))^{-1}{\bf1}$, then
\begin{align*}
 \tau'-\tau\ \ge\;&2(XP+YQ-PQ)+\frac{S^2}{2}\\
 &+\frac{4(P+Q)^2-4(P+Q)S+5S^2}{32}
   +\frac{(P-Q)^2}{14}.
\end{align*}
\end{lemma}
\begin{proof}
Use $\tau'=\max_w(2{\bf1}^Tw-w^TK'w)$, where
$K'=6I-A(H'-r)$. Starting with $z+h{\bf1}$, the change is
\[
 2(XP+YQ-PQ)+2hS-2h^2.
\]
Its optimal shift is $h=S/2$, giving the first line. At this trial
vector the residual ${\bf1}-K'(z+h{\bf1})$ on $B$ is
$(P,Q,-S/2,-S/2)$. Allow simultaneous further changes of all four
boundary coordinates and of the uniform shift. Since
$K'{\bf1}$ is the indicator of the two retained root neighbors,
the resulting boundary Schur matrix is
\[
 7I_4-\mathbf J_4-\frac12dd^T,\qquad d=(0,0,1,1)^T.
\]
Here $I_4$ is the identity matrix and $\mathbf J_4$ is the
four-by-four matrix with every entry equal to one. The Schur matrix
is positive definite. On the two antisymmetric pair directions
its eigenvalue is seven; on pair-constant vectors its matrix is
$\bigl(\begin{smallmatrix}5&-2\\-2&4\end{smallmatrix}\bigr)$.
Inverting these blocks gives the second line of the claimed bound.
All these are trial-vector improvements, so optimizing the remaining
coordinates can only increase $\tau'$.
\end{proof}

\subsubsection{Exact optimization for a minimum non-quadruple port}
\label{subsec:clique-noquad-optimization}

Let a degree-four head have core order $N$, let $B$ be its four
root-neighbours, and suppose $B$ induces $K_4$.  Write $b_i$ for the
core Poisson coordinates; thus $\sum_{i\in B}b_i=N$.
Assume that a globally minimum exterior port $p$ has multiplicity at
most three, that every boundary coordinate is at most $p$, and that
the admissible surgery can choose $x=\max_{i\in B}b_i$ as its first
removed root-neighbour.  The available-edge and minimum-port lemmas above justify these
graph-choice hypotheses for recurrent heads; the next lemma proves the
required numerical lower bound.

Delete the two root edges to $x,y$ and an exterior edge with endpoint
coordinates $p,q$, and add the two edges of coordinate products $xp,yq$.
Put $S=x+y$, $P=p+q$, and $D=p-q$.  Optimizing all four boundary
coordinates and the uniform core shift gives the torsion lower bound
\begin{equation}\label{eq:noquad-raw-bound}
 2xp+2yq-2pq+\frac{S^2}{2}
 +\frac{4P^2-4PS+5S^2}{32}+\frac{D^2}{14}.
\end{equation}
In particular, minimizing freely over $q\in\mathbb R$ leaves
\begin{equation}\label{eq:noquad-F}
 F(x,y,p)=\frac{7x^2-42y^2+21xy+14xp+98yp-48p^2}{11}.
\end{equation}
The exact minimizer of the right side of
\eqref{eq:noquad-raw-bound} in $q$ is
$(53p-56y+\tfrac72(x+y))/11$.

\begin{lemma}\label{lem:noquad-scalar}
Let $H$ be a degree-four head with clique boundary $B$, core order
$N\ge10$, and grounded Poisson coordinates. Suppose a minimum
exterior port has coordinate $p$ and multiplicity at most three, every
exterior coordinate is at least every boundary coordinate, $x$ is the
largest boundary coordinate, and $y$ is another boundary coordinate.
For $F$ defined in \eqref{eq:noquad-F}, put $\theta=1/N$. Then
\[
 F(x,y,p)-\frac{N(N+1)}4
 \ge \frac{251}{1163800}N^2>0.
\]
\end{lemma}
\begin{proof}
Divide every coordinate by $N$, retaining the same letters.  The four
boundary equations are
\[
 7b_i=1+\theta+z_i+z'_i.
\]
All eight port coordinates are at least $p$, so each boundary coordinate
is at least $\ell=(1+\theta+2p)/7$.  Their sum is one, and $x$ is their
maximum.  Consequently
\[
 \frac14\le x\le p,\qquad
 y\ge\max(1-3x,\ell),\qquad
 \frac14\le p\le\frac{3-4\theta}{8}=:p_2.
\]
The last inequality follows by summing the eight port coordinates:
their sum is $3-4\theta$.
For $0<x,y\le p$, differentiation gives
\[
 11F_y=-84y+21x+98p\ge21x+14p>0.
\]
Thus we may set $y=\max(1-3x,\ell)$ when obtaining a lower bound.
On the branch $y=1-3x$, the numerator $11F$ becomes
\[
 -434x^2+(273-280p)x-42+98p-48p^2,
\]
which is concave in $x$.  On the branch $y=\ell$, $F$ increases in $x$,
since $11F_x=14x+21\ell+14p>0$.  Since $\ell\le1/4$, the only
possible minimizing choices are therefore
\[
 (x,y)=(1/4,1/4),\quad
 (p,1-3p)\quad(p\le p_0),\quad
 ((1-\ell)/3,\ell)\quad(p\ge p_0),
 \qquad p_0=\frac{6-\theta}{23}.
\]
For the first choice,
\[
 F=\frac{-7/8+28p-48p^2}{11}.
\]
For the second,
\[
 F=\frac{-762p^2+371p-42}{11}.
\]
For the third,
\[
 F=\frac{36-75\theta-62\theta^2
 +(984+592\theta)p-1592p^2}{693}.
\]
Every displayed expression is concave in $p$.  Hence it suffices to
check $p=1/4,p_0,p_2$.  After subtracting $(1+\theta)/4$, the respective
corner values are
\[
 \frac{3-22\theta}{88},\qquad
 \frac{373-3375\theta-3048\theta^2}{23276},\qquad
 \frac{1+10\theta-96\theta^2}{88}.
\]
For $0\le\theta\le1/10$, the first is at least $1/110$, the second
is decreasing and at least $251/1163800$, and the third is concave
with endpoint values at least $1/88$.  This proves the assertion.
\end{proof}

The condition $N\ge10$ is automatic for a clique boundary.  If there
are $h=N-4$ exterior vertices, their total incidence with $B$ is eight.
Each has degree six and at most $h-1$ exterior neighbours, and hence
at least $7-h$ neighbours in $B$.  For $1\le h\le5$, either the degree
condition is impossible or $h(7-h)>8$ (the cases $h=1,2$ already
require more than four boundary neighbours).  The case $h=0$ is
impossible because a boundary vertex needs two exterior neighbours.
Thus $h\ge6$.

\begin{corollary}[A fully joined exterior vertex is necessary]
\label{cor:head-clique-needs-quad}
In every sufficiently large extremizer with a degree-four head whose
root neighborhood is a clique, some exterior vertex is adjacent to
all four root neighbors. Moreover, along any sequence with a fixed
head, an outside port of minimum Perron coordinate must eventually
have this multiplicity four.
\end{corollary}
\begin{proof}
Otherwise, since the head family is finite, pass to an unbounded
sequence with one fixed head and one fixed minimum port $p$ of
multiplicity at most three. The minimum-port ordering lemma permits
a largest boundary coordinate as the omitted root neighbor $x$.
The available-edge lemma supplies the second omitted neighbor $y$
and the edge $pq$, with a simple connected degree-two replacement.
Pass to the Poisson limit as in
Corollary~\ref{cor:extremal-matching-head}. Lemma~\ref{lem:noquad-scalar}
and the torsion bound give a strict margin of at least
$251N^2/1163800$ over the conjugacy threshold $N(N+1)/4$.
The strict response comparison and Lemma~\ref{lem:head-score-invariance}
then contradict global
extremality for sufficiently large orders. Since there are only eight
boundary--exterior incidences, there can be at most two vertices of
multiplicity four.
\end{proof}

\subsection{Reduction to three end configurations}
\begin{corollary}[Three local configurations]
\label{cor:remaining-head-configurations}
For a sufficiently large degree-four extremizer, choose the canonical
chain as long as possible, absorbing any initial standard blocks of
its bounded head into the chain. Either there is an admissible head of strictly larger score, or its
remaining rooted head is the eight-vertex equality seed, or it has a
clique $B$ of four root neighbors and one of the following configurations:
\begin{enumerate}
\item exactly one exterior vertex is adjacent to all of $B$;
\item exactly two exterior vertices $c,d$ are adjacent to all of $B$,
      and $c,d$ are nonadjacent;
\item exactly two exterior vertices $c,d$ are adjacent to all of $B$,
      they are adjacent, and their respective other neighbors are distinct.
\end{enumerate}
In the equality-seed case, a degree-two extremizer of the same order
exists. That seed is possible only when $n\equiv1\pmod7$.
\end{corollary}
\begin{proof}
A graph on four vertices with matching number at most one is empty,
a star with one, two or three edges, or a triangle and an isolated
vertex. Apply this to the complement of the head's root neighborhood.
Corollary~\ref{cor:extremal-matching-head} treats all complements with
a perfect matching. Proposition~\ref{prop:head-claw-triangle-excluded}
excludes the three-edge star and triangle.
Proposition~\ref{prop:head-star2-conversion} excludes the two-edge
star, and Proposition~\ref{prop:head-oneedge-conversion} supplies a
strict score improvement for the single edge. Every remaining
nonequality head therefore has a clique boundary.
Corollary~\ref{cor:head-clique-needs-quad} supplies at least one exterior
vertex adjacent to the whole boundary, and the eight available
incidences permit at most two.

With two such vertices $c,d$, every boundary vertex already has
its root neighbor, its three clique neighbors, and $c,d$ as its six
neighbors. If $c,d$ are adjacent, each has exactly one remaining
neighbor. If these are the same vertex $w$, the layers $r,B,\{c,d\},w$
form a standard block $C_4$, attached to the rest only at $w$.
Absorbing it into the chain contradicts maximality of the chosen
chain. This leaves precisely the three configurations listed.
Finally the equality seed has eight vertices, so its order formula
is $n=7q+8$, and its conjugate degree-two chain has the same radius.
\end{proof}

\subsection{Two quadruple ports}

\begin{proposition}\label{prop:twoquad-nonedge-initial}
\label{prop:twoquad-edge-score}\label{prop:twoquad-disjoint-compression}
\label{prop:twoquad-one-common-compression}
Let $H$ be a recurrent degree-four terminal head whose clique boundary
$B$ has exactly two common exterior neighbors $c,d$. Either its first
block is standard, or an admissible head has strictly larger score.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:ordered-frontiers} to the root together with $B$.
Every later finite Perron coordinate is strictly larger than both ports;
the Poisson inequalities are weak. Write $b=N/4$. The boundary symmetry
and equations give $c+d=3b-1$. There are at least seven later vertices:
for their number $h\le4$, degree six is impossible, while for $h=5,6$
the required $h(7-h)$ cap incidences exceed the available four. Thus
$N\ge13$, or $b\ge13/4$.

\emph{Adjacent ports.} Each has one later neighbor. If these coincide,
the layers form a standard block. Otherwise call them $p,q$ and delete
$B,c,d$, joining the old root to $p,q$. This is a simple connected
root-degree-two head, restoring every retained degree. With $D=c-d$,
the equations give
\[
 p=7(c-b),\quad q=7(d-b),\qquad
 |D|\le b/2-3/4,
\]
where the inequality follows from $\min(p,q)\ge\max(c,d)$.
The old cap is $K_6$, with energy
$L=21b^2/2-7b+5/2+7D^2/2$. After deleting it, shifting all retained
coordinates by $-(c+d)/2$ gains $(c+d)^2/2$ in the torsion objective.
The score-polynomial correction therefore gives
\[
 J_2-J_4\ge2b^2-6b+225/56-7D^2/2
 \ge\tfrac98(b-3/2)^2-27/56\ge2655/896>0.
\]

\emph{Nonadjacent ports.} Write their two later-neighbor sets as
$P_c,P_d$. The row at the smaller port gives
$6\min(c,d)-4b-1\ge2\max(c,d)$, hence again
$|D|\le b/2-3/4$.
If the sets are disjoint, delete the six-vertex cap and join the root
to their four distinct vertices. The new head has root degree four.
The old energy is $L=15b^2-10b+3+3D^2$, and the same retained shift
now gains $(c+d)^2$. Subtracting the order-six score correction gives
\[
 J_4'-J_4\ge6b^2-17b+645/56-3D^2
 \ge21b^2/4-59b/4+1101/112\ge7771/448>0.
\]
Both direct reconnections preserve connectivity because every retained
component meets an old incidence and is joined to the new root.

If $P_c=P_d=\{p,q\}$, then $c=d$. Replace the old $K_6-cd$ cap
by $K_6$, attach the root to two vertices, and assign its four old
incidences one apiece to the remaining four. This is simple even though
each exterior endpoint occurs twice. For completeness, retaining the
later coordinates plus a shift $h$ and optimizing the clique coordinates
adds
\[
 \frac{2+2(1+p+h)^2+2(1+q+h)^2+(6+2p+2q+4h)^2}{7}
\]
to the objective after deleting the old cap and shifting the retained
part by $-4h(c+d)-4h^2$. The optimum is $h=b+1/4$.
Using $p+q=6c-4b-1$ and subtracting the old cap energy yields
\[
 J_2-J_4\ge (N-6)/4+(p-q)^2/7>0.
\]

Finally suppose $P_c=\{p,s\}$ and $P_d=\{p,t\}$ with distinct
$p,s,t$. Cross closure makes these three vertices a triangle.
Applying Lemma~\ref{lem:ordered-frontiers} to the root together with
$B,c,d$ orders every later coordinate above this triangle. Delete
$B,c,d,p,s,t$ and insert a $K_5$, with two root neighbors and exterior
loads $(1,1,2,2,2)$. There are eight old incidences, two at $p$ and
three each at $s,t$, so each endpoint occurs at most three times.
Lemma~\ref{lem:balanced-incidences} assigns them to the five balanced
capacities, preserving simplicity, degrees, and connectedness.

Put $a=2p-5b+4$ and $D=c-d$. The old cap coordinates are
\[
 c,d=(3b-1\pm D)/2,\qquad p=(5b-4+a)/2,
 \qquad s,t=(5b-4-a)/2\pm3D.
\]
Apply Lemma~\ref{lem:common-cap-compression} with
$(a_{\rm cap},s_{\rm cap},Q,k)=(9,5,8,2)$. The energy is determined
by the stated nine-vertex graph and $S=2p+3s+3t$. Substitution gives
\begin{equation}\label{eq:one-common-compression-bound}
 J_2-J_4\ge2b^2-3b-23/28-123D^2-9a^2/2.
\end{equation}
Normalize $b=1$, writing $\theta=1/b$ and replacing every constant
one in the coordinate formulas by $\theta$. The necessary domain is
\[
 0\le\theta\le4/13,\quad c,d\ge1,\quad p,s,t\ge\max(c,d),
\]
\[
 6p-c-d-s-t\ge\theta+2u,\quad
 6s-c-p-t\ge\theta+3u,\quad
 6t-d-p-s\ge\theta+3u\qquad(u\in\{p,s,t\}).
\]
The last rows are the exterior-floor bounds. These inequalities bound
$|D|\le1$ and $|a|\le3$, so the domain is compact. It has twelve
vertices. The normalized right side of
\eqref{eq:one-common-compression-bound} is concave and has minimum
$103031904/115897327>0$ at
$(a,D,\theta)=(-554/4069,\pm60/4069,4/13)$.
Lemma~\ref{lem:head-finite-certificates} completes this final case.
\end{proof}

\subsection{Port ordering and equal-degree exterior twins}

Suppose a recurrent degree-four terminal head has four root neighbors
$B$ inducing a
clique and have a common exterior neighbor $c$. Then
$C=B\cup\{c\}$ induces $K_5$. Each $b\in B$ has precisely one
further neighbor, called its second port. Distinct second ports
$p,q$ have disjoint nonempty incidence sets
$I_p=N(p)\cap B$, $I_q=N(q)\cap B$. Put
$d_C(p)=|I_p|+\mathbf1_{pc\in E}$.

\begin{lemma}\label{lem:head-port-degree-twins}
Let $H$ be a recurrent degree-four terminal head whose clique boundary
$B$ has a common exterior neighbor $c$, and put $C=B\cup\{c\}$.
For distinct secondary ports $p,q$, put $d_C(v)=|N(v)\cap C|$. Then:
\begin{enumerate}
\item if $d_C(p)<d_C(q)$ then $x_p>x_q$;
\item if $d_C(p)=d_C(q)$ then
\[
 N(p)\setminus(C\cup\{q\})=
 N(q)\setminus(C\cup\{p\}).
\]
\end{enumerate}
These conclusions concern the exact finite Perron vector.
\end{lemma}
\begin{proof}
Assume $x_p\le x_q$ and choose $b\in I_q$. Define
$O_p=N(p)\setminus(C\cup\{q\})$ and $O_q$ analogously.
If $d_C(p)\le d_C(q)$, then $|O_p|\ge|O_q|$, since their sizes are
$6-d_C(p)-\mathbf1_{pq\in E}$ and
$6-d_C(q)-\mathbf1_{pq\in E}$. If $O_p\setminus O_q$ contains
$t$, the switch $bq,pt\mapsto bp,qt$ is simple and degree-preserving.
Here $bp$ is absent because $I_p,I_q$ are disjoint. Its gain is
\[
 2(x_q-x_p)(x_t-x_b)\ge0,
\]
and $x_t>x_b$ by the head-neighbor order. Liu's local-switch
proposition gives connectedness. If the gain is zero, the row at
$p$ changes because it exchanges neighbors $t$ and $b$ with
different coordinates, so the spectral improvement is still strict.
This is impossible. Hence $O_p\subseteq O_q$. Strict inequality
of the displayed cardinalities is impossible, proving the first
claim. For equal cardinalities the sets must agree. Interchanging
$p,q$ if necessary proves the second claim for any coordinate order.
\end{proof}

\begin{corollary}\label{cor:head-port-three-twins}
Under the hypotheses of Lemma~\ref{lem:head-port-degree-twins}, if three distinct second ports have equal $C$-degree, they have
one common outside neighborhood and induce either a triangle or
an independent set.
\end{corollary}
\begin{proof}
The lemma identifies their neighborhoods outside the three ports
and $C$. It also says that each one of the three is adjacent to
either both or neither of the other two; hence their induced
graph is complete or empty.
\end{proof}

\begin{lemma}[Strict assortativity]\label{lem:head-strict-assortativity}
Under the hypotheses of Lemma~\ref{lem:head-port-degree-twins}, write $r,s$ for the two neighbors of $c$ outside $B$. If a second
port $z$ differs from $r,s$, then $x_z<\min\{x_r,x_s\}$.
\end{lemma}
\begin{proof}
Choose $b\in I_z$. The switch $cr,bz\mapsto cz,br$ is legal and
preserves degrees. The internal $K_5$ stays intact and every
outside component remains attached to it. Its gain is
$2(x_c-x_b)(x_z-x_r)$. The first factor is strictly positive by
the head-neighbor order, so $x_z>x_r$ is impossible. If
$x_z=x_r$, the row at $r$ changes from neighbor $c$ to $b$,
whose coordinates differ; equality in the Rayleigh principle is
again impossible. Thus $x_z<x_r$, and similarly $x_z<x_s$.
\end{proof}

In particular, if an unshared second port $z$ is not adjacent to
$c$ and another second port $r$ is adjacent to $c$, the two lemmas
imply $|I_z|\ge|I_r|+1$. These restrictions give the remaining
incidence patterns recorded in the main head analysis. All the
strict finite-coordinate inequalities pass to weak inequalities
for their Poisson limits; the graph-theoretic twin identities are
exact and remain unchanged.

\subsection{Structure and exhaustive census for a unique quadruple port}
\label{sec:uniquequad-structure}

Throughout this section, exterior vertices belong to the head core
$H-r$; the head root $r$ is excluded. We consider a fixed degree-four
head occurring along an unbounded sequence of actual adjacency
extremizers. Its root-neighbour set $B$ is a clique. A \emph{port} is
a core vertex outside $B$ adjacent to $B$, with multiplicity equal to
its number of neighbours in $B$. Suppose exactly one port $c$ has
multiplicity four, and put $C=B\cup\{c\}$, which induces $K_5$.

\begin{lemma}[The minimum port and the exterior floor]
\label{lem:uniquequad-minimum}
Let $H$ be a recurrent degree-four terminal head with clique boundary
$B$ and unique quadruple port $c$, and put $C=B\cup\{c\}$. In every sufficiently large occurrence of this fixed head, $c$ is
the unique minimum finite-Perron port. Every core vertex outside $C$
has coordinate strictly greater than $x_c$. Its limiting Poisson
coordinate is therefore at least $c$.
\end{lemma}
\begin{proof}
Corollary~\ref{cor:head-clique-needs-quad} makes every minimum port
eventually quadruple. A nonquadruple port tied for the minimum could
itself be selected in that same-order improving construction. Thus
the unique quadruple port $c$ is the unique minimum among ports.

Minimize the Perron coordinate over core vertices outside $B$.
A minimizer which is not a port has no neighbour in $B$ or at the
head root, whose head neighbours are exactly $B$. All six neighbours
are thus in the set being minimized over. Its equation would give
$\lambda x_v\ge6x_v$, contrary to $\lambda<6$. Hence every minimizer
is a port, and $c$ is the only possible one. The Poisson conclusion
follows from the established rooted-resolvent expansion.
\end{proof}

Each vertex of $B$ has precisely one further neighbour besides its
root neighbour, its three clique neighbours and $c$. These further
neighbours are the \emph{secondary ports}. Their distinct incidence
sets $I_p=N(p)\cap B$ are disjoint and nonempty. For a core vertex
outside $C$, write $N_C(p)=N(p)\cap C$.

\begin{lemma}[Ordered neighbourhood inclusion]
\label{lem:uniquequad-ordered-inclusion}
Let $H,B,c,C$ satisfy Lemma~\ref{lem:uniquequad-minimum}. Suppose $p,q$ are core vertices outside $C$,
$N_C(q)\setminus N_C(p)\ne\varnothing$, and $x_p\le x_q$. Then
\[
 N(p)\setminus(C\cup\{q\})
 \subseteq N(q)\setminus(C\cup\{p\}).
\]
This applies to any two distinct secondary ports in their coordinate
order. Equal cap degrees make the inclusion equality.
\end{lemma}
\begin{proof}
Choose $b\in N_C(q)\setminus N_C(p)$. If
$t\in N(p)\setminus(C\cup\{q\})$ is not adjacent to $q$, the switch
$bq,pt\mapsto bp,qt$ is simple and degree-preserving. The exterior
floor and head-neighbour order give $x_t>x_c\ge x_b$.
The gain is $2(x_q-x_p)(x_t-x_b)\ge0$; the connected-switch
proposition applies. Equality also contradicts extremality, since
the row at $p$ exchanges unequal coordinates $x_t,x_b$.
Thus no such $t$ exists. Distinct secondary ports have disjoint
boundary incidence sets, so an owner in $I_q$ supplies $b$.
Equal cap degrees imply equal outside cardinalities.
\end{proof}

This is the inclusion step of
Lemma~\ref{lem:head-port-degree-twins}. We also use its cap-degree
ordering and Lemma~\ref{lem:head-strict-assortativity}: if $s,t$ are
the two neighbours of $c$ outside $B$, a secondary port
$z\notin\{s,t\}$ satisfies $x_z<\min(x_s,x_t)$.

\begin{lemma}[Strong closure for an unshared secondary port]
\label{lem:uniquequad-strong-closure}
Let $H,B,c,C$ satisfy Lemma~\ref{lem:uniquequad-minimum}. Let $s,t$ be the two neighbours of $c$ outside $B$, and let $z$ be
a secondary port not adjacent to $c$. For every
$a\in\{s,t\}$ and $w\in N(z)\setminus C$ with $a\ne w$, the edge
$aw$ is present.
\end{lemma}
\begin{proof}
Suppose $aw$ is absent. The switch
$ca,zw\mapsto cz,aw$ is simple: $cz$ is absent by the unshared
assumption and all four vertices are distinct. Its gain is
\[
 2(x_a-x_z)(x_w-x_c)>0.
\]
The first factor is positive by strict assortativity and the second
by the exterior floor, since $w$ is a core vertex outside $C$.
The connected-switch proposition supplies an admissible strict
improvement, contradicting extremality.
\end{proof}

\begin{lemma}[Ordering beyond the full port layer]
\label{lem:uniquequad-next-layer}
Let $H,B,c,C$ satisfy Lemma~\ref{lem:uniquequad-minimum}. Put $A=N(C)\setminus(C\cup\{r\})$. Every core vertex beyond $C\cup A$
has finite Perron coordinate larger than every vertex of $A$.
The corresponding Poisson comparison is weak.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:ordered-frontiers} to $S=\{r\}\cup C$, using
the strict exterior floor of Lemma~\ref{lem:uniquequad-minimum}.
\end{proof}

\begin{lemma}[Cross-neighbourhood closure in an ordered layer]
\label{lem:uniquequad-cross-closure}
In an actual adjacency extremizer containing a terminal head, suppose $p,q$ are nonadjacent vertices in a fixed layer, and all
their neighbours in a subsequent layer have coordinates greater
than both $x_p,x_q$. Then every distinct cross-pair
$a\in N(p)$, $b\in N(q)$ in that subsequent layer is adjacent.
\end{lemma}
\begin{proof}
If $ab$ were absent, the switch $pa,qb\mapsto pq,ab$ would have
strictly positive gain $2(x_a-x_q)(x_b-x_p)$. The connected-switch
proposition gives an admissible improvement, a contradiction.
\end{proof}

\begin{proposition}[The eight unique-quadruple incidence patterns]
\label{prop:uniquequad-eight-patterns}
Let $H,B,c,C$ satisfy Lemma~\ref{lem:uniquequad-minimum}. Let $m_i=|I_{p_i}|$ and let $\varepsilon_i=1$ if $cp_i$ is an edge.
Up to permutation of equal multiplicities, the complete list of
necessary possibilities is
\[
\begin{array}{c|c}
\text{secondary multiplicities}&\text{ports adjacent to }c\\\hline
1+1+1+1&\text{none}\\
2+1+1&\text{none; or both singleton ports}\\
2+2&\text{none; or both ports}\\
3+1&\text{none; or the singleton alone; or both ports}.
\end{array}
\]
This is a necessary-case census, not an assertion that every
listed subcase is realizable.
\end{proposition}
\begin{proof}
The multiplicities partition four and each is at most three.
There are at most two shared ports, since $c$ has only two
neighbours outside $B$. For an unshared port $z$ and a shared port
$p$, the inequality $m_z<m_p+1$ would give
$d_C(z)<d_C(p)$ and hence $x_z>x_p$ by port-degree ordering.
Strict assortativity gives the opposite inequality. Therefore
\[
 \min_{\varepsilon_i=0}m_i
 \ge 1+\max_{\varepsilon_j=1}m_j
\]
when both index sets are nonempty. Enumerating the four partitions
with this inequality and at most two shared ports gives exactly
the eight cases displayed.
\end{proof}

\subsection{Unshared secondary ports: one parametric calculation}

\begin{proposition}\label{prop:singlequad-small-none}
\label{prop:singlequad-triple-none}
Let $H$ be a recurrent degree-four terminal head with clique boundary
$B$ and unique quadruple port $c$. If neither remaining neighbor of $c$ is a secondary port,
and the secondary multiplicities are $1+1+1+1$, $2+1+1$, or $3+1$,
there is a smaller admissible degree-two head of strictly larger score.
\end{proposition}
\begin{proof}
Put $C=B\cup\{c\}$, and let $s,t$ be the remaining neighbors of $c$.
Strong closure and equal outside degrees make every singleton secondary
port an exterior twin of $s,t$. These vertices have one neighbor in $C$
and five outside it. Thus their induced graph is complete or empty,
and they have one common neighborhood outside their union and $C$.
The next-layer ordering follows from Lemma~\ref{lem:uniquequad-next-layer}.

For four singleton ports the six twins form either $K_6$ or an independent
set with five common neighbors. Degree saturation makes the entire head
have order twelve or seventeen, respectively. Replace its root and $C$
by a root $u$ and vertex $w$, with $uw$ an edge, joining $u$ to one twin
and $w$ to the other five. This preserves every retained degree and
connectivity. The old and new grounded Poisson systems give
\[
\begin{array}{c|c|c|c}
|H|&\tau_4&\tau_2&J_2-J_4\\\hline
12&38&27&369/28\\
17&2053/23&82&30215/644
\end{array}
\]

For the other two partitions let $j\in\{2,3\}$ be the multiplicity
of their heavy port $p$. The $4-j$ singleton ports together with $s,t$
form a twin class $Q$ of size $6-j$. Write $\epsilon=1$ when $Q$ is
complete, and zero otherwise. Its common outside set $T$ has size
$5-(5-j)\epsilon$. The heavy port meets either all of $Q$ or none;
write $\delta=1$ or zero. In the first case $N(p)\setminus C=Q$;
in the second this neighborhood is a $(6-j)$-subset of $T$, by strong
closure. Hence $(j,\epsilon,\delta)=(2,1,0)$ is impossible.

Delete $W=C\cup\{p\}\cup Q$, of size $a=12-j$. Its exterior
incidence count is $D=(6-j)[6-(5-j)\epsilon-2\delta]$. Insert six
vertices with root degree two, using the following caps:
\[
\begin{array}{c|l|l}
D&\text{internal graph and root neighbors}&\text{exterior assignment}\\\hline
4&K_6;\ \text{any two vertices}&\text{four distinct cap vertices}\\
6&K_6-ab;\ \text{two vertices off }ab&\text{loads }(2,2,1,1)\\
12&K_6-C_4;\ \text{the two off-cycle vertices}&\text{four loads of three}\\
16&K_{2,4}\text{ plus edge in its two-part};\ \text{that part}&
 \text{four loads of four}\\
18&0123450\text{ with chords }24,35;\ \{0,1\}&
 \text{six loads of three}\\
24&\text{six-vertex path};\ \text{its ends}&\text{six loads of four}
\end{array}
\]
Here $C_4$ denotes a four-cycle, not a canonical block. For $D=6$
there are two exterior endpoints, each occurring three times; join each
to both double-load vertices and to a different single-load vertex.
For $D=12$ the endpoints have multiplicities either $(4,4,4)$ or
$(3,3,3,3)$; use the complete bipartite graph or its complement of a
matching, respectively. For $D=16$ join the four port vertices to all
four old endpoints. For $D=4$ one endpoint is allowed to occur four times.
For $D=18,24$, Lemma~\ref{lem:balanced-incidences} applies; the maximum
endpoint multiplicities are four and five, respectively. These assignments
verify simplicity, all degrees, and connectedness. The order decreases
by $6-j$.

Let $a_0$ be the common boundary coordinate owned by $p$, and $b_0$
the other boundary value. Write $q$ for the common coordinate of the
singleton ports and $z$ for that of $s,t$. Equality in each class follows
by subtracting twin equations and, for boundary-owned pairs, using
$7(b_i-b_l)=q_i-q_l$. The equations needed below are
\begin{align*}
 ja_0+(4-j)b_0&=N,&7a_0&=1+N+c+p,&7b_0&=1+N+c+q,\\
 6c&=1+N+2z,&(6+\epsilon)(q-z)&=b_0-c.
\end{align*}
When $\delta=1$, also $6p=1+ja_0+(4-j)q+2z$.
Let $L=y_W^T(6I-A(H[W]))y_W$ and let $S$ be its cap-side exterior
incidence sum. Lemma~\ref{lem:common-cap-compression} bounds the score gain by
\begin{equation}\label{eq:triple-none-common-bound}
 G=-L+S^2/D+(N-6+j)^2/2+P_4(N+1)-P_2(N-5+j).
\end{equation}
This single formula treats every row of the following tables.

If $\delta=1$, the displayed system uniquely specifies all coordinates.
For $(j,\delta,\epsilon)=(3,0,1)$, the common set $T$ instead gives
$6(p-q)=3a_0-b_0-2z$, or $a_0-b_0=(32-7N)/585$.
Substitution in \eqref{eq:triple-none-common-bound} gives:
\[
\begin{array}{ccc|c|c|c|c}
j&\delta&\epsilon&[N^2]G&[N]G&[1]G&N_{\min}\\\hline
2&1&0&939/3304&-4283/1652&7341/1652&11\\
2&1&1&29/102&-529/204&120583/27132&11\\
3&1&0&2441/21864&-5761/10932&-119197/76524&11\\
3&1&1&179/1602&-845/1602&-69841/44856&11\\
3&0&1&743/4680&-2923/2340&8369/8190&12
\end{array}
\]
Each polynomial is positive and increasing for $N\ge N_{\min}$.
The order bounds count the cap and its required distinct exterior vertices.

For $\delta=\epsilon=0$, put $d=a_0-b_0$. The first five displayed
equations and this definition uniquely specify all six coordinates in
terms of $N,d$. The $(6-j)$ neighbors of $p$ form a subset of the five
vertices of $T$, and all those vertices have coordinate at least $z$.
Their sums are $6p-1-ja_0$ and $6q-1-b_0$. These inequalities give
\[
\begin{array}{c|c|c|c|c}
j&d_{\min}&d_{\max}&[d^2]G&N_{\min}\\\hline
2&(122-15N)/1658&(41-9N)/1740&-2787923/12696&15\\
3&(163-24N)/1371&(41-9N)/747&-97825/529&14
\end{array}
\]
Concavity reduces the sign check to the two endpoints. Their polynomials,
listed as the coefficients of $(N^2,N,1)$, are
\[
\begin{array}{c|c|c|c}
(j,\text{endpoint})&[N^2]G&[N]G&[1]G\\\hline
(2,\min)&4793899/16493784&-7348779/2748964&90180023/19242748\\
(2,\max)&2454877/8073600&-35504489/12110400&2943697411/508636800\\
(3,\min)&1857805/15037128&-1677391/2506188&-19916509/17543316\\
(3,\max)&77101/496008&-909847/744012&15157577/15624252
\end{array}
\]
Each is positive and increasing from its stated $N_{\min}$. This
exhausts the possibilities and proves the proposition.
\end{proof}

\subsection{Compressing the mixed two--one--one single-quadruple configuration}

\begin{proposition}\label{prop:singlequad-mixed-compression}
Let $H_4$ be a recurrent degree-four terminal head. Its four root
neighbors $B=\{b_1,b_2,b_3,b_4\}$ induce $K_4$ and have a common
outside neighbor $c$. Suppose their second outside neighbors are
$p,p,r,s$, respectively, where $p,r,s$ are distinct, $c$ is adjacent
to $r,s$, and $cp$ is absent. Suppose also that $c$ is the unique
minimum finite-Perron port, as follows in the remaining single-quadruple
case after the minimum-nonquadruple-port exclusion. Then there is
a degree-two rooted head $H_2$ of order $|H_4|-2$ with
$J_2(H_2)>J_4(H_4)$.
\end{proposition}
\begin{proof}
Put $C=B\cup\{c\}$. The ports $p,r,s$ have equal $C$-degree two
and distinct $C$-neighborhoods. Lemma~\ref{lem:head-port-degree-twins}
makes them exterior twins.
Consequently $\{p,r,s\}$ is either a clique or an independent set,
and its vertices have a common further neighbor set $T$ of size two
or four, respectively. The head has at least ten nonroot vertices,
so, writing $N=|H_4|-1$ and $b=N/4$, we have $b\ge5/2$.

We retain the unequal Poisson coordinates of these ports. Symmetry
gives values $a,a,d,d$ on $B$ and equal values $r=s$. Put
$x=a-d$, so $a=b+x/2$, $d=b-x/2$. The boundary and $c$ equations
give
\[
 p-r=7x,\qquad
 c=\frac{10b-1-7x}{8},\quad
 r=s=\frac{14b-7-21x}{8},\quad
 p=\frac{14b-7+35x}{8}.
\]
Since their further neighbors are identical, subtraction of the
port equations gives
\begin{equation}
 (6+\varepsilon)(p-r)=2a-d-c,
 \qquad
 x=\frac{1-2b}{317+56\varepsilon},                 \label{eq:heads-M1}
\end{equation}
where $\varepsilon=1$ for the clique and $0$ for the independent
case. This explicitly accounts for their different owner-coordinate
sums; the port coordinates need not be equal.

Delete the eight core vertices $C\cup\{p,r,s\}$. In the clique
case the two vertices of $T$ each lose three edges. Insert
$K_6$ with one edge deleted, attach the root to two vertices not
incident to that missing edge, attach both missing-edge endpoints
to both vertices of $T$, and attach the two remaining clique
vertices one apiece to $T$. All degrees are restored to six, and
the root has degree two.
In the independent case the four vertices of $T$ each lose three
edges. Insert $K_6$ with the edges of a four-cycle deleted, attach
the root to the two vertices outside that cycle, and attach its four
cycle vertices to $T$ by $K_{4,4}$ minus a perfect matching. Again
all nonroot degrees are six. These constructions are simple. Every
retained component meets $T$, and the new core is connected and
meets all of $T$, so the new heads are connected. Both replacements
reduce the head order by two.

Here is an exact variational bound sufficient to compare their
scores. Let $v$ be the old eight core coordinates, let
$L=v^T(6I-A(C\cup\{p,r,s\}))v$, and put
\[
 q=\begin{cases}6,&\varepsilon=1,\\12,&\varepsilon=0,\end{cases}
 \qquad S=(4-2\varepsilon)(p+2r).
\]
Lemma~\ref{lem:common-cap-compression}, with $(a,s,Q,k)=(8,6,q,2)$,
gives
\[
 \tau(H_2)-\tau(H_4)\ge-L+S^2/q+(4b-2)^2/2.
\]
The score-polynomial difference for an order decrease of two is
$P_4(N+1)-P_2(N-1)=47/56$. Substitution of \eqref{eq:heads-M1} therefore gives
\[
 J_2(H_2)-J_4(H_4)\ge
 \begin{cases}
 \displaystyle\frac{1112}{1119}(b^2-b)-\frac{88499}{62664},
       &\varepsilon=1,\\[2mm]
 \displaystyle\frac{944}{951}(b^2-b)-\frac{75227}{53256},
       &\varepsilon=0.
 \end{cases}
\]
Both bounds increase for $b\ge5/2$. At $b=5/2$ they equal
$145021/62664$ and $123013/53256$, respectively, and are positive.
This proves the proposition.
\end{proof}

\subsection{Compressing the two--two collision at a unique quadruple port}
\label{sec:singlequad-two-two-compression}

Suppose a recurrent degree-four terminal head has a clique boundary $B$ and a unique
quadruple exterior port $c$. Suppose the four secondary boundary
incidences use exactly two vertices $p,q$, each twice, and both
$p,q$ are adjacent to $c$. Write $\varepsilon=1$ if $pq$ is an
edge, and $\varepsilon=0$ otherwise.

\begin{proposition}\label{prop:singlequad-two-two-compression}
Let $H_4$ be a recurrent degree-four terminal head with clique boundary
$B$, unique quadruple port $c$, and secondary ports $p,q$ of multiplicity
two, both adjacent to $c$. There is a connected degree-two head of order one smaller, with
all other degrees six, satisfying
\[
 J_2(H_2)-J_4(H_4)\ge\frac{N^2}{16}-\frac{15}{7}
 \ge\frac{943}{112}>0,
\]
where $N$ is the old core order.
\end{proposition}
\begin{proof}
First, the exterior-twin lemma for ports of equal cap degree applies
to $p,q$: their neighbours outside the five-vertex clique
$B\cup\{c\}$ coincide after removing each other. Let $b_p,b_q$
be the finite Perron coordinates of their two respective boundary
neighbours. The equations imply
\[
 (\lambda+1)(b_p-b_q)=x_p-x_q,\qquad
 (\lambda+\varepsilon)(x_p-x_q)=2(b_p-b_q).
\]
Since $\lambda\to6$, the coefficient
$(\lambda+\varepsilon)(\lambda+1)-2$ is nonzero. Thus $x_p=x_q$,
and the same equality holds for their Poisson coordinates. The
boundary Poisson coordinates are all $b=N/4$, and the equations give
\[
 c=\frac{5N-2}{16},\qquad p=q=\frac{7N-14}{16}=:r.
\]

Delete the seven core vertices $B\cup\{c,p,q\}$. Their exterior
port count is $Q=6-2\varepsilon$, with $3-\varepsilon$ incidences
at each of $p,q$. Every exterior endpoint occurs at most twice.
If $\varepsilon=1$, replace the cap by $K_6$, join the old root to
two vertices, and assign the four ports one each to the other four.
If $\varepsilon=0$, use $K_6$ minus an edge, join the root to two
vertices not incident with that missing edge, and assign port loads
$(2,2,1,1)$ to the remaining four vertices, with load two at the
missing-edge endpoints. Lemma~\ref{lem:balanced-incidences} assigns the incidences to the four
positive-capacity vertices; each endpoint occurs at most twice.
The new head is connected, has all required degrees, and is one vertex smaller.

Let $L$ denote the old cap quadratic energy and $S$ its cap-side
port sum. The five vertices $B\cup\{c\}$ have no neighbours
outside this seven-vertex cap, so their cap equations have right
side one. Consequently
\[
 L=N+c+2r\bigl((6-\varepsilon)r-c-N/2\bigr),\qquad S=Qr.
\]
The enhanced form of Lemma~\ref{lem:common-cap-compression}, with
$a=7$, $s=6$, and $k=2$, gives
\[
 J_2-J_4\ge-L+S^2/Q+5(N-1)^2/8-(N-1)/2+1/2
              -N^2/8+27/56=N^2/16-15/7.
\]
Here the last two terms are $P_4(N+1)-P_2(N)$; substitution of the
stated $c,r,S$ gives the equality for either value of $\varepsilon$.

Finally $N\ge13$. There are $h=N-7$ vertices outside the old cap,
none adjacent to $B$ or $c$, and each has at most two cap neighbours.
For $h\le4$ degree six is impossible; for $h=5$ the required ten
cap incidences exceed $Q\le6$. Thus $h\ge6$, proving the stated
positive bound.
\end{proof}

\subsection{Two--two secondary ports outside the quadruple port}

Let $H_4$ be a recurrent degree-four terminal head with clique boundary
$B$ and unique quadruple port $c$, which is eventually its unique
minimum finite-Perron port by Corollary~\ref{cor:head-clique-needs-quad}.
Let the second
neighbors of the four clique-boundary vertices be $p,p,q,q$.
Assume $cp,cq$ are absent. Lemma~\ref{lem:head-port-degree-twins}
implies that $p,q$ have the same further neighbor set $T$, modulo
each other. Symmetry then gives equal values on $p,q$ and on all
four boundary vertices. Write their core Poisson values as $z,z$
and $b=N/4$, respectively. If the remaining two neighbors of $c$
are $r,s$, then
\[
 c+z=3b-1,\qquad r+s=6c-4b-1.
\]
The single-quadruple cross-closure implies that each of $r,s$ is
adjacent to every distinct member of the outside neighborhood of
each of $p,q$.

\begin{proposition}\label{prop:singlequad-22-edge}
Let $H_4$ be a recurrent degree-four terminal head with clique boundary
$B$, unique quadruple port $c$, and secondary ports $p,q$ of multiplicity
two, neither adjacent to $c$. If $pq$ is an edge, there is a degree-two head of order $|H_4|-4$
with score gain at least $(1312027/730303)b^2>0$.
\end{proposition}
\begin{proof}
Here $|T|=3$. Cross-closure makes $r,s$ adjacent to $p,q$, so
$r,s\in T$. Write $T=\{r,s,t\}$. Closure also makes this set a
clique. Thus $\{p,q,r,s,t\}$ induces $K_5$. The ten old core
vertices $B\cup\{c,p,q,r,s,t\}$ have four exterior incidences:
one each at $r,s$ and two at $t$.

Delete those ten vertices and insert a $K_6$, join the root to two
clique vertices, and attach the four old exterior incidences to the
other four vertices, one apiece. This is simple even when exterior
endpoints repeat, restores their degrees, and is connected. The new
root has degree two. Every component after deletion meets an old
port, so the reconnection proves connectedness without an extra
hypothesis.

Put $D=r-s$. The internal equations give
\[
 z=3b-1-c,\quad
 r,s=\frac{6c-4b-1\pm D}{2},\quad
 t=17b-5-11c.
\]
Strict assortativity gives $x_r,x_s>x_p=x_q$; the full-port-layer
ordering gives $x_t>x_p$. Thus the prefix
$S=\{r_{\rm root}\}\cup B\cup\{c,p,q\}$ satisfies
Lemma~\ref{lem:ordered-frontiers}, whose frontier is $\{r,s,t\}$.
Every later Poisson coordinate is therefore at least $\max(r,s,t)$.

Let $C=B\cup\{c,p,q,r,s,t\}$ be the ten-vertex cap and let
$A_C=A(H_4[C])$. For its Poisson vector $v=y_C$, set
$L=v^T(6I-A_C)v$ and
$S=r+s+2t$. Retaining old exterior coordinates plus a uniform shift
and giving the new $K_6$ a common coordinate yields
\[
 \tau_2-\tau_4\ge-L+\frac{S^2}{4}+\frac{(4b-4)^2}{2}.
\]
The order decrease of four adds $4b^2-3b+61/28$ to this torsion
difference when passing to the scores.

Here is the exact certificate for positivity. Normalize $b=1$ and
write $\theta=1/b$. In coordinates $(c,D,\theta)$ use the formulas
above with every constant $1$ replaced by $\theta$. The necessary
linear constraints are
\[
 0\le\theta\le4/17,\quad c\ge1,\quad z\ge c,
 \quad r,s,t\ge z,
\]
and, for $u\in\{r,s,t\}$,
\[
 6r-c-2z-s-t-\theta\ge u,\quad
 6s-c-2z-r-t-\theta\ge u,\quad
 6t-2z-r-s-\theta\ge2u.
\]
The bound $N\ge17$ follows because the four exterior incidences
require at least seven exterior vertices: any smaller set would
need more than four incident edges to complete its degrees to six.
This polytope is compact: $1\le c\le(3-\theta)/2$, $\theta$ is
bounded, and $r,s\ge z>0$ bound $D$.
Its twelve vertices are enumerated exactly in
\path{background/2026-11-27/singlequad-22-edge-verify.py}. For the quadratic score bound
$F$, every pair of vertices $u,v$ satisfies
\[
 2F((u+v)/2)-\tfrac12(F(u)+F(v))
 \ge\frac{1312027}{730303}>0.
\]
Lemma~\ref{lem:head-finite-certificates} proves the bound throughout
the polytope, without a concavity assumption.
\end{proof}

Now suppose $pq$ is absent, so $|T|=4$. Exactly one of $r,s$ cannot
belong to $T$: that vertex would be adjacent to $c,p,q$, the other
three vertices of $T$, and the other one of $r,s$, giving degree
seven. The remaining possibilities are that both or neither belong
to $T$.

\begin{proposition}\label{prop:singlequad-22-two-inside}
Let $H_4$ have the hypotheses of Proposition~\ref{prop:singlequad-22-edge},
except that the presence of $pq$ is not assumed. Write $r,s$ for the
two neighbors of $c$ outside $B$, and $T$ for the common neighborhood
of $p,q$ outside $B\cup\{c,p,q\}$. If $pq$ is absent and $r,s\in T$, a same- or opposite-orientation
head of order $|H_4|-5$ has strictly larger score.
\end{proposition}
\begin{proof}
Write $T=\{r,s,a,d\}$. Closure makes $r,s$ adjacent to every
other vertex of $T$. The only undecided internal edge is $ad$.
The vertices $r,s$ are saturated; $a,d$ each have one exterior
incidence if $ad$ is present and two otherwise. Symmetry and the
internal Poisson equations give
\[
 c=\frac{72b-9}{56},\quad z=\frac{96b-47}{56},\quad
 r=s=\frac{104b-55}{56},\quad a+d=\frac{64b-57}{14}.
\]
Put $E=a-d$. Every vertex beyond this eleven-vertex core cap has
coordinate at least $\max(a,d)$, by the same owner-edge switch.
The equations at the smaller of $a,d$ therefore give
\[
 |E|\le\frac12\left(b-\frac{11}{4}\right).
\]
There are at least seven exterior vertices, by the same degree
count with at most four incidences, so $N\ge18$ and $b\ge9/2$.

Delete the eleven core vertices and insert $K_6$. If $ad$ is
present, join the root to four clique vertices and restore the two
old incidences on the other two; the new root has degree four.
If $ad$ is absent, join the root to two clique vertices and restore
the four incidences on the other four; the root has degree two.
Repeated exterior endpoints cause no difficulty because each
incidence uses a distinct clique vertex. Both graphs are simple,
connected, and restore every retained degree.

Applying Lemma~\ref{lem:common-cap-compression} gives
the following exact score lower bounds:
\[
 \begin{cases}
 \displaystyle\frac{34}{7}b^2-\frac{61}{7}b+\frac{11}{28}
                    -\frac72E^2,&ad\text{ present},\\[1mm]
 \displaystyle\frac{34}{7}b^2-\frac{68}{7}b+\frac{23}{14}
                    -3E^2,&ad\text{ absent}.
 \end{cases}
\]
Substituting the bound on $|E|$ makes each expression increasing
for $b\ge9/2$. Their values at $9/2$ are $50943/896$ and
$24187/448$, respectively, both positive.
\end{proof}

\subsection{The remaining two--two outside configuration}

\begin{proposition}\label{prop:singlequad-22-outside}
Let $H_4,p,q,c,r,s,T$ satisfy the configuration hypotheses of
Proposition~\ref{prop:singlequad-22-two-inside}. Suppose $pq$ is
absent and both remaining neighbors $r,s$ of $c$ lie outside the
common four-vertex neighborhood $T$ of $p,q$. Then a rooted head
of degree two or four, possibly of a different order, has strictly
greater chain score.
\end{proposition}
\begin{proof}
Each of $r,s$ is adjacent to all four vertices of $T$, by cross-closure.
The thirteen core vertices are
\[
 C=B\cup\{c,p,q,r,s\}\cup T.
\]
Each vertex of $T$ already has the four neighbors $p,q,r,s$.
Thus $F=H[T]$ has maximum degree two. Up to isomorphism its seven
possibilities are the empty graph, one edge, a two-edge path, two
disjoint edges, a three-edge path, a triangle and an isolated
vertex, and a four-cycle. Write $\varepsilon$ for the indicator
of $rs$. The exterior loads at $r,s$ are $1-\varepsilon$ each,
and at $t_i\in T$ they are $2-d_F(t_i)$. Hence the total exterior
load is
\[
 q=10-2(|E(F)|+\varepsilon).
\]
This gives fourteen cases.

For $q>0$, delete these thirteen core vertices and insert six
vertices with the following internal graph and root degree:
\[
\begin{array}{c|c|c|c}
 q&\text{new core}&\text{root neighbors}&\text{exterior loads}\\\hline
10&K_6-\text{(a four-vertex cycle)}&\text{the four cycle vertices}&(2,2,2,2,1,1)\\
8&K_6-P_4&\text{the four path vertices}&(2,2,1,1,1,1)\\
6&K_6-e&\text{the two endpoints of }e&(1,1,1,1,1,1)\\
4&K_6&\text{any two vertices}&(1,1,1,1,0,0)\\
2&K_6&\text{any four vertices}&(1,1,0,0,0,0).
\end{array}
\]
Each old endpoint occurs at most six times. The displayed positive
capacities are balanced, so Lemma~\ref{lem:balanced-incidences} assigns
all incidences simply and preserves degrees and connectivity.
The new head order is smaller by seven.

We specify fully the necessary-domain and exact sign certificate.
Normalize the boundary value to $b=1$ and put $\theta=1/b$ before
normalization. The other coordinates are $c,r,s,t_1,\ldots,t_4$,
and the common coordinate of $p,q$ is
$z=3-\theta-c$. The internal equations are
\[
 6c-4-r-s=\theta,\qquad
 6z-2-\sum_i t_i=\theta.
\]
We have $c\ge1$, $z\ge c$, and $r,s,t_i\ge z$.
Moreover, every vertex beyond this cap has coordinate at least
$\max(r,s,t_1,\ldots,t_4)$. Indeed, all cap vertices in that
last layer have owners in $\{c,p,q\}$; a vertex beyond the cap
has no neighbor in the earlier saturated layers. The owner-edge
switch applies just as before, and removal of that owner edge
leaves the cap connected. The old earlier-layer ordering makes
the other exchanged endpoint strictly larger than the owner.

For each last-layer vertex $u$ let
\[
 R_u=6x_u-\sum_{v\in N_C(u)}x_v-\theta,
 \qquad \ell_u=6-d_C(u).
\]
The exact necessary relations are $R_u=0$ if $\ell_u=0$, and
$R_u\ge\ell_u x_v$ for every last-layer vertex $v$ otherwise.
Finally $0\le\theta\le4/(13+h_q)$, where $h_q$ is the smallest
positive integer $h$ satisfying $q\le6h$ and $h(7-h)\le q$.
These two inequalities follow from the total degrees and maximum
number of internal edges of the retained exterior. Thus the
parameter domain is a rational polyhedron specified entirely by
the stated graph and inequalities.

Let $A_C=A(H_4[C])$ be the adjacency matrix of the thirteen-vertex
cap defined above, and let $v=y_C$ be its Poisson vector. Put
$L=v^T(6I-A_C)v$, and $S=\sum_u\ell_u x_u$. For the new root
degree $k$, the common-new-coordinate and uniform-old-shift trial
gives, before normalization,
\[
 \tau_k-\tau_4\ge-L+\frac{S^2}{q}+\frac{(N-7)^2}{k}.
\]
The score correction for the order decrease of seven is
\[
 P_4(N+1)-P_k(N-6)=
 \begin{cases}
 \tfrac78N^2-7N+20,&k=4,\\
 \tfrac58N^2-\tfrac{15}{4}N+\tfrac{19}{2},&k=2.
 \end{cases}
\]
Consequently the normalized score lower bound $G$ is an explicitly
specified rational quadratic on the necessary domain.

For each of the thirteen cases with $q>0$, the certificate gives
the exact polynomial identity
\[
 G=\frac1{100000}+\sum_{i\le j}\alpha_{ij}L_iL_j,
 \qquad \alpha_{ij}\in\mathbb Q_{\ge0},
\]
after eliminating the stated linear equalities. Here each $L_i$
is either the constant one or one of the necessary nonnegative
linear forms above. This proves a positive score gain at least
$b^2/100000$.
The JSON contains the rational coefficients and transformations;
\path{background/2026-11-27/singlequad-22-outside-verify.py} independently reconstructs
every graph, equality, inequality, quadratic, and replacement load,
and verifies every coefficient identity using only integer and
rational arithmetic. A floating-point linear program was used only
to find a certificate support; it is not part of the sign proof.

The sole $q=0$ case has $F$ equal to a four-vertex cycle and
$\varepsilon=1$. Connectedness
forces the whole head to be this closed fourteen-vertex graph.
Its exact Poisson solution gives a score smaller than the canonical
eight-vertex seed score $-19/14$ by $7719/280$. That seed is therefore
an admissible higher-score competitor, completing all fourteen cases.
\end{proof}

\subsection{The three--one collision with nonadjacent secondary ports}
\label{sec:singlequad-three-one-nonedge}

Suppose a recurrent degree-four terminal head has clique boundary $B$,
a unique quadruple port $c$, and two
secondary ports $p,q$, both adjacent to $c$. Suppose $p$ meets three
boundary vertices, $q$ meets the remaining one, and $pq$ is absent.
We consider the remaining situation in which $c$ is a minimum port.

\begin{proposition}\label{prop:singlequad-three-one-nonedge}
Let $H_4$ be a recurrent degree-four terminal head with clique boundary
$B$, unique quadruple port $c$, and secondary ports $p,q$ of multiplicity
three and one, respectively. Suppose $cp,cq$ are edges and $pq$ is absent.
There is a degree-two head of a possibly different order, with all
other degrees six, whose chain-invariant score is strictly larger
than that of this degree-four head.
\end{proposition}
\begin{proof}
The port-degree ordering gives $x_p<x_q$ at the finite Perron
parameter. Its switch proof also gives neighbourhood inclusion:
if an outside neighbour $z$ of $p$ were not adjacent to $q$, use
the boundary vertex owned by $q$ to obtain a strict improving
switch. Thus the two outside neighbours of $p$, denoted $r,s$,
are among the four outside neighbours $r,s,t,w$ of $q$.
Cross-neighbourhood closure for the missing pair $pq$ forces
every distinct cross-pair between $\{r,s\}$ and
$\{r,s,t,w\}$ to be adjacent. Consequently the graph on
$A=\{r,s,t,w\}$ is $K_4$, possibly with just $tw$ absent.
Write $e=1$ if $tw$ is present and $e=0$ otherwise.

Lemma~\ref{lem:uniquequad-next-layer} orders every vertex beyond
$B\cup\{c,p,q\}$ above $p,q$. Applying
Lemma~\ref{lem:ordered-frontiers} to
$S=\{r_{\rm root}\}\cup B\cup\{c,p,q\}$ orders every vertex beyond its
frontier $A$ above $A$, also weakly in the Poisson limit.

Delete the eleven core vertices $B\cup\{c,p,q\}\cup A$.
Their exterior loads at $(r,s,t,w)$ are $(1,1,2,2)$ when $e=1$
and $(1,1,3,3)$ when $e=0$.
If $e=1$, replace the cap by $K_6$ minus an edge, with the root
adjacent to two vertices off that missing edge; assign the six
ports with loads $(2,2,1,1)$ on the other four vertices, the
double loads going to the missing-edge endpoints. The head order
decreases by five. If $e=0$, use $K_5$, with two root-neighbours
and port loads $(1,1,2,2,2)$; the head order decreases by six.

The positive capacity lists are balanced on four and five vertices,
respectively. Every old endpoint occurs at most four times, so
Lemma~\ref{lem:balanced-incidences} proves simplicity, restored degrees,
and connectivity for both assignments.

Let $N$ be the old core order, $u=q-p\ge0$, and let $b_p,b_q$
be the boundary values. The cap equations give
\[
 b_p=\frac N4-\frac u{28},\quad
 b_q=\frac N4+\frac{3u}{28},\quad
 c=\frac{5N-2+u}{16},\quad
 p=\frac{7N-14-5u}{16},\quad
 q=\frac{7N-14+11u}{16}.
\]
Put $V=6p-1-c-3b_p$ and $W=6q-1-c-b_q-V$.
Then $r+s=V$ and $t+w=W$. These identities parameterize the
old cap by $N,u,r-s,t-w$.

Let $C=B\cup\{c,p,q\}\cup A$ denote the eleven-vertex cap,
$A_C=A(H_4[C])$ its adjacency matrix, and $v=y_C$ its Poisson
vector. Put $L=v^T(6I-A_C)v$ and
$S=\sum_{a\in A}\ell_a y_a$, with the exterior loads listed above.
Apply the enhanced form of Lemma~\ref{lem:common-cap-compression}
for $e=1$ and its ordinary form for $e=0$. Adding the order-minus-five
or order-minus-six score correction gives
\begin{equation}\label{eq:heads-T1}
 J_2-J_4\ge
 \begin{cases}
 -L+S^2/6+N^2-33N/4+156/7,&e=1,\\
 -L+S^2/8+N^2-17N/2+1345/56,&e=0.
 \end{cases}
\end{equation}
These formulas include the exact order-minus-five and
order-minus-six score corrections.

We finish by specifying the rational sign certificate. Necessarily
$N\ge17$: there are $h=N-11$ later vertices, each with at most
four cap neighbours. For $h\le2$ degree six is impossible; for
$h=3,4,5$ the required incidence count $h(7-h)$ exceeds the
available six or eight ports. Hence $h\ge6$.
Normalize all coordinates by $N$ and put $\theta=1/N$.
Use variables $(u/N,(r-s)/N,(t-w)/N,\theta)$. The displayed cap
formulas, with each constant $1$ replaced by $\theta$, determine
every normalized cap coordinate. The necessary linear constraints
used are
\[
 u\ge0,\quad0\le\theta\le1/17,\quad p\ge c\ge b_q,
 \quad r,s,t,w\ge q,
\]
and, for every $i,j\in A$,
\[
 6v_i-\sum_{k\in N(i)\cap C}v_k\ge\theta+\ell_i v_j,
\]
where $\ell=(1,1,2,2)$ or $(1,1,3,3)$ is the exterior load
vector. These follow from the next-layer ordering. The polytope
is bounded: $p\ge c$ bounds $u$, and the nonnegative fixed sums
$r+s=V$, $t+w=W$ bound both differences. It has twenty-eight
vertices for each value of $e$.

The exact certificate enumerates all vertices and every quadratic
Bernstein coefficient of the normalized expression \eqref{eq:heads-T1}. Their
minima are
\[
 \frac{1059723546863}{7126821270268}>0\quad(e=1),\qquad
 \frac{21107087737}{150847972856}>0\quad(e=0).
\]
Apply Lemma~\ref{lem:head-finite-certificates}.
\end{proof}

\subsection{Three--one shared ports with their joining edge present}

\begin{proposition}\label{prop:singlequad-31-all-edge}
Let $H_4$ be a recurrent degree-four terminal head with clique boundary
$B$, unique minimum quadruple port $c$, and secondary ports $p,p,p,q$.
Suppose $cp,cq,pq$ are all edges. Then a degree-two head of a
possibly different order has strictly greater chain score.
\end{proposition}
\begin{proof}
Lemmas~\ref{lem:head-port-degree-twins} and
\ref{lem:uniquequad-ordered-inclusion} give $x_p<x_q$ and inclusion of
the outside neighborhood of $p$ in that of $q$, modulo the pair.
Thus $p$ has one further neighbor $z$, while $q$ has further
neighbors $z,s,t$, where $z,s,t$ are distinct. No vertex outside
this layer can be adjacent to $B,c,p,q$, all of which are saturated.
Write $F=H[\{z,s,t\}]$. Its eight labeled possibilities are all
subgraphs of a triangle.

The full port layer outside $B\cup\{c\}$ is $\{p,q\}$.
Lemma~\ref{lem:uniquequad-next-layer}, then
Lemma~\ref{lem:ordered-frontiers} with
$S=\{r_{\rm root}\}\cup B\cup\{c,p,q\}$, order all later coordinates above
$\max(z,s,t)$.

Let $b=N/4$, where $N=|H_4|-1$. The three majority boundary
vertices have a common value $a$ and the fourth has value $d$.
The flux and internal Poisson equations give
\begin{align*}
 a&=(24b-1-8c)/14,&d&=(24c-16b+3)/14,\\
 p&=8b-\tfrac32-5c,&q&=11c-12b+\tfrac12,\\
 z&=6p-3a-c-q-1,&s+t&=6q-d-c-p-z-1.
\end{align*}
Only $c$ and $D=s-t$, together with the scale $b$, remain as
parameters. The exterior loads of $z,s,t$ are
\[
 \ell_z=4-d_F(z),\quad\ell_s=5-d_F(s),\quad
 \ell_t=5-d_F(t),\qquad Q=14-2|E(F)|.
\]

Delete the old ten core vertices and use the following new core,
always with root degree two:
\[
\begin{array}{c|c|c|c}
 Q&\text{new core}&\text{root neighbors}&\text{exterior loads}\\\hline
14&\text{a four-vertex cycle}&\text{any two cycle vertices}&(3,3,4,4)\\
12&K_4-e&\text{the two endpoints of }e&(3,3,3,3)\\
10&K_4&\text{any two vertices}&(2,2,3,3)\\
8&K_5&\text{any two vertices}&(1,1,2,2,2).
\end{array}
\]
Each old endpoint occurs at most three times. The positive capacities
are balanced, so Lemma~\ref{lem:balanced-incidences} verifies the
assignments, degrees, and connectivity.
The order decreases by six for $Q=14,12,10$, and by five
for $Q=8$.

Let $C=B\cup\{c,p,q,z,s,t\}$ be the ten-vertex cap,
$A_C=A(H_4[C])$, and $v=y_C$. Put $L=v^T(6I-A_C)v$,
$S=\ell_z z+\ell_s s+\ell_t t$, and let $h$ be the order decrease.
Lemma~\ref{lem:common-cap-compression} gives
\[
 \tau_2-\tau_4\ge-L+\frac{S^2}{Q}+\frac{(N-h)^2}{2}.
\]
Adding $P_4(N+1)-P_2(N+1-h)$ gives an explicit quadratic score
lower bound $G$.

The exact three-dimensional verification is specified as follows.
Normalize $b=1$, set $\theta=1/b$, and replace each constant $1$
in the coordinate formulas by $\theta$. Use coordinates
$(c,D,\theta)$. Necessary linear inequalities are
\[
 \theta\ge0,\quad c\ge a,d,\quad p\ge c,\quad q\ge p,
 \quad z,s,t\ge q.
\]
For $u\in\{z,s,t\}$, its internal equation further gives
\[
 6x_u-\sum_{v\in N_C(u)}x_v-\theta
       \ge\ell_u x_w\qquad(w\in\{z,s,t\}).
\]
The retained exterior has at least $h_Q$ vertices, where $h_Q$
is the smallest integer $h\ge4$ with $Q\le3h$ and
$h(7-h)\le Q$. Indeed, every exterior vertex has at most three
neighbors in the cap; the two displayed bounds follow by counting
its incidences and the maximum possible exterior edges. Hence
$\theta\le4/(10+h_Q)$.

These constraints define a compact rational polytope: $q\ge p$
and $p\ge c$ bound $c$, while $s,t\ge q$ bound $D$ and the
displayed bounds control $\theta$. For each of the eight choices
of $F$, exact enumeration gives twelve vertices. Every pairwise
quadratic Bernstein coefficient of $G$ is at least
\[
 \frac{277654862}{297045225}>0.
\]
Lemma~\ref{lem:head-finite-certificates} therefore gives
$J_2-J_4\ge(277654862/297045225)b^2>0$.
\end{proof}

\subsection{The mixed triple--singleton port configuration}

\begin{proposition}\label{prop:singlequad-mixed-triple}
Let a recurrent degree-four terminal head have a clique root neighborhood $B$
and unique quadruple exterior port $c$, in the remaining case where
$c$ is the minimum exterior port in the finite Perron vectors.
Suppose its secondary ports
consist of a triple port $p$ and a singleton port $q$, with $pc$ absent
and $qc$ present. Then there is a simple connected degree-two head,
of order three, four or five less, with strictly larger invariant
score. More precisely, if the old head has $N$ nonroot vertices,
the score increases by at least
\[
 \frac{1935411}{673004672}N^2.
\]

\end{proposition}
\begin{proof}
Let $u$ be the head root, let $a$ denote its singleton-port neighbor,
and put $C=B\cup\{c\}$. Thus $C$ induces $K_5$.
Write $s$ for the other neighbor of $c$ outside $B$; it is distinct
from $p,q$ and has no neighbor in $B$. The exact finite-coordinate
ordering is
\begin{equation}\label{eq:mixed-port-order}
 x_c<x_p<x_q<x_s.
\end{equation}
The first inequality follows from the unique-minimum quadruple-port
case. The second is the port-degree ordering, since the $C$-degrees
of $p,q$ are three and two. For the last, suppose $x_s\le x_q$.
After excluding $C$ and the possible edge $qs$, vertex $s$ has one
more neighbor than $q$. Choose an outside neighbor $z$ of $s$
not adjacent to $q$. The switch $aq,sz\mapsto as,qz$ has gain
$2(x_q-x_s)(x_z-x_a)\ge0$, and is strictly improving spectrally
also at equality because $x_z>x_a$. Liu's local-switch proposition
supplies connectedness, a contradiction.

Put $Q=N(p)\setminus C$. It has three vertices. The strict
assortativity and cross-closure conclusions imply that every
distinct pair from $\{q,s\}\times Q$ is adjacent. To recall the
switch directly: if $z\in Q$, $v\in\{q,s\}$, $z\ne v$ and
$vz$ is absent, replace $cv,pz$ by $cp,vz$. The gain is
$2(x_v-x_p)(x_z-x_c)>0$. Here every core vertex outside $C$
has coordinate at least $x_p>x_c$: a minimum outside $C$ occurs
at one of its boundary ports $p,q,s$, since otherwise its regular
Perron equation with $\lambda<6$ is impossible.

Set
\[
 e=\mathbf1_{pq\in E},\qquad f=\mathbf1_{ps\in E},\qquad
 g=\mathbf1_{qs\in E},\qquad T=Q\setminus\{q,s\},\qquad
 j=|T|=3-e-f.
\]
Cross-closure says that each member of $T$ meets all of $p,q,s$,
and that $g=1$ whenever $e+f>0$. Every $t\in T$ satisfies
$x_t>x_s$. Indeed, $t$ has no $C$-neighbor while $s$ has one;
if $x_t\le x_s$, the equal-degree count gives an outside neighbor
$z$ of $t$ absent from $N(s)$, and $cs,tz\mapsto ct,sz$ is a
strict spectral improvement, including at equality.

A further layer ordering is decisive:
\begin{equation}\label{eq:mixed-exterior-floor}
 x_z>\max_{t\in T}x_t
 \quad\text{for every core vertex }z\notin C\cup\{p,q,s\}\cup T.
\end{equation}
Vertex $p$ is saturated by its three $B$-neighbors and $Q$, so
such a $z$ has no neighbor in $C$ and is not adjacent to $p$.
If $x_z\le x_t$, equal degrees and $p\in N(t)\setminus N(z)$
give $w\in N(z)\setminus(N(t)\cup\{t\})$.
This $w$ is outside $C$ and differs from $p$. The outside minimum
argument gives $x_w>x_p$ (a nonboundary vertex cannot tie that
minimum). The switch $pt,zw\mapsto pz,tw$ has gain
$2(x_t-x_z)(x_w-x_p)\ge0$, and a strict spectral improvement
also when $x_t=x_z$, because the row at $t$ changes from neighbor
$p$ to the larger-coordinate vertex $w$. This proves
\eqref{eq:mixed-exterior-floor}. All switches here preserve the
head root and its degree; Liu's proposition applies to the full
extremal graph.

Delete the core cap
\[
 W=C\cup\{p,q,s\}\cup T,\qquad h=|W|=8+j.
\]
Its graph is completely specified by $e,f,g$ and $H=G[T]$.
Let $\ell=|E(H)|$. The exterior port counts at $q,s,t\in T$ are
\[
 d_q=1-g+f,\qquad d_s=2-g+e,\qquad
 d_t=3-d_H(t),
\]
and all other cap vertices have zero exterior ports. Hence
\[
 D=\sum_{v\in W}d_v=12-2g-2(e+f)-2\ell
       \in\{4,6,8,10,12\}.
\]
There are precisely thirteen cap types: one with $(e,f)=(1,1)$,
two each with $(1,0),(0,1)$, and four each with $(0,0)$ and
$g=0,1$. For $j\le3$ the number of edges determines the
isomorphism type of $H$.

Replace $W$ by six core vertices, retaining root $u$ and joining
it to vertices $0,1$. Start with $K_6$, and delete the following
edges, according to the required exterior port count:
\[
\begin{array}{c|l|c}
D&\text{deleted edges}&\text{exterior capacities, as a multiset}\\\hline
4&\varnothing&1,1,1,1,0,0\\
6&01&1,1,1,1,1,1\\
8&01,23&2,2,1,1,1,1\\
10&01,23,45&2,2,2,2,1,1\\
12&02,03,14,15&2,2,2,2,2,2
\end{array}
\]
Only $q,s,T$ have exterior ports, so an old endpoint occurs at most
five times (at most four when $D=4$). The positive capacities are
balanced. Lemma~\ref{lem:balanced-incidences} proves simplicity,
connectivity, and all degree claims. The head order changes by
\[
 d=6-h\in\{-3,-4,-5\}.
\]

We compare the invariant scores exactly at zero energy. Let $y$
be the old grounded Poisson solution, so $(6I-A_{H-u})y=\mathbf1$.
The three $B$-vertices owned by $p$ are twins; write their common
coordinate as $b$, and use $a,c,p,q,s,t_i$ also for the other
coordinates. The necessary cap equations are
\begin{align*}
 3b+a&=N,&4b-a-c-p&=1,\\
 6a-3b-c-q&=1,&6c-3b-a-q-s&=1,\\
 6p-3b-eq-fs-\sum_i t_i&=1.
\end{align*}
All coordinates are nonnegative, and the finite ordering gives
\[
 b,a\le c\le p\le q\le s\le t_i.
\]
For each port owner $v\in\{q,s\}\cup T$ and every $t_i\in T$,
\eqref{eq:mixed-exterior-floor} gives the necessary linear bound
\begin{equation}\label{eq:mixed-polytope-port-row}
 6y_v-\sum_{w\in N(v)\cap W}y_w-1\ \ge\ d_vt_i.
\end{equation}
Let $r=N-h$ be the number of retained core vertices, and let $k$
be the number of cap vertices having positive exterior port count.
Then
\[
 r\ge7-k,\qquad D\ge r(7-r).
\]
These follow by counting the at least $7-r$ cap neighbors of each
retained degree-six vertex; also $r\ge1$. They give the lower
bounds on $N$ used in the certificate below.

Put
\[
 L=y_W^T(6I-A_W)y_W,\qquad A=\sum_{v\in W}d_vy_v.
\]
Lemma~\ref{lem:common-cap-compression}, with $a=h$, $s=6$, $Q=D$
and $k=2$, gives
\begin{equation}\label{eq:mixed-torsion-gain}
 \tau_2-\tau_4\ge-L+\frac{(N+d)^2}{2}+\frac{A^2}{D}.
\end{equation}
The lower bound for $J_2-J_4$ is the right side of
\eqref{eq:mixed-torsion-gain} plus
$P_4(N+1)-P_2(N+1+d)$. Normalize every coordinate by $N$ and put
$\theta=1/N$. The displayed equations, order constraints,
\eqref{eq:mixed-polytope-port-row}, nonnegativity, and the lower
bound on $N$ define a compact rational polytope. The normalized
score bound is a quadratic polynomial on it. Compactness also
follows directly from $3b+a=1$, nonnegativity, and the four
remaining cap equations, which bound all other coordinates.

Here is the exact certificate summary. In the last
column a simple strict lower bound is recorded; the verifier
stores all exact coefficients.
\[
\begin{array}{ccc|c|c|c|c|c}
e&f&g&\ell&D&N_{\min}&\#\text{vertices}&
 \text{least quadratic coefficient}\\\hline
1&1&1&0&6&15&8&1935411/673004672\\
1&0&1&0&8&16&24&>9/100\\
1&0&1&1&6&16&24&>9/100\\
0&1&1&0&8&16&24&>1/10\\
0&1&1&1&6&16&24&>1/10\\
0&0&0&0&12&13&58&>11/100\\
0&0&0&1&10&13&55&>11/100\\
0&0&0&2&8&17&62&>3/20\\
0&0&0&3&6&17&59&>3/20\\
0&0&1&0&10&16&56&>7/50\\
0&0&1&1&8&17&56&>3/20\\
0&0&1&2&6&17&56&>3/20\\
0&0&1&3&4&18&56&>3/20
\end{array}
\]
Lemma~\ref{lem:head-finite-certificates} proves the claimed bound.
The exact verifier \path{computation/2026-11-27/head-singlequad-mixed-verify.py}
reconstructs all thirteen domains and coefficients. Its vertex enumeration
uses the equivalent complete traversal of the connected vertex--edge
graph, with ranks and feasible edge endpoints checked exactly.
\end{proof}

\section{A residue class with degree-two global extremizers}
\label{sec:counterexample-endgame}

Let $S_k$ be the seeds from Theorem~\ref{thm:d6-tie}.
The \emph{degree-four seed class} is $\{E_4^aS_4:a\ge0\}$.
Its score is $-19/14$, and each member has an exact degree-two
spectral partner of the same order.

\begin{lemma}[Exhaustive conversion alternative]
\label{lem:exhaustive-head-conversion}
For a bounded degree-four head $H$ occurring at infinitely many
extremal orders, either $H$ belongs to the degree-four seed class,
or there is a connected head $U$ of root degree $k\in\{2,4\}$,
all other degrees six, such that
\[
 J_k(U)>J_4(H).
\]
The order of $U$ need not equal the order of $H$.
\end{lemma}
\begin{proof}
Absorb initial exact standard blocks into the chain until the head
is irreducible. Its score is unchanged, its bounded order decreases,
and it represents the same unbounded sequence of extremizers.
Corollary~\ref{cor:remaining-head-configurations} either supplies the
required strict score improvement immediately, or leaves the equality
seed or a clique boundary with one or two quadruple ports. In particular,
the one-missing-edge compression is used as a score improvement, not
as a same-order exclusion.

For two quadruple ports, Proposition~\ref{prop:twoquad-nonedge-initial}
gives a removable standard block or a strict score improvement,
covering all intersections of the two next-neighbor sets.

For a unique quadruple port, the exhaustive census is
Proposition~\ref{prop:uniquequad-eight-patterns}. The strict score
comparisons are as follows; each entry constructs a competitor.
\begin{center}
\begin{tabular}{p{.17\linewidth}p{.23\linewidth}p{.48\linewidth}}
Multiplicities&Shared with $c$&Comparison\\\hline
$1+1+1+1$&None&Proposition~\ref{prop:singlequad-small-none}\\
$2+1+1$&None&Proposition~\ref{prop:singlequad-small-none}\\
$2+1+1$&Both singletons&Proposition~\ref{prop:singlequad-mixed-compression}\\
$2+2$&None&Propositions~\ref{prop:singlequad-22-edge},
 \ref{prop:singlequad-22-two-inside}, \ref{prop:singlequad-22-outside}\\
$2+2$&Both&Proposition~\ref{prop:singlequad-two-two-compression}\\
$3+1$&None&Proposition~\ref{prop:singlequad-triple-none}\\
$3+1$&Singleton only&Proposition~\ref{prop:singlequad-mixed-triple}\\
$3+1$&Both&Propositions~\ref{prop:singlequad-three-one-nonedge},
 \ref{prop:singlequad-31-all-edge}
\end{tabular}
\end{center}
The exterior-floor and ordering hypotheses follow from
Lemma~\ref{lem:uniquequad-minimum} and its successors. These
comparisons supply strict score increases, not a presumed
cross-order exclusion. Every case is covered.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:global-canonical-chain} gives a finite family of heads
representing all sufficiently large extremizers. Include all heads
obtained by deleting initial standard blocks; this family remains finite.
Let $\mathcal F_4$ consist of its degree-four heads recurring at unbounded
orders. All other degree-four heads occur only finitely often, so beyond
one threshold every degree-four extremizer has a head in $\mathcal F_4$.
If $\mathcal F_4$ is empty, Theorem~\ref{thm:two-profiles} makes all large
extremizers degree two, and the claim follows.

Otherwise set $M=\max_{H\in\mathcal F_4}J_4(H)$.
If some head attaining $M$ is outside the seed class,
Lemma~\ref{lem:exhaustive-head-conversion} supplies a $k$-rooted head $U$
with $J_k(U)>M$. Extend $U$ to orders $n\equiv|U|\pmod7$.
Any degree-four extremizer of sufficiently large such order has a head
$H\in\mathcal F_4$ with $|H|\equiv|U|\pmod7$ and $J_4(H)<J_k(U)$.
The score comparison lemma, after aligning the head orders by standard
blocks, puts its spectral radius below the candidate from $U$.
The comparison threshold is uniform because $\mathcal F_4$ is finite.
Thus no degree-four extremizer occurs at large orders in this residue;
the two-profile theorem makes every extremizer there degree two.

It remains that all heads attaining $M$ belong to the seed class.
Consider $n\equiv1\pmod7$. Every seed-class degree-four chain of order $n$
has exactly the radius of $E_2^{(n-8)/7}S_2$.
Every other relevant head in $\mathcal F_4$ has score less than
$M=J_2(S_2)$, so its long chains have strictly smaller radius, uniformly
over this finite family. If a degree-four global extremizer exists,
the degree-two seed chain therefore ties its global maximum.
Otherwise the two-profile theorem supplies a degree-two extremizer
directly. This proves the claim in residue one in the remaining case.

The degree-two extremizers at unbounded orders contradict the universal
quantifier in Conjecture~11, including when they tie degree-four graphs.
\end{proof}

The argument does not identify the residue, a usable threshold, or an
explicit globally optimal family. Classifying all recurring heads and
resolving degree-two/degree-four ties at each residue remain open here.

\section{Exact computations and reproducibility}\label{sec:verification}
The finite calculations use the certificate principles proved in
Lemma~\ref{lem:head-finite-certificates}: concave vertex bounds,
quadratic Bernstein coefficients, and nonnegative products of affine
constraints. The preceding proofs specify the graphs, domains and
inequalities, and establish admissibility and case completeness.
All final signs and identities use exact rational arithmetic;
floating-point searches used to discover certificates are not proof inputs.

Vertex enumeration uses all full-rank active sets or exhaustive
vertex-edge traversal of a bounded polytope, after eliminating affine
equalities. In the latter method every independent set of one fewer
active constraints than the dimension is examined, with exact rank,
feasibility and endpoint checks. The connected vertex graph establishes
completeness of the traversal.

\subsection{Supplement and execution}
The supplementary directory \path{anc/} contains the programs
and rational data under \path{research/c11-d6/}. Unless another prefix
is displayed, manuscript paths are relative to that latter directory.
With Python~3.10 or later, run
\begin{verbatim}
python3 anc/verify.py
\end{verbatim}
The standard-library runner executes the 31 checks in
\path{anc/checks.json} in a temporary copy, preserving saved data.
They cover the deficiency profiles, completion gadgets, response and seed
identities, and terminal-head inequalities and censuses. All 31 passed.
Full output, exit statuses, interpreter version and script hashes appear in
\path{anc/verification-results.json}.
These checks certify the stated finite calculations, not the entire proof
in a proof assistant. The external theorems remain cited inputs, and the
written graph reductions require separate mathematical assessment.

\section*{Acknowledgment}
The author was supported by the NRDI grant KKP~138270.

\end{document}